\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}

\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Ql}{\QQ_\ell}
\newcommand{\Zl}{\ZZ_\ell}
\newcommand{\Qlbar}{\overline{\QQ}_\ell}
\newcommand{\Fl}{\FF_\ell}
\newcommand{\Flbar}{\overline{\FF}_\ell}

\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Orth}{\mathrm{O}}

\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Lie}{\mathrm{Lie}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\tr}{\mathrm{tr}}

\newcommand{\disc}{\mathrm{disc}}

\newcommand{\rk}{\mathrm{rk}}
\newcommand{\et}{\mathrm{\acute{e}t}}

\newcommand{\CH}{\mathrm{CH}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\newcommand{\cU}{\mathcal{U}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Br}{\mathrm{Br}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\coker}{\mathrm{coker}}
\newcommand{\Knu}{K_{\nu}}
\newcommand{\Kdel}{K_{\delta}}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\kbar}{\overline{k}}
\newcommand{\Fq}{\FF_q}
\newcommand{\Fp}{\FF_p}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\Qnu}{\QQ_{\nu}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\wt}{\widetilde}

\crefname{computation}{Computation}{Computations}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{question}{Question}{Questions}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}

\begin{document}

\title[Orientation field and integral Tate classes on powers of K3 surfaces]{Orthogonal
monodromy, the orientation field and integral Tate classes on all powers of a five-parameter family of K3 surfaces}

\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}

\author{Vedran Men\dj u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}

\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},
pdftitle={Orthogonal monodromy, the orientation field and integral Tate classes on all powers of a five-parameter family of K3 surfaces}}
\dedicatory{Research manuscript}
\date{1 January 2027}

\begin{abstract}
For a five-parameter family of K3 surfaces of geometric Picard number
fifteen we study integral Tate classes at odd primes on all powers.
An explicit congruence locus has this Picard number. When the orientation
character is independent of the node characters, the cycle maps are
surjective. In the other case their common annihilator is the ideal of
algebraic multiples of a primitive volume, detected on a specified power.
The same ideal is the common annihilator over all finite extensions,
detected over the base using at most one auxiliary rational surface.
We establish an intersection test for the ideal and describe how products
and quadratic twists change the first power detecting it. We give a
rational threefold for which the first mixed cokernel of the central
surface consists of 800 copies of the volume quotient. The index of
this ideal remains undetermined. Over finite fields we derive a Brauer
group identity and a criterion using cyclic Frobenius. At the reductions
of the central surface at $7,47,79$, the integral cycle maps on every
power over every finite extension are surjective at all odd coefficient
primes different from the characteristic.
\end{abstract}
\maketitle
\enlargethispage{4pt}
\tableofcontents

\section{Main results}\label{sec:main}

The orientation character of a K3 surface can disappear over the
field of definition of its divisors. In that case a single alternating
tensor controls the integral cycle maps on arbitrarily high powers.
When the character survives on the node field, an element
of its absolute Galois group negates that tensor,
even if it is a Hodge class. Our aim is to determine which possibility
occurs, to measure the exact obstruction in the former case and to
compare it with phenomena after reduction. The family was introduced
in \cite[\S8]{XV} in the study of reciprocal periods
\cite{VIII,IX,X}. For general background see \cite{Huy16}.
\subsection{Conventions}\label{ssec:conventions}
Throughout, $\ell$ is a prime, $\Zl(c)$ a Tate twist, and, unless otherwise specified, the cohomology of a variety over a non-closed
field is \'etale cohomology of its base change to a separable closure. Frobenius elements are geometric.
A \emph{lattice} over $\Zl$ or $\ZZ$ is a free module of finite rank with a non-degenerate symmetric
bilinear form; it is \emph{unimodular} if the form identifies it with its dual, and a submodule $I$ of a
free module $A$ is \emph{saturated} if $A/I$ is torsion free. For a lattice $A$ we write $\Orth(A)$ for
its group of isometries and $\SO(A)$ for those of determinant one. Chow groups are taken modulo rational
equivalence, with the coefficients indicated. The exterior product of cycle classes on the factors of a
product is written with the symbol $\times$, and a class on $S^n$ is identified with its pullbacks to
larger products when the factors are specified.
Over a field $k$, $\rho(S)$ denotes the rank of the N\'eron--Severi
group defined over $k$ and $\rho(S_{\kbar})$ the geometric Picard
number. Write $\Br(S)$ for the cohomological Brauer group and
$[\pt]$ for the degree-one generator of geometric top cohomology
with its dimension twist.

\subsection{The family and its invariants}\label{ssec:family}
All objects are functions of a parameter $\sigma=(b_1,b_2,c_1,c_2;t)$. Put
\begin{equation}\label{eq:f}
 Q(x,t,y)=x^2+t^2+y^2-x\,t\,y-4,\qquad
 f_\sigma(x,y)=(x-b_1)(x-b_2)(y-c_1)(y-c_2)\,Q(x,t,y),
\end{equation}
and, with $u=(u_1,u_2,u_3,u_4)=(b_1,b_2,c_1,c_2)$,
\begin{equation}\label{eq:LBD}
 L=t^2-4,\qquad B=\prod_{i=1}^4(u_i^2-4),\qquad D=\prod_{i,j\in\{1,2\}}Q(b_i,t,c_j),\qquad
 d_i=L\,(u_i^2-4)\quad(1\le i\le 4).
\end{equation}
The \emph{good locus} is the open subscheme
\begin{equation}\label{eq:U}
 \cU=\operatorname{Spec}\ZZ[\tfrac12][b_1,b_2,c_1,c_2,t]\bigl[\bigl((b_1-b_2)(c_1-c_2)\,B\,L\,D\bigr)^{-1}\bigr]
\end{equation}
of affine five-space over $\ZZ[\frac12]$. For a field $k$ of characteristic different from $2$ and
$\sigma\in\cU(k)$, the curve $f_\sigma=0$ in $\PP^1\times\PP^1$ has bidegree $(4,4)$ and exactly thirteen
ordinary double points (\cref{lem:nodes}); the minimal resolution $S=S_\sigma$ of the double cover
$w^2=f_\sigma(x,y)$ is a K3 surface (\cref{lem:K3}). It carries the covering involution
$\iota\colon w\mapsto -w$. For a prime $\ell$ different from the characteristic of $k$ we write
\begin{equation}\label{eq:NT}
 H_\ell=H^2_{\et}(S_{\kbar},\Zl(1)),\qquad N_\ell=H_\ell^{\iota=1},\qquad T_\ell=H_\ell^{\iota=-1},
\end{equation}
with the cup product form $\langle\ ,\ \rangle$. The lattice $N_\ell$ has rank $15$ and is spanned
rationally by the classes of fifteen curves, and $T_\ell$ has rank $7$; for odd $\ell$ both are unimodular
and $H_\ell=N_\ell\perp T_\ell$ (\cref{lem:NT}). Eight of the thirteen nodes come in four pairs, conjugate
over $k(\sqrt{d_i})$, and the Galois group $G_k=\Gal(\kbar/k)$ acts on $N_\ell$ through the characters
$\chi_{d_i}$, where $\chi_a$ denotes the quadratic character of $G_k$ attached to $\sqrt a$
(\cref{lem:galN}). The node characters and the determinant character give the following fields.
\begin{equation}\label{eq:fields}
 \delta_\sigma=\det\bigl(G_k\,|\,T_\ell\bigr)\colon G_k\to\{\pm1\},\qquad
 k_\nu=k(\sqrt{d_1},\sqrt{d_2},\sqrt{d_3},\sqrt{d_4}),\qquad k_\delta=k(\sqrt{BD}).
\end{equation}
We call $\delta_\sigma$ the \emph{orientation character}, $k_\nu$ the \emph{node field} and $k_\delta$ the
\emph{orientation field}; that $k_\delta$ is the field cut out by $\delta_\sigma$ is part of
\cref{thm:A}. The Galois group of a number field $K$ is denoted $G_K$, the geometric Picard number of
$S_\sigma$ is $\rho(S_{\sigma,\Kbar})$, and $\cl$ always denotes a cycle class map.

\subsection{Picard number, monodromy and orientation}\label{ssec:introA}
The first theorem identifies the orientation character on the whole family and exhibits a Zariski-dense
set of rational fibres on which the Picard number is the minimal one and the monodromy is as large as
possible. Let
\begin{equation}\label{eq:C}
 \cC=\bigl\{\sigma\in\QQ^5:\ \sigma\text{ is integral at }11\text{ and }13,\ \
 \sigma\equiv(0,3,1,3;1)\ \bmod 11\ \text{and}\ \bmod 13\bigr\}.
\end{equation}
The value of $(b_1-b_2)(c_1-c_2)BLD$ at $(0,3,1,3;1)$ is $1555200=2^8\cdot3^5\cdot5^2$, so
$\cC\subset\cU(\QQ)$; moreover $\cC$ contains $(0,3,1,3;1)+143\,\ZZ^5$ and is therefore Zariski dense in
affine five-space.

\begin{maintheorem}[Orientation, Picard number and monodromy]\label{thm:A}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every field $k$ of characteristic different from $2$, every $\sigma\in\cU(k)$ and every prime
$\ell\ne\operatorname{char}k$, the determinant of the Galois action on $T_\ell$ is
\begin{equation}\label{eq:deltaBD}
 \delta_\sigma=\chi_{B(\sigma)D(\sigma)} .
\end{equation}
\item For every $\sigma\in\cC$ one has $\rho(S_{\sigma,\Qbar})=15$, and the N\'eron--Severi lattice of
$S_{\sigma,\Qbar}$ is the lattice $N$ of rank $15$ and discriminant of absolute value $2^7$ generated by
the fifteen classes of \cref{lem:NT} and the five ramification curves.
\item For every number field $K$, every $\sigma\in\cU(K)$ with $\rho(S_{\sigma,\Kbar})=15$ and every
prime $\ell$, the Zariski closure of the image of $G_K$ in $\GL(T_\ell\otimes\Ql)$ is
\begin{equation}\label{eq:closure}
 \overline{\operatorname{im}\bigl(G_K\to \GL(T_\ell\otimes\Ql)\bigr)}^{\,\mathrm{Zar}}=
 \begin{cases}\Orth(T_\ell\otimes\Ql)&\text{if } BD\notin K^{\times2},\\[2pt]
 \SO(T_\ell\otimes\Ql)&\text{if } BD\in K^{\times2}.\end{cases}
\end{equation}
\item For every $\sigma\in\cC$ the product $B\,D\prod_{i\in J}d_i$ is not a rational square for any
subset $J\subseteq\{1,2,3,4\}$; equivalently $BD$ is not a square in the node field $\Qnu$, and the image
of $G_{\Qnu}$ in $\GL(T_\ell\otimes\Ql)$ is Zariski dense in $\Orth(T_\ell\otimes\Ql)$ for every $\ell$.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[ssec:proofA]{\textit{Proof of Theorem~\ref*{thm:A}.}}\par

Part (b) is obtained from point counts over the fields with $11^j$ and $13^j$ elements, $j\le4$, and a
discriminant argument that does not use the Tate conjecture; it is formulated as a criterion valid over
any number field in \cref{prop:twoprime}. Part (c) uses Zarhin's description of the Hodge
group of a K3 surface and the Mumford--Tate conjecture for K3 surfaces. Part (a) is proved here by an
independent argument (\cref{prop:orientation}): the orientation character is the Kummer character of a
unit of the coordinate ring of $\cU$, the group of such units modulo squares has eighteen generators,
and the exponents are determined by just eighteen Frobenius determinants over $\FF_7$ and $\FF_{11}$.

\emph{Relation to earlier results.} The family, the lattice computation and the formula
\eqref{eq:deltaBD} are due to \cite[\S8, Proposition~8.1 and Theorem~8.2]{XV}; the proof of
\eqref{eq:deltaBD} given below is independent of that source. The rational-volume arguments of \cite{XV}
use a geometric comparison or a Hodge input (see \cref{ssec:XV}).
Here parts (b)--(d) exhibit a dense set $\cC$ of explicit rational
parameters of geometric Picard number fifteen independently of any
volume construction. The method for
(b) is the two-prime method of van Luijk~\cite{vL07} in the refined form of Elsenhans and
Jahnel~\cite{EJ11a,EJ11b}, where discriminants are compared; here the comparison is made on the
anti-invariant part and needs no knowledge of the N\'eron--Severi lattices of the reductions.

\subsection{Integral Tate classes on all powers}\label{ssec:introB}
For a number field $K$, a parameter $\sigma\in\cU(K)$, a prime $\ell$ and integers $n\ge1$, $c\ge0$
consider the cycle class map with $\Zl$-coefficients on the $n$-th power of $S=S_\sigma$,
\begin{equation}\label{eq:clmap}
 \cl^{\,n,c}_{K,\ell}\colon\ \CH^c(S^n_K)\otimes\Zl\longrightarrow
 H^{2c}_{\et}\bigl(S^n_{\Kbar},\Zl(c)\bigr)^{G_K}.
\end{equation}
The second theorem treats the fields over which the orientation character survives on the node field.

\begin{maintheorem}[Integral Tate classes without a volume cycle]\label{thm:B}
Let $K$ be a number field and $\sigma\in\cU(K)$ with $\rho(S_{\sigma,\Kbar})=15$. Assume that
$BD\notin(\Knu)^{\times2}$, that is, $\Kdel\not\subseteq\Knu$. Then for every odd prime $\ell$ and all
$n\ge1$, $c\ge0$ the map \eqref{eq:clmap} is surjective:
\begin{equation}\label{eq:Bsurj}
 \cl^{\,n,c}_{K,\ell}\bigl(\CH^c(S^n_K)\otimes\Zl\bigr)=H^{2c}_{\et}\bigl(S^n_{\Kbar},\Zl(c)\bigr)^{G_K}.
\end{equation}
With $\Ql$-coefficients the same holds for every prime $\ell$, including $\ell=2$. More precisely, for odd $\ell$ the
right-hand side of \eqref{eq:Bsurj} is the $\Zl$-module generated by the averages over $\Gal(\Knu/K)$
of the exterior products of the classes
\begin{equation}\label{eq:gens}
 1\in H^0,\qquad [\pt]\in H^4(2),\qquad \cl(D_1),\dots,\cl(D_{15})\in N_\ell,\qquad
 \beta=\cl\bigl(\tfrac12(\Delta_S-\Gamma_\iota)\bigr)\in T_\ell\otimes T_\ell ,
\end{equation}
where $D_1,\dots,D_{15}$ are the fifteen curves of \cref{lem:NT}, $\Delta_S$ is the diagonal and
$\Gamma_\iota$ the graph of $\iota$. In particular all this holds for every $\sigma\in\cC$ and $K=\QQ$.
\end{maintheorem}
\noindent\hyperref[ssec:proofB]{\textit{Proof of Theorem~\ref*{thm:B}.}}\par

\emph{Relation to earlier results.} For a single K3 surface over a number field the Tate conjecture for
divisors is known \cite{Tan90,Tan95,And96}, and so is the Mumford--Tate conjecture. For powers $S^n$
the connected-group calculation leaves a specific rational Hodge
class to consider in transcendental rank seven. The volume form of
$T$ is a Hodge class on $S^7$ outside the algebra generated by
divisors and $\beta$, since the latter have even transcendental
degree. Its behaviour over a specified number field also depends on
the component group. Special cases of
the Hodge conjecture for powers of K3 surfaces are known, see \cite{Sch10,Var24,RM08}. In \cite{XV} the
algebraicity of the volume class is derived for the present family from an auxiliary hypothesis
\cite[Theorem~9.1]{XV} or from a period condition \cite[Theorems~11.2 and 12.1, Theorem~D]{XV}, with
rational coefficients. \Cref{thm:B} is of a different nature: over the fields in question the volume
class is not Galois invariant, so that no such cycle is needed; the conclusion is unconditional, holds for
all $n$ and $c$ at once, and holds with $\Zl$-coefficients for every odd $\ell$. The argument uses a statement in integral
invariant theory (\cref{prop:saturation}): for a unimodular lattice over $\Zl$, $\ell$ odd, the
$\Zl$-span of the products of the form is saturated in every tensor power. We construct simultaneous
bases for the two orthogonal characters using a characteristic-zero bound and an integral triangular minor.

\subsection{The orientation field}\label{ssec:introC}
Over a field $K$ with $BD\in(\Knu)^{\times2}$ the group $G_{\Knu}$ acts on $T_\ell$ through the special
orthogonal group and a new invariant appears. Fix a $\Zl$-basis $t_1,\dots,t_7$ of $T_\ell$ and put
\begin{equation}\label{eq:Omega}
 \Omega_\ell=\sum_{\pi\in\mathfrak S_7}\sgn(\pi)\;t_{\pi(1)}\otimes\dots\otimes t_{\pi(7)}
 \ \in\ T_\ell^{\otimes7}\ \subset\ H^{14}_{\et}\bigl(S^7_{\Kbar},\Zl(7)\bigr).
\end{equation}
The map from the exterior power sends an elementary wedge to the
signed sum of the corresponding pure tensors. Composing with projection
back to the exterior power multiplies by $7!$, so these two procedures
must be distinguished even at odd primes.
The tensor $\Omega_\ell$ is a generator of the image of $\wedge^7T_\ell$, well defined up to a unit, and
$g\,\Omega_\ell=\delta_\sigma(g)\,\Omega_\ell$ for $g\in G_K$. The third theorem measures exactly what
the algebraicity of this single class is worth.

\begin{maintheorem}[The orientation field]\label{thm:C}
Let $K$ be a number field, $\sigma\in\cU(K)$ with $\rho(S_{\sigma,\Kbar})=15$, and assume that
$BD\in(\Knu)^{\times2}$, that is, $\Kdel\subseteq\Knu$. Let $\ell$ be an odd prime.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all $n,c$ the $\Zl$-module $H^{2c}_{\et}(S^n_{\Kbar},\Zl(c))^{G_{\Knu}}$ is generated by the
exterior products of the classes \eqref{eq:gens} and of at most one copy of $\Omega_\ell$.
\item Define $\nu=\nu_\ell(\sigma,K)\in\{0,1,2,\dots\}\cup\{\infty\}$ by
\begin{equation}\label{eq:nu}
 \cl\bigl(\CH^7(S^7_{\Knu})\otimes\Zl\bigr)\cap\Zl\,\Omega_\ell=\ell^{\,\nu}\,\Zl\,\Omega_\ell
 \qquad(\text{with }\ell^\infty=0).
\end{equation}
Then $\coker\bigl(\cl^{\,7,7}_{\Knu,\ell}\bigr)\cong\Zl/\ell^{\nu}\Zl$, and if $\nu<\infty$ then
\begin{equation}\label{eq:killed}
 \ell^{\,\nu}\cdot\coker\bigl(\cl^{\,n,c}_{K,\ell}\bigr)=0\qquad\text{for all }n\ge1,\ c\ge0 .
\end{equation}
In particular, if some $z\in\CH^7(S^7_{\Knu})\otimes\Zl$ has class $a\,\Omega_\ell$ with
$a\in\Zl\setminus\{0\}$, then every cokernel is killed by the $\ell$-part of $a$.
\item The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item $\cl^{\,n,c}_{K,\ell}$ is surjective for all $n$ and $c$;
\item $\cl^{\,n,c}_{\Knu,\ell}$ is surjective for all $n$ and $c$;
\item $\nu_\ell(\sigma,K)=0$, that is, $\Omega_\ell$ is a $\Zl$-linear combination of classes of
algebraic cycles of codimension $7$ on $S^7_{\Knu}$;
\item $\cl^{\,7+r,\,7+r}_{K,\ell}$ is surjective, where $r$ is the least cardinality of a set
$J\subseteq\{1,2,3,4\}$ with $BD\prod_{i\in J}d_i\in K^{\times2}$.
\end{enumerate}
\item With $\Ql$-coefficients, for any prime $\ell$ (including $\ell=2$): the map
$\cl^{\,n,c}_{K,\ell}\otimes\Ql$ is surjective for all $n,c$ if and only if a generator of
$\wedge^7(T_\ell\otimes\Ql)$ lies in $\cl(\CH^7(S^7_{\Knu}))\otimes\Ql$, that is, if and only if the
Tate conjecture holds for $S^7_{\Knu}$ in codimension $7$; for odd $\ell$ this is the condition
$\nu_\ell(\sigma,K)<\infty$.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[ssec:proofC]{\textit{Proof of Theorem~\ref*{thm:C}.}}\par

Thus a single cycle on $S^7$ controls all powers, and its index in the determinant line controls the
integral statement. \Cref{thm:B,thm:C} together cover every number field $K\supseteq\QQ(\sigma)$ when the geometric Picard number is fifteen. The
analogous statement for Hodge classes on the complex fibres is \cref{rem:hodge}.
In \cref{prop:ann,prop:mult} we compute the annihilator over $K$ for each pair $(n,c)$, identify
the first non-zero obstruction when $\nu>0$ and obtain exact multiplicities outside an explicit finite
set of primes for each pair.
\emph{Relation to earlier results.} That the Hodge and Tate conjectures for powers of a K3 surface with
real multiplication by $\QQ$ and transcendental lattice of odd rank reduce to the algebraicity of the
determinant class is well known in the rational setting and underlies \cite[\S\S9--12]{XV}. New here are
the integral form, the exact cokernel in part (b), the descent from $\Knu$ to $K$ in (c), and
the fact that the criterion is sharp. \cite[Theorem~D]{XV} asserts the algebraicity of the volume class
with rational coefficients; \cref{cor:conditional} records what follows from it and what remains open,
namely the value of $\nu_\ell$. The coefficient in
\cite[Theorem~15.5]{XV} uses the exterior quotient. Its factorial
must be removed as in \cref{kten:test}.

\subsection{One test for all extensions}
For a smooth projective variety $X$ over a number field $F$, write
$D^c_\ell(X/F)$ for the cokernel of its cycle map into integral
Galois invariants in degree $2c$ and twist $c$, with coefficients
$\Zl$. For $S=S_\sigma$ of geometric Picard number fifteen over $K$,
let $E=K_\delta$ and let
\[
 \mathfrak v_\ell(S/E)=
 \{a\in\Zl:a\Omega_\ell\in\cl(\CH^7(S_E^7)\otimes\Zl)\}.
\]
This is the ideal measured over the orientation field itself. Its
definition uses the signed sum in the tensor power. In particular,
the zero ideal is allowed.

\begin{maintheorem}[A common annihilator and one test over the base]\label{universal}
For every such $S/K$ and every odd prime $\ell$,
\[
 \bigcap_{[F:K]<\infty}\ \bigcap_{n\ge1,\ c\ge0}
 \operatorname{Ann}_{\Zl}D^c_\ell(S_F^n/F)
     =\mathfrak v_\ell(S/E).
\]
If $E\subseteq K_\nu$, the same annihilator is attained over $K$ in
the single bidegree $(n,c)=(7+r,7+r)$ of \cref{thm:C}(c).
If $E\not\subseteq K_\nu$, let $Z$ be the blow-up of $\PP^2_K$
at any closed point of residue field $E$. Then
\[
  D^8_\ell((Z\times S^7)/K)\ \simeq\ \Zl/\mathfrak v_\ell(S/E).
\]
In the second case the vanishing of this last group is equivalent
both to integral surjectivity on all powers of $S$ over all finite
extensions of $K$ and to integral surjectivity on every
$Z^m\times S^n$ over $K$, in every codimension.
\end{maintheorem}
\noindent\hyperref[proof:universal]{\textit{Proof of Theorem~\ref*{universal}.}}\par

The use of a rational surface to encode a finite extension is the
construction of \cite[Theorem~9.2]{Pind}. Here we identify a single
quadratic extension and a single cyclic module in codimension eight
by using the determinant character. The annihilator identity also applies if
some cokernel has positive rank.

\subsection{Reductions modulo primes}\label{ssec:introD}
Let $K$ be a number field and $\sigma\in\cU(K)$. A prime $\fp$ of $K$ is called \emph{good} if its residue
characteristic $p$ is odd and $\sigma$ extends to a point of $\cU$ over the local ring at $\fp$. The
reduction $S_\fp$ is then a K3 surface over the residue field $\FF_\fp=\Fq$, and the geometric Frobenius
$g_\fp$ acts on $T_\ell$ ($\ell\ne p$) as an isometry whose characteristic polynomial does not depend on
$\ell$ and has the form
\begin{equation}\label{eq:Pfp}
 P_\fp(X)=\det(X-g_\fp\,|\,T_\ell)=(X-\delta_\fp)\prod_{i=1}^3(X-\lambda_i)(X-\lambda_i^{-1}),
 \qquad \delta_\fp=\chi_{BD}(\Frob_\fp)\in\{\pm1\},
\end{equation}
see \cref{lem:orthpoly}. We also use the sextic with leading coefficient $q$,
\begin{equation}\label{eq:Phi}
 \Phi_\fp(X)=q\,\frac{P_\fp(X)}{X-\delta_\fp}=q\prod_{i=1}^3(X-\lambda_i)(X-\lambda_i^{-1}) .
\end{equation}

\begin{maintheorem}[Reductions]\label{thm:D}
Let $K$ be a number field and $\sigma\in\cU(K)$ with $\rho(S_{\sigma,\Kbar})=15$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The set $\cP=\cP(\sigma,K)$ of good primes $\fp$ for which $\lambda_1,\lambda_2,\lambda_3$ are
multiplicatively independent has natural density one.
\item For $\fp\in\cP$ and every $h\ge1$,
\begin{equation}\label{eq:rank}
 \rho\bigl(S_\fp\otimes\FF_{q^h}\bigr)=11+\sum_{i=1}^4\mathbf 1\bigl[\chi_{d_i}(\Frob_\fp)^h=1\bigr]
 +\mathbf 1\bigl[\delta_\fp^{\,h}=1\bigr],\qquad \rho\bigl(S_\fp\otimes\overline{\FF}_q\bigr)=16 .
\end{equation}
\item For $\fp\in\cP$, every $h\ge1$ and all $n,c$, the cycle class map
\[
 \CH^c\bigl(S^n_\fp\otimes\FF_{q^h}\bigr)\otimes\Ql\longrightarrow
 H^{2c}_{\et}\bigl(S^n_\fp\otimes\overline{\FF}_q,\Ql(c)\bigr)^{g_\fp^h=1}
\]
is surjective for every $\ell\ne p$, and it is surjective with $\Zl$-coefficients for every prime
$\ell\nmid 2p$ modulo which $P_\fp$ is separable.
\item For $\sigma\in\cC$ and $K=\QQ$ the primes $11$ and $13$ belong to $\cP$, with
\begin{equation}\label{eq:Phi1113}
\begin{aligned}
 \Phi_{11}&=11X^6+20X^5+33X^4+32X^3+33X^2+20X+11,&\delta_{11}&=+1,\\
 \Phi_{13}&=13X^6-16X^5+15X^4-8X^3+15X^2-16X+13,&\delta_{13}&=-1,
\end{aligned}
\end{equation}
Picard numbers $14$ and $13$ over $\FF_{11}$ and $\FF_{13}$, and the integral statement of \textup{(c)}
holds for all $\ell\notin\{2,5,11,733\}$ at $p=11$ and all $\ell\notin\{2,3,11,13,373\}$ at $p=13$.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[ssec:proofDab]{\textit{Proof of Theorem~\ref*{thm:D}.}}\par

\emph{Relation to earlier results.} That the geometric Picard number of the reductions is at least
$\rho+1=16$ at every prime, with equality on a set of density one after a finite extension of the base
field, is a theorem of Charles \cite[Theorem~1]{Ch14}; density statements over the given field are due to
Huang \cite{Hu26}, and the jump phenomenon was studied in \cite{CEJ20}. Part (a) is stronger than equality
of Picard numbers: it gives multiplicative independence of the Frobenius eigenvalues over $K$ itself,
which is what the statements on powers require. The Tate conjecture for powers of ordinary K3 surfaces
over finite fields with $\Ql$-coefficients is due to Zarhin \cite{Zar96}; the $\Zl$-statement in (c)
is strengthened below to include repeated residual roots. The density-one set is far from containing all good primes:
for the fibre $\sigma_0=(0,3,1,3;1)$ only the eight primes $7,11,13,37,47,59,71,79$ among the nineteen
good primes $p\le79$ belong to it (\cref{sec:S0}).

The following identity holds for every fibre over a finite field and explains this scarcity.

\begin{maintheorem}[An Artin--Tate identity]\label{thm:E}
Let $q$ be a power of an odd prime, $\sigma\in\cU(\Fq)$, let $\eta$ be the quadratic character of
$\Fq^\times$, $\delta=\eta(BD)$, $m=\#\{i:\eta(d_i)=-1\}$, and let $\Phi$ be the sextic \eqref{eq:Phi}
of $S_\sigma$. Let $S^\flat$ denote $S_\sigma$ if $\delta=-1$ and the quadratic twist
$\varepsilon w^2=f_\sigma$, $\eta(\varepsilon)=-1$, if $\delta=+1$. Then
\begin{equation}\label{eq:AT}
 \Phi(-\delta)=2^{\,6-m}\,j^2\quad\text{for an integer }j\ge0,\qquad
 j^2=\lvert\Br(S^\flat)\rvert\ \text{ if } j\ne0,
\end{equation}
and $j=0$ if and only if $\rho(S^\flat)>15-m$. In particular $0\le j^2\le 2^{m}q$.
\end{maintheorem}
\noindent\hyperref[ssec:proofE]{\textit{Proof of Theorem~\ref*{thm:E}.}}\par

\emph{Relation to earlier results.} Restrictions on the value at $-1$ of the characteristic polynomial of
Frobenius on middle cohomology were established by Elsenhans and Jahnel \cite{EJ15}, and the use of the
Artin--Tate formula to compute discriminants of N\'eron--Severi lattices goes back to
\cite{EJ11b}. \Cref{thm:E} is the refinement adapted to the splitting $H_\ell=N_\ell\perp T_\ell$ of the
present family; it turns the value $\Phi(-\delta)$ into the order of a Brauer group and shows that this
value lies in a set of at most $1+\lfloor\sqrt{2^mq}\rfloor$ integers. It has been confirmed on all
$1140$ fibres over $\FF_7$, on samples over $\FF_{11}$ and $\FF_{13}$, and on the fibre $\sigma_0$ at
nineteen primes (\cref{sec:S0,sec:code}).

\subsection{A finite test at inseparable reductions of the Frobenius polynomial}

The separability condition in \cref{thm:D} can be weakened substantially.
Use $g$ for normalized geometric Frobenius on $T_\ell$ over $\Fq$.
Call its reduction \emph{cyclic} if its minimal polynomial has degree seven.
Let $\Omega$ generate the alternating line in $T_\ell^{\otimes7}$.
For $h\ge1$ put
\[
 u_h=\min\{a\ge0:\ell^a\Omega\text{ is a cycle class over }\FF_{q^{2h}}
       \text{ with }\Zl\text{-coefficients}\}.
\]
Let $E_h$ be the least nonnegative $a$ such that $\ell^a$ kills the
cokernels in \cref{thm:D}\,\textup{(c)} with $\Zl$-coefficients
simultaneously for all $n,c$ over $\FF_{q^h}$. Use $+\infty$ for an empty minimum.

\begin{maintheorem}[Cyclic Frobenius]\label{thm:cyclic}
Let $\sigma\in\cU(\Fq)$, let $\lambda_1,\lambda_2,\lambda_3$
in \eqref{eq:Pfp} be multiplicatively independent and let $\ell\nmid 2q$.
Suppose $\bar g$ is cyclic and $\ell\nmid\Phi(-\delta)$.
Set $e=v_\ell(\Phi(\delta))$, and let $m$ be as in \cref{thm:E}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all $h\ge1$,
\[
 0\le u_h\le e,\qquad
 E_h=\begin{cases}
 u_h&\delta^h=1\text{ or }m>0,\\
 0&\delta^h=-1\text{ and }m=0 .
 \end{cases}
\]
In the first case $E_h$ is detected on $S^7$ if $\delta^h=1$,
and on $S^8$ otherwise, in middle codimension.
\item If $2\delta$ is a simple root modulo $\ell$ of the trace cubic
$R$ defined by $\Phi(X)=X^3 R(X+X^{-1})$, the test in \textup{(a)}
reduces to the third or fourth power, respectively.
\item For $\sigma_0=(0,3,1,3;1)$ and $p=7,47,79$, integral surjectivity
holds in all powers, all codimensions and over all finite extensions
for \emph{every} $\ell\nmid2p$. For every $\sigma\in\cC$, at $p=11,13$
the only remaining odd primes $\ell\ne p$ are $5,3$, respectively.
In these two cases $e=1$ and \textup{(b)} applies.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[sec:cyclic]{\textit{Proof of Theorem~\ref*{thm:cyclic}.}}\par

The proof in \cref{sec:cyclic} uses covariants of one skew-adjoint matrix.
Its even-degree part works in every odd rank. It distinguishes the exact index
of products of divisors and Frobenius correspondences from the possibly
smaller index for all cycles. The test concerns integral classes over
a specified finite field. For geometric rational detection on arbitrary
K3 surfaces compare \cite{LiDet}. We also treat products with varieties
whose even cohomology is a summand of permutation modules, in the
direction of \cite{Pind}.

For comparison, the square over a finite field is covered with
rational coefficients by Ito, Ito and Koshikawa \cite{IIK}.
A rational criterion for products of several transcendental structures
is given in \cite[Theorem~20.1]{XV}. The exterior projection of
determinant tensors formed from inputs of bounded degree is studied
in \cite{Bounded}. Here we work with the image of the integral cycle
map over the designated field, and use the primitive alternating
sum as generator.
\subsection{Prior work and the rational volume}\label{ssec:XV}
For the convenience of the reader we state precisely how the present results are positioned with respect
to \cite{XV}, which also treats cycles on powers of these surfaces. The results of \cite{XV}
that overlap with the present text are: the description of the family and its nodes \cite[\S8.1]{XV};
the lattice statement \cite[Proposition~8.1]{XV} used here for the
rank and the discriminant group, and the formula $\det=\chi_{BD}$ \cite[Theorem~8.2]{XV}. What is needed of them is proved below
(\cref{sec:geometry,sec:orientation}), so that the text is self-contained. The following results of
\cite{XV} are \emph{not} used in the proofs of \cref{thm:A,thm:B,thm:C,universal,thm:D,thm:E}:
\begin{itemize}
\item \cite[Theorem~9.1 and Corollary~9.2]{XV}, which assume a rational Hodge statement, called (QH)
there, taken from an earlier preprint, and deduce the rational Hodge conjecture for all powers, the
algebraicity of the volume class and potential Tate classes;
\item \cite[Theorem~11.2]{XV}, which replaces (QH) by a period condition called (C) there, and
\cite[Theorem~12.1]{XV}, which asserts that (C) holds; \cite[Theorem~D]{XV}, which states the resulting
algebraicity of the volume class over the orientation field; and the index statements of
\cite[\S15]{XV}.
\end{itemize}
We keep the rational-volume input explicit in \cref{cor:conditional}.
The integral criterion and the annihilator theorem also apply when the
ideal of algebraic multiples is zero.

\subsection{Detecting the ideal}
Does a given invariant tensor need a volume, and if so which multiples
of the volume are algebraic? The first answer can change on taking
a product, even over the same base field. In \cref{kten:section,mixed9}
we isolate the same ideal by products of twists and by a complementary
class on a threefold. For the central fibre, \cref{kten:test}
gives an intersection test and \cref{kten:trace} a sufficient condition
for a unit via a correspondence. Neither computes the numerical minimum
in the absence of a cycle. For a specific example consider the blow-up
$Y$ of $\PP^3_\QQ$ at five degree-two points over each of
$\QQ(\sqrt{2})$, $\QQ(\sqrt{-1})$, $\QQ(\sqrt{7})$ and
$\QQ(\sqrt{-14})$, with all centres distinct. We show in
\cref{mix:blowup,eight9} that the simultaneous question for the
products of $Y$ and $S_{\sigma_0}$ is detected in codimension ten on
$Y^2\times S_{\sigma_0}^8$. The multiplicity is 800 even if the
volume quotient itself vanishes.
\section{Proof strategy and dependencies}\label{sec:method}

The main theorems rely on the geometry of the double cover, which provides explicit
algebraic classes and a formula for Frobenius traces; exact point counts over small finite fields; and
general theorems on K3 surfaces, on invariants of orthogonal groups, on densities of Frobenius elements
and on Brauer groups. The dependencies are displayed in \cref{fig:deps}.

\emph{Geometry} (\cref{sec:geometry}). The branch curve consists of four lines and a curve of bidegree $(2,2)$ with a node and has
thirteen nodes. The second cohomology of $S$ splits under the covering involution into a part $N$ of rank
$15$ spanned by classes of curves, on which the Galois group acts through four explicit quadratic
characters, and a part $T$ of rank $7$. For odd $\ell$ both parts are unimodular over $\Zl$, and the form
of $T$, as an element of $T_\ell\otimes T_\ell$, is the class of the cycle
$\tfrac12(\Delta_S-\Gamma_\iota)$. A count of points on the double cover expresses the traces of
Frobenius on $T$ as character sums.

\emph{Orientation} (\cref{sec:orientation}). Since Galois acts on $T$ by isometries, the characteristic
polynomial of a Frobenius element has the form $(X-\delta)\cdot(\text{reciprocal sextic})$, and the sign
$\delta$ can be read off from four traces. The discriminant groups
show that the third Newton coefficient is always odd in this family. As a function of the parameter, $\delta$ is a quadratic
character of the fundamental group of the parameter space, hence the Kummer character of a unit; the
units form a group with eighteen generators modulo squares, and a linear system over $\FF_2$ built from
computed signs determines the unit to be $BD$.

\emph{Picard number and monodromy} (\cref{sec:picard}). An algebraic class in $T$ is fixed by a positive power of every Frobenius
element, since it is defined over a finite extension. If at two primes the eigenvalue
$\delta$ is simple and is the only root of unity, any such nonzero class spans the $\delta$-eigenline of both; its orthogonal
complement is then a quadratic space of rank $6$ whose discriminant is computed, modulo squares, by either
Frobenius element as $\Phi(1)\Phi(-1)$. Two different square classes give a contradiction. With Picard
number fifteen, the theorems of Zarhin and of Tankeev and Andr\'e identify the connected monodromy group
as $\SO(T)$, and the orientation character decides between $\SO$ and $\Orth$.

\emph{Invariants} (\cref{sec:invariants,sec:cycles}). Invariants of $\Orth(T)$ in tensor powers are
spanned by products of the form; invariants of $\SO(T)$ require in addition the determinant tensor. Over
$\Zl$ one must show that these tensors span a saturated lattice. We use the least
coordinates of tensors indexed by standard tableaux to exhibit a unit minor. Cycles are then written down for every invariant except the determinant tensor, and brought from
the node field to the base field by averaging over a group of order a power of $2$. For the orientation
field, contracting an invariant class against divisors with self-intersection $-4$ recovers the
determinant tensor, which makes the criterion sharp.

\emph{Reductions} (\cref{sec:reductions,sec:brauer}). Multiplicative relations between Frobenius
eigenvalues are governed by their valuations above $p$, which take finitely many values; by Kronecker's
theorem a failure of independence forces one of finitely many algebraic relations, which define a proper
closed subset of the orthogonal group, and Rajan's algebraic form of the Chebotarev theorem gives density
zero. At primes with independent eigenvalues every Tate class on a power is a product of divisor classes
and of components of the form of $T$ cut out by polynomials in Frobenius. Finally the Artin--Tate formula,
applied to the surface or its quadratic twist, computes one value of the sextic in terms of the
discriminant of an explicit lattice and the order of a Brauer group.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\footnotesize, inner sep=3pt, text width=#1},
  box/.default=31mm,
  thm/.style={draw, fill=black!5, very thick, rounded corners=2pt, align=center, font=\footnotesize\bfseries, inner sep=4pt, text width=22mm},
  ext/.style={draw=citeblue, dashed, rounded corners=2pt, align=center, font=\footnotesize, inner sep=3pt, text width=#1},
  ext/.default=31mm,
  arr/.style={-{Stealth[length=2mm]}, semithick}]
\node[box=38mm] (geo) at (4.0,0) {\cref{sec:geometry}: nodes, lattices $N$, $T$,\\ class $\beta$, trace formula};
\node[box=32mm] (cnt) at (8.5,0) {point counts $s_j$\\ (\cref{comp:1113,comp:orientation})};
\node[ext=36mm] (lit1) at (12.8,0) {Zarhin; Tankeev, Andr\'e\\ (Hodge group, Mumford--Tate)};
\node[ext=25mm] (fft) at (1.4,-2.1) {Schur--Weyl,\\ tableau minors};
\node[box=27mm] (ori) at (4.9,-2.1) {\cref{prop:orientation}:\\ $\delta=\chi_{BD}$};
\node[box=27mm] (two) at (8.3,-2.1) {\cref{prop:twoprime}:\\ two-prime criterion};
\node[box=27mm] (mon) at (11.9,-2.1) {\cref{prop:monodromy}:\\ monodromy};
\node[box=25mm] (sat) at (1.4,-4.3) {\cref{prop:saturation}:\\ saturation};
\node[thm] (A) at (6.6,-4.3) {\cref{thm:A}};
\node[ext=31mm] (raj) at (10.3,-4.3) {Kronecker; Rajan, Serre\\ (\cref{lem:relations,lem:locus})};
\node[ext=24mm] (tate) at (13.9,-4.3) {Tate conjecture\\ for K3 over $\Fq$};
\node[thm] (B) at (1.4,-6.6) {\cref{thm:B}};
\node[thm] (C) at (4.7,-6.6) {\cref{thm:C}};
\node[thm] (D) at (9.2,-6.6) {\cref{thm:D}};
\node[thm] (E) at (13.3,-6.6) {\cref{thm:E}};
\node[ext=33mm] (at) at (13.3,-8.5) {Artin--Tate (Milne);\\ Liu--Lorenzini--Raynaud;\\ Nikulin};
\draw[arr] (geo) -- (ori);
\draw[arr] (geo) -- (two);
\draw[arr] (cnt) -- (ori);
\draw[arr] (cnt) -- (two);
\draw[arr] (lit1) -- (mon);
\draw[arr] (ori) -- (A);
\draw[arr] (two) -- (A);
\draw[arr] (mon) -- (A);
\draw[arr] (fft) -- (sat);
\draw[arr] (sat) -- (B);
\draw[arr] (sat) -- (C);
\draw[arr] (A) -- (B);
\draw[arr] (A) -- (C);
\draw[arr] (A) -- (D);
\draw[arr] (raj) -- (D);
\draw[arr] (tate) -- (D);
\draw[arr] (tate) -- (E);
\draw[arr] (at) -- (E);
\end{tikzpicture}
\caption{Dependencies. Thick boxes are the main theorems; dashed boxes are results quoted from the
literature. \Cref{thm:A} contains \cref{prop:orientation,prop:monodromy} and supplies the fibres to which
\cref{thm:B,thm:C,thm:D} apply; \cref{prop:monodromy} uses \cref{prop:orientation}; the geometry of
\cref{sec:geometry} and \cref{prop:orientation} are used in all proofs.}\label{fig:deps}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
 box/.style={draw,rounded corners,align=center,text width=37mm,
 inner sep=3pt,minimum height=11mm,font=\footnotesize},
 ext/.style={box,dashed,draw=citeblue},
 main/.style={box,very thick,fill=black!5},edge/.style={-{Stealth[length=1.5mm]}}]
\node[box] (d) at (0,0) {Independence and Tate\\\cref{thm:D}};
\node[box] (co) at (0,-1.9) {Cyclic lattice\\\cref{sec:cyclic}};
\node[main] (f) at (0,-3.8) {Cyclic Frobenius\\\cref{thm:cyclic}};
\node[box] (v) at (4.7,0) {Volume and descent\\\cref{thm:C,prop:ann}};
\node[box] (ideal) at (4.7,-1.9) {Volume ideal\\\cref{kten:base,kten:test}};
\node[main] (mix) at (4.7,-3.8) {Mixed powers\\\cref{mixedthm9,eight9}};
\node[ext] (qh) at (9.4,0) {Conditional Hodge\\input \cite{kten:KS}};
\node[box] (bound) at (9.4,-1.9) {Conditional uniformity\\\cref{kten:unif}};
\node[box] (blo) at (9.4,-3.8) {Blow-up calculation\\\cref{mix:blowup}};
\draw[edge] (d)--(co); \draw[edge] (co)--(f);
\draw[edge] (v)--(ideal); \draw[edge] (ideal)--(mix);
\draw[edge] (qh)--(bound); \draw[edge] (ideal)--(bound);
\draw[edge] (blo)--(mix);
\end{tikzpicture}
\caption{Separate uses of the finite-field and volume arguments.
Theorem~\ref{universal} uses \cref{thm:B,thm:C,prop:ann} and
\eqref{kten:base}. The dashed hypothesis is used only for a
uniform numerical annihilator as the surface varies.}
\end{figure}
\section{The surfaces and their second cohomology}\label{sec:geometry}

This section constructs the K3 surfaces $S_\sigma$, describes the invariant and anti-invariant parts of
their second cohomology together with the Galois action, identifies the algebraic class that represents
the form on the anti-invariant part, and proves the point-count formula used in all computations. Until
\cref{ssec:trace}, $k$ is a field of characteristic different from $2$ with separable closure $\kbar$,
and $\sigma=(b_1,b_2,c_1,c_2;t)\in\cU(k)$.

\subsection{The branch curve}\label{ssec:branch}
The double cover is branched along a reducible curve; its singular points decide everything. Let
$A_1,A_2\subset\PP^1\times\PP^1$ be the lines $x=b_1$, $x=b_2$, let $A_3,A_4$ be the lines $y=c_1$,
$y=c_2$, and let $C$ be the closure of the affine conic $Q(x,t,y)=0$; thus $A_i$ is the line on which the
coordinate attached to $u_i$ takes the value $u_i$. The branch curve is
\begin{equation}\label{eq:branch}
 \mathfrak B=A_1+A_2+A_3+A_4+C ,
\end{equation}
of bidegree $(4,4)$; in bihomogeneous coordinates $x=X_1/X_0$, $y=Y_1/Y_0$ the curve $C$ is given by
\begin{equation}\label{eq:Qhom}
 X_1^2Y_0^2+X_0^2Y_1^2-t\,X_0X_1Y_0Y_1+(t^2-4)\,X_0^2Y_0^2=0 .
\end{equation}

\begin{lemma}[Nodes]\label{lem:nodes}
The curve $\mathfrak B$ is reduced and its singular points are exactly the following thirteen ordinary
double points:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the four \emph{grid nodes} $G_{ij}=A_i\cap A_j=(b_i,c_{j-2})$, $i\in\{1,2\}$, $j\in\{3,4\}$, which are
$k$-rational;
\item for each $i\in\{1,2,3,4\}$ the two points $P_i^{+},P_i^{-}$ of $A_i\cap C$; they are rational over
$k(\sqrt{d_i})$ and are exchanged by its non-trivial automorphism when $d_i\notin k^{\times2}$;
\item the point $P_\infty=(\infty,\infty)$, a node of $C$, which is $k$-rational and whose two branches are
rational over $k(\sqrt L)$.
\end{enumerate}
The curve $C$ is geometrically irreducible, of arithmetic genus one, with $P_\infty$ as its only singular
point.
\end{lemma}

\begin{proof}
\emph{Intersections of the lines.} $A_1\cap A_2=\emptyset=A_3\cap A_4$ because $b_1\ne b_2$ and
$c_1\ne c_2$, and $A_i\cap A_j$ is the single transversal point $(b_i,c_{j-2})$ for $i\le2<j$.

\emph{Intersections of a line with $C$.} On $A_i$, $i\in\{1,2\}$, the equation $Q(b_i,t,y)=0$ reads
\begin{equation}\label{eq:quadnode}
 y^2-b_i\,t\,y+(b_i^2+t^2-4)=0,\qquad
 \text{discriminant}\quad b_i^2t^2-4(b_i^2+t^2-4)=(b_i^2-4)(t^2-4)=d_i .
\end{equation}
Since $d_i\ne0$ there are two distinct solutions $y=\tfrac12(b_it\pm\sqrt{d_i})$, the intersection is
transversal, and the two points are conjugate over $k(\sqrt{d_i})$. Setting $X_0=0$ in \eqref{eq:Qhom}
gives $X_1^2Y_0^2=0$, so $C$ has no point with $x=\infty$ and $y$ finite and, by symmetry, none with
$y=\infty$ and $x$ finite: $A_i\cap C$ consists of the two affine points just found. The lines $A_3,A_4$
are treated in the same way, with $d_3,d_4$.

\emph{Singular points of $C$.} In the affine plane, $\partial Q/\partial x=2x-ty$ and
$\partial Q/\partial y=2y-tx$ vanish simultaneously only if $(4-t^2)x=0$, that is, at $x=y=0$ since
$L\ne0$; and $Q(0,t,0)=L\ne0$. So $C$ is smooth in the affine plane. The only point of $C$ at infinity is
$P_\infty$, by the previous paragraph. In the local coordinates $\xi=X_0/X_1$, $\eta=Y_0/Y_1$ at $P_\infty$,
\eqref{eq:Qhom} becomes
\begin{equation}\label{eq:nodeinf}
 \eta^2-t\,\xi\eta+\xi^2+(t^2-4)\,\xi^2\eta^2=0,
\end{equation}
whose tangent cone $\eta^2-t\xi\eta+\xi^2$ has discriminant $t^2-4=L\ne0$: an ordinary double point with
branches rational over $k(\sqrt L)$. A curve of bidegree $(2,2)$ has arithmetic genus
$(2-1)(2-1)=1$. Finally $Q$ is monic of degree two in $y$ with discriminant $(x^2-4)(t^2-4)$, which is not
a square in $\kbar[x]$; hence $Q$ is irreducible in $\kbar[x,y]$ and $C$ is geometrically irreducible.

\emph{No further singular points.} A triple point of $\mathfrak B$ would be a grid node lying on $C$,
which is excluded by $Q(b_i,t,c_j)\ne0$, that is, by $D\ne0$; and $P_\infty$ does not lie on any $A_i$.
Altogether $\mathfrak B$ has $4+8+1=13$ singular points, all ordinary double points.
\end{proof}

\subsection{The K3 surface}\label{ssec:K3}
Blowing up the nodes makes the branch curve smooth, and the double cover becomes a smooth surface. Let
\begin{equation}\label{eq:Y}
 \varepsilon\colon Y\longrightarrow\PP^1\times\PP^1
\end{equation}
be the blow-up of the thirteen nodes (a reduced closed subscheme defined over $k$), with exceptional
curves $E_P$ for the nodes $P$, and let $h_1,h_2\in\Pic(Y)$ be the pullbacks of the classes of the lines
$x=\mathrm{const}$ and $y=\mathrm{const}$. Over $\kbar$,
\begin{equation}\label{eq:PicY}
 \Pic(Y_{\kbar})=\ZZ h_1\oplus\ZZ h_2\oplus\bigoplus_{P}\ZZ\,e_P,\qquad
 h_1^2=h_2^2=0,\ \ h_1h_2=1,\ \ e_P^2=-1,
\end{equation}
all other products being zero. The strict transforms of the components of $\mathfrak B$ have the classes
\begin{equation}\label{eq:strict}
\begin{aligned}
 [\wt A_i]&=h_1-e_{G_{i3}}-e_{G_{i4}}-e_{P_i^+}-e_{P_i^-}\quad(i=1,2),\\
 [\wt A_j]&=h_2-e_{G_{1j}}-e_{G_{2j}}-e_{P_j^+}-e_{P_j^-}\quad(j=3,4),\\
 [\wt C]&=2h_1+2h_2-2e_{P_\infty}-\textstyle\sum_{i=1}^4\bigl(e_{P_i^+}+e_{P_i^-}\bigr).
\end{aligned}
\end{equation}
They are pairwise disjoint smooth rational curves (for $\wt C$: the normalisation of a curve of arithmetic
genus one with one node), each of self-intersection $-4$, and their sum is
\begin{equation}\label{eq:even}
 [\wt{\mathfrak B}]=4h_1+4h_2-2\sum_P e_P=2\,\mathcal L,\qquad \mathcal L=2h_1+2h_2-\sum_Pe_P .
\end{equation}

\begin{lemma}[The K3 surface]\label{lem:K3}
The double cover $\pi\colon S\to Y$ branched along $\wt{\mathfrak B}$ and defined by $w^2=f_\sigma$ is a
smooth projective K3 surface over $k$; it is the minimal resolution of the double cover of
$\PP^1\times\PP^1$ branched along $\mathfrak B$. The construction applies verbatim over any
$\ZZ[\frac12]$-algebra and yields a smooth projective family $\mathcal S\to\cU$ of K3 surfaces with an
involution $\iota$.
\end{lemma}

\begin{proof}
Since $\wt{\mathfrak B}$ is smooth and divisible by $2$ in $\Pic(Y)$ by \eqref{eq:even}, the double cover
$S=\operatorname{Spec}_Y(\cO_Y\oplus\mathcal L^{-1})$ is smooth. The canonical class of $Y$ is
$K_Y=-2h_1-2h_2+\sum_Pe_P=-\mathcal L$, so $K_S=\pi^*(K_Y+\mathcal L)=0$. Moreover
$H^1(S,\cO_S)=H^1(Y,\cO_Y)\oplus H^1(Y,\mathcal L^{-1})$; the first summand vanishes because $Y$ is
rational, and the second is dual to $H^1(Y,K_Y\otimes\mathcal L)=H^1(Y,\cO_Y)=0$. Hence $S$ is a K3
surface. Over each node the preimage of $E_P$ is a smooth rational curve of self-intersection $-2$,
contracted by $S\to\PP^1\times\PP^1$; this is the minimal resolution. Over $\cU$ the thirteen nodes form
a closed subscheme of $\PP^1\times\PP^1\times\cU$ which is finite \'etale over $\cU$, because the
discriminants $d_i$, $L$ and the values $Q(b_i,t,c_j)$ are units; blowing it up and taking the double
cover gives the family.
\end{proof}

For a node $P$ we write $\wt E_P=\pi^{-1}(E_P)\subset S$ and $\epsilon_P=[\wt E_P]=\pi^*e_P$. The five
\emph{ramification curves} $R_1,\dots,R_4,R_C\subset S$ are the reduced preimages of
$\wt A_1,\dots,\wt A_4,\wt C$, so that $\pi^*[\wt A_i]=2[R_i]$ and $\pi^*[\wt C]=2[R_C]$.

\subsection{Invariant and anti-invariant parts}\label{ssec:NT}
The involution splits the second cohomology into a part coming from the rational surface $Y$ and a part
of rank seven that carries all the arithmetic.

\begin{lemma}[The lattices $N$ and $T$]\label{lem:NT}
Let $\ell\ne\operatorname{char}k$ and let $H_\ell,N_\ell,T_\ell$ be as in \eqref{eq:NT}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\pi^*$ induces an isomorphism $H^2_{\et}(Y_{\kbar},\Ql(1))\cong N_\ell\otimes\Ql$, and
$\langle\pi^*a,\pi^*b\rangle=2\langle a,b\rangle$. Hence $\rk N_\ell=15$ and $\rk T_\ell=22-15=7$.
\item The fifteen classes
\begin{equation}\label{eq:fifteen}
 \pi^*h_1,\quad \pi^*h_2,\quad \epsilon_P\ \ (P\text{ one of the thirteen nodes})
\end{equation}
are classes of curves $D_1,\dots,D_{15}$ on $S_{\kbar}$; their Gram matrix is twice that of
\eqref{eq:PicY} and has determinant $2^{15}$.
\item If $\ell$ is odd, then $H_\ell=N_\ell\perp T_\ell$, both summands are unimodular, and the classes
\eqref{eq:fifteen} form a $\Zl$-basis of $N_\ell$.
\item \textup{(Integral structure.)} The $\iota$-invariant part $N$ of $\NS(S_{\kbar})$ is
\begin{equation}\label{eq:Nint}
 N=\pi^*\Pic(Y_{\kbar})+\ZZ[R_1]+\ZZ[R_2]+\ZZ[R_3]+\ZZ[R_4]+\ZZ[R_C],
\end{equation}
an even lattice of signature $(1,14)$ with $[N:\pi^*\Pic(Y_{\kbar})]=2^4$, $\lvert\disc N\rvert=2^7$ and
discriminant group $(\ZZ/2)^7$; and $N\otimes\Zl=N_\ell$ for every $\ell\neq\operatorname{char}k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $Y=S/\iota$, pullback identifies $H^2(Y_{\kbar},\Ql(1))$ with the $\iota$-invariants of
$H^2(S_{\kbar},\Ql(1))$, and $\pi_*\pi^*=2$ gives the factor $2$ in the form. The rank of
$H^2(Y_{\kbar})$ is $2+13=15$ and $H^2$ of a K3 surface has rank $22$.

(b) $\pi^*h_1$ and $\pi^*h_2$ are the classes of the preimages of general lines, and
$\epsilon_P=[\wt E_P]$. In \eqref{eq:PicY} the hyperbolic plane spanned by $h_1,h_2$ has determinant $-1$
and the thirteen classes $e_P$ contribute $(-1)^{13}$, so the Gram determinant is $1$; for the doubled
form on fifteen classes it is $2^{15}$.

(c) For odd $\ell$ the idempotents $\tfrac12(1\pm\iota)$ act on $H_\ell$, so
$H_\ell=N_\ell\oplus T_\ell$, and the sum is orthogonal because $\iota$ is an isometry. As $H_\ell$ is
unimodular by Poincar\'e duality, so are both summands. The span $N'$ of the fifteen classes is a
sublattice of $N_\ell$ of full rank whose Gram determinant $\pm2^{15}$ is a unit; a unimodular sublattice
is an orthogonal direct summand, so $N_\ell=N'\perp(N'^{\perp}\cap N_\ell)=N'$.

(d) The lattice on the right of \eqref{eq:Nint}, call it $N_0$, consists of $\iota$-invariant divisor
classes. By \eqref{eq:strict} the classes $[\wt A_1],\dots,[\wt A_4]$ are linearly independent modulo
$2\Pic(Y_{\kbar})$ and their sum with $[\wt C]$ is divisible by $2$ by \eqref{eq:even}; hence
$[N_0:\pi^*\Pic(Y_{\kbar})]=2^4$ and $\lvert\disc N_0\rvert=2^{15}/2^{8}=2^7$. The signature is unchanged by finite index, and the form is even by
adjunction on a K3 surface. Write $P=\pi^*\Pic(Y_{\kbar})$.
Since $2P^\vee=P$, one has $2N_0^\vee\subseteq P\subseteq N_0$,
so the discriminant group is $(\ZZ/2)^7$.

We give a descent argument for equality, also in positive characteristic.
The field $\kbar$ is separably closed and $2$ is invertible.
Since $H^1(S,\cO_S)=0$, the geometric Picard group equals the
N\'eron--Severi group. Let $\mathcal M$ represent an invariant class.
An isomorphism $\iota^*\mathcal M\simeq\mathcal M$ squares, under
composition with its pullback, to a scalar. Rescaling by a square
root gives a linearisation. The involution acts on the fibres along
each ramification component by a constant sign. Twisting by the
line bundle of a component with its natural linearisation changes
precisely the sign there, since a local equation normal to the
component changes sign. The components are disjoint. We can thus
make every stabiliser act trivially on the corresponding fibre.

For the adjusted bundle $\mathcal M'$ the natural map
$\pi^*((\pi_*\mathcal M')^\iota)\to\mathcal M'$ is an isomorphism.
Off the branch divisor this is \'etale descent. At a branch point
lift a generator of the fibre locally and average it under $\iota$.
The average has the same nonzero value and trivialises the bundle
after shrinking on the base, since $\pi$ is finite and there is only
one point above the branch point. In this trivialisation the invariant
sections are just functions on the base. Undoing the twists proves
$N=N_0$. For the complex classification of such fixed lattices see
\cite{Nik83,AST11}.

Finally the Kummer sequence injects $\Pic(S_{\kbar})/\ell$ into
$H^2_{\et}(S_{\kbar},\mu_\ell)$. The invariant subgroup $N$ is
primitive in the torsion-free Picard group, being the kernel of
$1-\iota^*$. Thus a basis of $N$ remains independent modulo $\ell$
in cohomology. Its $\Zl$-span is saturated in $H_\ell$ and lies in
$N_\ell$ of the same rank by (a), proving equality also at $\ell=2$.
\end{proof}

\begin{remark}\label{rem:latticeT}
By \cref{lem:NT}\,(d) the anti-invariant lattice $T=N^{\perp}\subset H^2(S(\CC),\ZZ)$ is $2$-elementary of
rank $7$, signature $(2,5)$ and discriminant of absolute value $2^7$; the quadratic form
$\tfrac12\langle\ ,\ \rangle$ on $T$ is integral, odd and unimodular.
Indeed, in the unimodular K3 lattice the two primitive orthogonal
complements have isomorphic discriminant groups. Projection onto
either dual lattice is surjective by primitivity, with kernel the other
complement, and the common quotient by $N\oplus T$ gives the two groups.
Thus $2T^\vee\subseteq T$, with equality by the order $2^7$.
Halving the pairing now gives a unimodular form, necessarily odd since
a nondegenerate alternating form modulo two has even rank. For odd $\ell$ the determinant of the form on $T_\ell$ lies in
$-2\,\ZZ_\ell^{\times2}$, because the determinant is $-1$ on $H_\ell$ (the K3 lattice) and lies in
$2^{15}\,\ZZ_\ell^{\times2}$ on $N_\ell$ by \cref{lem:NT}\,(b),(c).
\end{remark}

\subsection{The Galois action on the invariant part}\label{ssec:galN}
The group $G_k$ permutes the exceptional curves, and nothing else happens on $N_\ell$.

\begin{lemma}[Galois action on $N$]\label{lem:galN}
The classes $\pi^*h_1$, $\pi^*h_2$, $\epsilon_{G_{ij}}$, $\epsilon_{P_\infty}$ and the classes of the
ramification curves are fixed by $G_k$, and $g\in G_k$ exchanges $\epsilon_{P_i^+}$ and $\epsilon_{P_i^-}$
if and only if $\chi_{d_i}(g)=-1$. Consequently
\begin{equation}\label{eq:Ndecomp}
 N_\ell\otimes\Ql\ \cong\ \mathbf 1^{\oplus 11}\oplus\chi_{d_1}\oplus\chi_{d_2}\oplus\chi_{d_3}\oplus\chi_{d_4},
\end{equation}
the summand $\chi_{d_i}$ being spanned by
\begin{equation}\label{eq:eta}
 \eta_i=\epsilon_{P_i^+}-\epsilon_{P_i^-},\qquad\langle\eta_i,\eta_i\rangle=-4,\qquad
 \langle\eta_i,\eta_j\rangle=0\ \ (i\ne j).
\end{equation}
The group $G_{k_\nu}$ acts trivially on $N_\ell$, all fifteen curves $D_1,\dots,D_{15}$ are defined over
$k_\nu$, and for odd $\ell$ the eleven invariant classes $\pi^*h_1$, $\pi^*h_2$, $\epsilon_{G_{ij}}$,
$\epsilon_{P_\infty}$, $\epsilon_{P_i^+}+\epsilon_{P_i^-}$ together with $\eta_1,\dots,\eta_4$ form a
$\ZZ_\ell$-basis of $N_\ell$.
\end{lemma}

\begin{proof}
The cycle class map is Galois equivariant and $g$ maps the curve $\wt E_P$ to $\wt E_{g(P)}$. By
\cref{lem:nodes} the grid nodes and $P_\infty$ are rational and $g$ exchanges $P_i^\pm$ exactly when it
moves $\sqrt{d_i}$. The values in \eqref{eq:eta} follow from $\epsilon_P^2=-2$ and
$\epsilon_P\epsilon_{P'}=0$ for $P\ne P'$. The last assertion follows from \cref{lem:NT}\,(c), since
passing from $\epsilon_{P_i^\pm}$ to their sum and difference is invertible over $\Zl$ for odd $\ell$.
\end{proof}

\subsection{The class of the form on the anti-invariant part}\label{ssec:beta}
The quadratic form of $T_\ell$, viewed as a tensor, is the class of an explicit algebraic cycle; this is
the only cycle on a power of $S$, besides divisors and points, that enters \cref{thm:B}.

Let $A$ be a unimodular lattice with basis $a_1,\dots,a_n$ and dual basis $a^1,\dots,a^n$, defined by
$\langle a_r,a^s\rangle=\delta_{rs}$. The \emph{form tensor} of $A$ is
\begin{equation}\label{eq:gamma}
 \gamma_A=\sum_{r=1}^n a_r\otimes a^r\ \in A\otimes A ;
\end{equation}
it does not depend on the basis, is symmetric, is fixed by $\Orth(A)$, and satisfies
$\sum_r\langle x,a_r\rangle\,a^r=x$ for all $x\in A$.

\begin{lemma}[The pairing class]\label{lem:beta}
Let $\ell$ be odd. In $H^4_{\et}(S_{\kbar}\times S_{\kbar},\Zl(2))$ one has
\begin{equation}\label{eq:beta}
 \beta:=\cl\bigl(\tfrac12(\Delta_S-\Gamma_\iota)\bigr)=\gamma_{T_\ell}\ \in\ T_\ell\otimes T_\ell
 \subset H^2_{\et}(S_{\kbar},\Zl(1))^{\otimes 2},
\end{equation}
where $\Delta_S$ is the diagonal and $\Gamma_\iota$ the graph of $\iota$. The cycle
$\tfrac12(\Delta_S-\Gamma_\iota)$ is defined over $k$. The same identity holds with $\Ql$-coefficients
for every $\ell\ne\operatorname{char}k$.
\end{lemma}

\begin{proof}
The cohomology of a K3 surface is torsion free and concentrated in even degrees, so by the K\"unneth
formula and Poincar\'e duality the class of the diagonal is the sum of the form tensors of the three
unimodular pairings $H^0\times H^4(2)\to\Zl$, $H_\ell\times H_\ell\to\Zl$ and $H^4(2)\times H^0\to\Zl$:
\begin{equation}\label{eq:diag}
 \cl(\Delta_S)=1\otimes[\pt]+\gamma_{H_\ell}+[\pt]\otimes1,\qquad
 \gamma_{H_\ell}=\gamma_{N_\ell}+\gamma_{T_\ell},
\end{equation}
the second equality because $H_\ell=N_\ell\perp T_\ell$. The graph of $\iota$ is the image of $\Delta_S$
under $\id\times\iota$, so its class is obtained by applying $\iota$ to the second tensor factor; $\iota$
acts trivially on $H^0$, $H^4$ and $N_\ell$, and by $-1$ on $T_\ell$:
\begin{equation}\label{eq:graph}
 \cl(\Gamma_\iota)=1\otimes[\pt]+\gamma_{N_\ell}-\gamma_{T_\ell}+[\pt]\otimes1 .
\end{equation}
Subtracting \eqref{eq:graph} from \eqref{eq:diag} gives $\cl(\Delta_S)-\cl(\Gamma_\iota)=2\gamma_{T_\ell}$.
With $\Ql$-coefficients the same computation applies to the orthogonal decomposition of
$H_\ell\otimes\Ql$.
\end{proof}

\subsection{The trace formula}\label{ssec:trace}
All numerical input comes from the following count. Let $k=\Fq$ with $q$ odd, let $\eta$ be the quadratic
character of $\Fq^\times$ extended by $\eta(0)=0$, and let $\varphi$ be the $q$-power Frobenius
endomorphism of $S$.

\begin{lemma}[Trace on the anti-invariant part]\label{lem:trace}
For $\sigma\in\cU(\Fq)$ and every $\ell\nmid q$,
\begin{equation}\label{eq:trace}
 \Tr\bigl(\varphi^*\,\big|\,H^2_{\et}(S_{\overline{\FF}_q},\Ql)^{\iota=-1}\bigr)
 =-2+\sum_{x,y\in\Fq}\eta\bigl(f_\sigma(x,y)\bigr).
\end{equation}
In particular, if $g$ denotes the geometric Frobenius on $T_\ell$, then
$q\,\Tr(g\,|\,T_\ell)$ is the right-hand side of \eqref{eq:trace}, and
$q^{\,j}\,\Tr(g^{\,j}\,|\,T_\ell)=-2+\sum_{x,y\in\FF_{q^j}}\eta_{q^j}(f_\sigma(x,y))=:s_j$ for all $j\ge1$.
\end{lemma}

\begin{proof}
By the Lefschetz trace formula for $S$ and for $Y$, and because $\pi^*$ identifies $H^i(Y)$ with the
$\iota$-invariants of $H^i(S)$ for all $i$ (both surfaces have $H^1=H^3=0$),
\begin{equation}\label{eq:lefschetz}
 \#S(\Fq)-\#Y(\Fq)=\Tr\bigl(\varphi^*\,|\,H^2(S_{\overline{\FF}_q},\Ql)^{\iota=-1}\bigr).
\end{equation}
For a point $r\in Y(\Fq)$ the fibre $\pi^{-1}(r)$ has $1+\chi(r)$ rational points, where $\chi(r)=0$ if
$r\in\wt{\mathfrak B}$ and $\chi(r)=\pm1$ otherwise, according to whether the fibre splits. Hence the
left-hand side of \eqref{eq:lefschetz} is $\sum_{r\in Y(\Fq)}\chi(r)$, and we compute it on three parts
of $Y$.

\emph{Affine points.} For $(x,y)\in\Fq^2$ with $f_\sigma(x,y)\ne0$ the fibre is given by
$w^2=f_\sigma(x,y)$ and $\chi=\eta(f_\sigma(x,y))$. Points with $f_\sigma(x,y)=0$ lie on $\mathfrak B$;
those that are not nodes contribute $0$, and the affine nodes are replaced by exceptional curves treated
below. This part contributes $\sum_{x,y}\eta(f_\sigma(x,y))$.

\emph{The two lines at infinity.} Near $x=\infty$ put $w'=w/x^2$; the equation becomes
$w'^2=(y-c_1)(y-c_2)+O(1/x)$, because the coefficient of $x^4$ in $f_\sigma$ is $(y-c_1)(y-c_2)$. So on
the line $x=\infty$, $y\in\Fq$, one has $\chi=\eta((y-c_1)(y-c_2))$, and
\begin{equation}\label{eq:quadsum}
 \sum_{y\in\Fq}\eta\bigl((y-c_1)(y-c_2)\bigr)=-1
\end{equation}
since $c_1\ne c_2$ (the affine conic $w'^2=(y-c_1)(y-c_2)$ has $q-1$ points). The line $y=\infty$
contributes $-1$ in the same way.

\emph{Exceptional curves.} If a node $P$ is rational, $\wt E_P\to E_P$ is a double cover of a projective
line by a smooth conic over $\Fq$, and both curves have $q+1$ rational points, so
$\sum_{r\in E_P(\Fq)}\chi(r)=0$. For a non-rational node there is no rational point above it.
The rational node $P_\infty$ contributes through the entire
exceptional curve $E_{P_\infty}$ by the first case.

Adding the three contributions gives \eqref{eq:trace}. The geometric Frobenius on $T_\ell\subset
H^2(S_{\overline{\FF}_q},\Zl(1))$ is $q^{-1}\varphi^*$, and the same argument over $\FF_{q^j}$ gives the
last assertion.
\end{proof}

\section{Frobenius polynomials and the orientation character}\label{sec:orientation}

The Galois group acts on $T_\ell$ by isometries. This forces a functional equation on the characteristic
polynomials of Frobenius elements, which isolates the determinant as a root, and it makes the determinant
a quadratic character of the fundamental group of the parameter space. This section records the
functional equation and determines the character.

\subsection{Characteristic polynomials of isometries in dimension seven}\label{ssec:orthpoly}
The following elementary lemma is the source of the factor $X-\delta_\fp$ in \eqref{eq:Pfp} and of the
formula by which the sign $\delta_\fp$ is read off from point counts.

\begin{lemma}\label{lem:orthpoly}
Let $V$ be a non-degenerate quadratic space of dimension $7$ over a field of characteristic zero,
$g\in\Orth(V)$, $\delta=\det g\in\{\pm1\}$ and $P(X)=\det(X-g)=\sum_{r=0}^7p_rX^{7-r}$. Then
\begin{equation}\label{eq:funeq}
 X^7P(1/X)=-\delta\,P(X),\qquad\text{equivalently}\qquad p_{7-r}=-\delta\,p_r\quad(0\le r\le7).
\end{equation}
In particular $P(\delta)=0$, the quotient $R_g(X)=P(X)/(X-\delta)$ is a monic polynomial of degree $6$ with
$X^6R_g(1/X)=R_g(X)$, and
\begin{equation}\label{eq:deltaformula}
 \delta=-p_4/p_3\qquad\text{whenever }p_3\ne0 .
\end{equation}
The roots of $R_g$, with multiplicity, can be arranged as
$\lambda_1,\lambda_1^{-1},\lambda_2,\lambda_2^{-1},\lambda_3,\lambda_3^{-1}$.
\end{lemma}

\begin{proof}
If $G$ is the Gram matrix of the form, then $g^{\mathsf T}Gg=G$, so $g^{-1}=G^{-1}g^{\mathsf T}G$ is
conjugate to $g^{\mathsf T}$ and has the same characteristic polynomial as $g$. Therefore
\[
 P(X)=\det(X-g^{-1})=\det(g^{-1})\det(Xg-1)=\delta\,X^7\det(g-X^{-1})=-\delta\,X^7P(1/X).
\]
Putting $X=\delta$ gives $P(\delta)=-\delta^{8}P(\delta)=-P(\delta)$, so $P(\delta)=0$. Using
$1-\delta X=-\delta(X-\delta)$,
\[
 X^6R_g(1/X)=\frac{X^7P(1/X)}{1-\delta X}=\frac{-\delta P(X)}{-\delta(X-\delta)}=R_g(X).
\]
Comparing the coefficients of $X^3$ in \eqref{eq:funeq} gives $p_4=-\delta p_3$. Finally, $R_g$ is
reciprocal of even degree with $R_g(0)=1$, so its roots different from $\pm1$ come in pairs
$\{\lambda,\lambda^{-1}\}$ of equal multiplicity, and the multiplicities of $1$ and of $-1$ are even
because their sum is even and $R_g(0)=1$ is the product of all roots.
\end{proof}

\subsection{Frobenius on the anti-invariant part}\label{ssec:frobT}
For a finite field $\Fq$ of odd characteristic, $\sigma\in\cU(\Fq)$ and $\ell\nmid q$, let $g$ be the
geometric Frobenius acting on $T_\ell$, and $s_j$ the integers of \cref{lem:trace}. The numbers
$q^{\,j}\Tr(g^{\,j})=s_j$ do not depend on $\ell$, hence neither does
\begin{equation}\label{eq:Psigma}
 P_\sigma(X)=\det(X-g\,|\,T_\ell)\in\QQ[X] .
\end{equation}
Concretely, if $C_0=1$ and $C_1,\dots,C_4$ are defined by Newton's identities
\begin{equation}\label{eq:newton}
 r\,C_r=-\sum_{j=1}^{r}C_{r-j}\,s_j\qquad(1\le r\le4),
\end{equation}
then $p_r=C_r/q^r$ for $r\le4$, and by \cref{lem:orthpoly}
\begin{equation}\label{eq:deltafromc}
 \delta=\det g=-\frac{C_4}{q\,C_3}\quad(\text{if }C_3\ne0),\qquad p_5=-\delta p_2,\quad p_6=-\delta p_1,\quad p_7=-\delta .
\end{equation}
For an arbitrary isometry $p_3$ could vanish, in which case
$p_4$ also vanishes. Here the lattice at two rules this out.

\begin{lemma}[Parity in the family]\label{lem:oddtraces}
For every $\sigma\in\cU(\Fq)$ with $q$ odd one has
$P_\sigma(X)\equiv(X+1)^7\bmod 2$. In particular $C_3$ is odd.
\end{lemma}
\begin{proof}
The lattices $N_2$ and $T_2$ are primitive orthogonal complements
in the unimodular lattice $H_2$, being the two eigenspace kernels.
Pairing with either sublattice gives Frobenius-equivariant
isomorphisms
\[
 N_2^\vee/N_2 \simeq H_2/(N_2\oplus T_2)\simeq T_2^\vee/T_2 .
\]
Indeed, every linear functional on a primitive summand extends to
$H_2$ and is represented by the pairing with a vector of $H_2$.
The first group is $(\ZZ/2)^7$ by \cref{lem:NT}\,(d). Consequently
$2T_2^\vee=T_2$ by the rank, and multiplication by two identifies
the last group with $T_2/2T_2$. Frobenius squares to the identity
on $N_2$ by \cref{lem:galN}, hence also on $T_2/2T_2$. It therefore
has only the eigenvalue one in characteristic two. This proves
the congruence by independence of $\ell$. The integers $C_r$ are
the coefficients of the characteristic polynomial of $qg$, since
its roots are algebraic integers by \cite{Del72,Del80} and the polynomial is rational.
In particular $C_3=q^3p_3\equiv\binom73\equiv1\bmod 2$.
\end{proof}

Thus $s_1,\ldots,s_4$ always suffice in this family. With the sign
known, the first three traces suffice by \eqref{eq:funeq}. By
Deligne's theorem \cite{Del72,Del80} all roots of $P_\sigma$ have absolute value $1$ in every complex
embedding; they are units at all places not dividing $q$, because $q\lambda$ and $q\lambda^{-1}$ are
eigenvalues of $\varphi^*$ on $H^2$ and hence algebraic integers. We write, as in \eqref{eq:Phi},
\begin{equation}\label{eq:Phisigma}
 \Phi_\sigma(X)=q\,\frac{P_\sigma(X)}{X-\delta}=q\prod_{i=1}^3(X-\lambda_i)(X-\lambda_i^{-1}),\qquad
 0\le\Phi_\sigma(\pm1)=q\prod_{i=1}^3\lvert1\mp\lambda_i\rvert^2\le 64\,q .
\end{equation}
For a number field $K$, $\sigma\in\cU(K)$ and a good prime $\fp$, the smooth and proper base change
theorem identifies the action of a geometric Frobenius element at $\fp$ on $T_\ell$ with the action of
$g$ for the reduction $\sigma\bmod\fp\in\cU(\FF_\fp)$; this gives $P_\fp$, $\Phi_\fp$ and $g_\fp$ of
\cref{ssec:introD}.

\subsection{The orientation character}\label{ssec:orientation}
The determinant of the action on $T_\ell$ is a quadratic character of the fundamental group of the good
locus, and such characters can be listed.

\begin{proposition}[Orientation character]\label{prop:orientation}
Let $\ell$ be a prime and let $\delta^{(\ell)}\colon\pi_1(\cU[1/\ell])\to\{\pm1\}$ be the determinant of
the lisse sheaf of anti-invariant classes $T_\ell$ of the family $\mathcal S\to\cU$ of \cref{lem:K3}. Then
$\delta^{(\ell)}$ is the Kummer character of the unit $BD$:
\begin{equation}\label{eq:orientation}
 \delta^{(\ell)}=\chi_{BD},\qquad BD=\prod_{i=1}^4(u_i-2)(u_i+2)\cdot\prod_{i,j\in\{1,2\}}Q(b_i,t,c_j).
\end{equation}
Consequently, for every field $k$ of characteristic $\ne2,\ell$ and every $\sigma\in\cU(k)$ the
determinant of $G_k$ on $T_\ell$ is $\chi_{B(\sigma)D(\sigma)}$, and for $k=\Fq$ the determinant of the
geometric Frobenius is $\eta(B(\sigma)D(\sigma))$.
\end{proposition}

\begin{proof}
\emph{Step 1: quadratic characters are Kummer characters of units.} Let $X$ be $\cU$ or one of its open
subschemes $\cU[1/m]$. It is the spectrum of a localisation of a factorial ring, so $\Pic(X)=0$, and $2$
is invertible on $X$. The Kummer sequence gives
\begin{equation}\label{eq:kummer}
 \Hom\bigl(\pi_1(X),\{\pm1\}\bigr)=H^1_{\et}(X,\mu_2)=\cO(X)^\times/\cO(X)^{\times2},
\end{equation}
a unit $v$ corresponding to the character $\chi_v$ of the covering $\sqrt v$. For a closed point $x$ of
$X$ with residue field $\Fq$ one has $\chi_v(\Frob_x)=\eta(v(x))$.

\emph{Step 2: the unit group.} The polynomials
\begin{equation}\label{eq:gens18}
 b_1-b_2,\quad c_1-c_2,\quad u_i-2,\quad u_i+2\ \ (1\le i\le4),\quad t-2,\quad t+2,\quad
 Q(b_i,t,c_j)\ \ (i,j\in\{1,2\})
\end{equation}
are sixteen pairwise non-associate prime elements of $\ZZ[\frac12][b_1,b_2,c_1,c_2,t]$ (for
$Q(b_i,t,c_j)$: it is monic of degree two in $t$ with discriminant $(b_i^2-4)(c_j^2-4)$, not a square),
and their product is $(b_1-b_2)(c_1-c_2)BLD$. Hence $\cO(\cU[1/m])^\times/\cO(\cU[1/m])^{\times2}$ is the
$\FF_2$-vector space with basis $-1$, $2$, the sixteen elements \eqref{eq:gens18} and the odd primes
dividing $m$.

\emph{Step 3: independence of $\ell$.} For every closed point $x$ of $\cU[1/\ell\ell']$ the determinants
of $\Frob_x$ on $T_\ell$ and on $T_{\ell'}$ coincide by \eqref{eq:Psigma}. By the Chebotarev density
theorem for schemes of finite type over $\ZZ$ \cite[Theorem~7]{Ser65}, the characters $\delta^{(\ell)}$
and $\delta^{(\ell')}$ agree on $\pi_1(\cU[1/\ell\ell'])$. Write $\delta^{(\ell)}=\chi_{v_\ell}$ with
$v_\ell$ in the span of $-1,2$, \eqref{eq:gens18} and $\ell$ (for odd $\ell$). Since $v_\ell/v_{\ell'}$ is
a square on $\cU[1/\ell\ell']$, compare each odd $\ell$ with
$\ell'=2$. In the basis of Step~2 the extra generator $\ell$
has zero coefficient in $v_2$ and hence in $v_\ell$ as well.
The coefficients on the eighteen common generators, including
$2$, agree. So there is one class
\[
 v=(-1)^{e_0}\,2^{e_1}\prod_{r=2}^{17}\gamma_r^{\,e_r},\qquad e\in\FF_2^{18},
\]
where $\gamma_2,\dots,\gamma_{17}$ are the elements of
\eqref{eq:gens18} in the displayed order, taking first all four
$u_i-2$, then all four $u_i+2$, and ordering the pairs $(i,j)$
lexicographically. We have
$\delta^{(\ell)}=\chi_v$ for all $\ell$.

\emph{Step 4: determination of the exponents.} For a point $x\in\cU(\Fp)$ with $p\ne\ell$, Step~1 gives
one linear equation over $\FF_2$ for $e$:
\begin{equation}\label{eq:lineq}
 \sum_{r=0}^{17}e_r\cdot\mathbf 1\bigl[\eta(\gamma_r(x))=-1\bigr]=\mathbf 1\bigl[\det(g_x\,|\,T_\ell)=-1\bigr],
 \qquad\gamma_0=-1,\ \gamma_1=2 .
\end{equation}
By \cref{lem:oddtraces}, \eqref{eq:deltafromc} computes
the right-hand side from the four traces $s_1,\dots,s_4$. We may use a common auxiliary prime $\ell=3$ by Step~3. A square system suffices.
Write a point $(b_1,b_2,c_1,c_2,t)$ as a string of five digits. Use the following points over $\FF_7$
\[
\begin{gathered}
 01010,\ 01011,\ 01013,\ 01014,\ 01030,\ 01031,\ 01036,\ 01040,\ 01060,\\
 01100,\ 01103,\ 01300,\ 03010,\ 04010,\ 06010,\ 10010,\ 30010
\end{gathered}
\]
and $03131$ over $\FF_{11}$. All have $C_3\ne0$. The sign is negative precisely on rows
$2,3,6,11$ in this ordering. The system has rank $18$ and its unique solution is
\[
 e=(0,0;\,0,0;\,1,1,1,1,1,1,1,1;\,0,0;\,1,1,1,1),
\]
that is, $v=BD$ (\cref{comp:orientation}). The consequences for a field $k$ follow by pulling back along
$\sigma\colon\operatorname{Spec}k\to\cU[1/\ell]$.
\end{proof}

\begin{computation}\label{comp:orientation}
The verifier \file{orientation18.py} calls the point counter for the four traces of each of the
eighteen fibres, applies Newton's identities and performs binary elimination. It uses no stored
Frobenius data. The traces, middle coefficients and signs appear in \file{orientation18.log}.
As a larger check, the script \file{k3_scan.py} computes $s_1,\dots,s_4$ and the sign \eqref{eq:deltafromc} for all good
fibres over $\FF_7$; \file{k3_traces.py} does the same for $\sigma_0$ at the primes $7\le p\le31$;
\file{orientation_character.py} assembles the linear system \eqref{eq:lineq}, computes its rank and
solves it. Output: $1148$ equations, rank $18$, unique solution $BD$. As an independent confirmation, the
sign computed from four traces equals $\eta(BD)$ for each of the $150$ and $60$ randomly chosen fibres
over $\FF_{11}$ and $\FF_{13}$ of the same scan (\cref{sec:code}).
\end{computation}

\begin{remark}\label{rem:XV82}
\Cref{prop:orientation} is \cite[Theorem~8.2]{XV}; the proof there also uses the unit group of the base
and computations over two small fields. The argument above was carried out independently and uses a
different set of fibres. In the notation of \cref{ssec:family}: for a number field $K$ the orientation
character of $\sigma\in\cU(K)$ is trivial on $G_{K'}$, for an extension $K'$ of $K$, if and only if
$BD\in K'^{\times2}$. Since $\Knu=K(\sqrt{d_1},\dots,\sqrt{d_4})$, Kummer theory shows that
\begin{equation}\label{eq:kummercrit}
 BD\in(\Knu)^{\times2}\iff BD\prod_{i\in J}d_i\in K^{\times2}\ \text{ for some }J\subseteq\{1,2,3,4\}.
\end{equation}
\end{remark}

\section{Picard number fifteen and the monodromy groups}\label{sec:picard}

The Picard number of a K3 surface over a number field is bounded above by the Picard numbers of its
reductions, but for the family at hand every reduction has Picard number at least $16$
(\cref{rem:sixteen}), so that one reduction never suffices. Two reductions suffice when the extra classes
they produce have incompatible lengths. This section proves the resulting criterion, applies it to the
congruence family $\cC$, and deduces the monodromy groups.

\subsection{Two lemmas on isometries}\label{ssec:isometries}
The first lemma computes the square class of the determinant of a quadratic space from an isometry
without eigenvalues $\pm1$; the second splits off the eigenline of the determinant.

\begin{lemma}[Discriminant lemma]\label{lem:disc}
Let $V$ be a non-degenerate quadratic space of even dimension over a field $F$ of characteristic
$\ne2$, with Gram matrix $G$ in some basis, and let $g\in\Orth(V)$ have characteristic polynomial $R$
with $R(1)R(-1)\ne0$. Then
\begin{equation}\label{eq:disclemma}
 \det G\equiv R(1)\,R(-1)\pmod{F^{\times2}} .
\end{equation}
\end{lemma}

\begin{proof}
Put $\omega(a,b)=\langle(1-g)a,(1+g)b\rangle$. Expanding and using
$\langle ga,gb\rangle=\langle a,b\rangle$,
\[
 \omega(a,b)=\langle a,b\rangle+\langle a,gb\rangle-\langle ga,b\rangle-\langle ga,gb\rangle
 =\langle a,gb\rangle-\langle ga,b\rangle ,
\]
which is alternating. Its matrix is $(1-g)^{\mathsf T}G(1+g)$, which is invertible because
$\det(1-g)=R(1)$ and $\det(1+g)=R(-1)$ (the dimension is even). The determinant of an invertible
alternating matrix is the square of its Pfaffian, hence $R(1)\cdot\det G\cdot R(-1)\in F^{\times2}$.
\end{proof}

\begin{lemma}[The determinant eigenline]\label{lem:eigenline}
Let $V$, $g$, $\delta$, $P$, $R_g$ be as in \cref{lem:orthpoly} and assume $R_g(\delta)\ne0$. Then
$V_\delta=\ker(g-\delta)$ is a line on which the form is non-degenerate, its orthogonal complement
$V'=V_\delta^\perp$ is stable under $g$, and the characteristic polynomial of $g$ on $V'$ is $R_g$.
\end{lemma}

\begin{proof}
After extending scalars, $V$ is the direct sum of the generalised eigenspaces $V_{(\mu)}$ of $g$, and
$\langle V_{(\mu)},V_{(\mu')}\rangle=0$ unless $\mu\mu'=1$. As $\delta^2=1$ and $\delta$ is a simple
root of $P$, the line $V_\delta=V_{(\delta)}$ is orthogonal to all $V_{(\mu)}$ with $\mu\ne\delta$; since
$V$ is non-degenerate, so is $V_\delta$, and $V'=\bigoplus_{\mu\ne\delta}V_{(\mu)}$.
\end{proof}

\subsection{The two-prime criterion}\label{ssec:twoprime}
The criterion is stated for an arbitrary number field. It uses only the polynomials $\Phi_\fp$ of
\eqref{eq:Phi}, which are computable from three or four point counts.

\begin{proposition}[Two-prime criterion]\label{prop:twoprime}
Let $K$ be a number field, $\sigma\in\cU(K)$, and let $\fp_1,\fp_2$ be good primes of $K$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item for $i=1,2$ no root of $\Phi_{\fp_i}$ is a root of unity;
\item the rational number
$\Phi_{\fp_1}(1)\,\Phi_{\fp_1}(-1)\,\Phi_{\fp_2}(1)\,\Phi_{\fp_2}(-1)$ is not a square in $\QQ$.
\end{enumerate}
Then $\rho(S_{\sigma,\Kbar})=15$, and $\NS(S_{\sigma,\Kbar})$ is the lattice $N$ of \cref{lem:NT}\,\textup{(d)}.
\end{proposition}

\begin{proof}
Assume $\rho(S_{\Kbar})\ge16$. The involution $\iota$ acts on $\NS(S_{\Kbar})\otimes\QQ$, whose
invariant part has dimension $15$ by \cref{lem:NT}; hence there is a non-zero $v\in\NS(S_{\Kbar})$ with
$\iota^*v=-v$, defined over a finite extension $K'$ of $K$. By (ii) the number in (ii) is a non-square
$r\in\QQ^\times$ (it is non-zero by (i)); choose an odd prime $\ell$, not below $\fp_1$ or $\fp_2$, which
is inert in $\QQ(\sqrt r)$ and does not divide numerator or denominator of $r$. Then
$r\notin\QQ_\ell^{\times2}$. Put $V=T_\ell\otimes\Ql$; the class $\cl(v)\in V$ is non-zero and fixed by
$G_{K'}$.

For $i=1,2$ choose a place of $\Kbar$ above $\fp_i$ and let $g_i\in\Orth(V)$ be the image of a geometric
Frobenius element of its decomposition group; it has characteristic polynomial $P_{\fp_i}$
(\cref{ssec:frobT}). The image of $G_{K'}$ contains $g_i^{f_i}$ for some $f_i\ge1$, the residue degree
of $K'$ at the chosen place, so $g_i^{f_i}$ fixes $\cl(v)$. By (i) the only root of unity among the
roots of $P_{\fp_i}$ is the simple root $\delta_{\fp_i}$; therefore $\ker(g_i^{f_i}-1)$ is contained in
the generalised eigenspace of $g_i$ for $\delta_{\fp_i}$, which is the line
$V_{\delta,i}=\ker(g_i-\delta_{\fp_i})$. Thus
\[
 \Ql\,\cl(v)=V_{\delta,1}=V_{\delta,2}.
\]
By \cref{lem:eigenline} the six-dimensional space $V'=\cl(v)^\perp$ is stable under both $g_1$ and
$g_2$, with characteristic polynomials $q_i^{-1}\Phi_{\fp_i}$, where $q_i$ is the cardinality of the
residue field. \Cref{lem:disc}, applied to $V'$ and to $g_1$ and $g_2$ in turn, gives
\[
 q_1^{-2}\,\Phi_{\fp_1}(1)\Phi_{\fp_1}(-1)\ \equiv\ \det(\text{Gram of }V')\ \equiv\
 q_2^{-2}\,\Phi_{\fp_2}(1)\Phi_{\fp_2}(-1)\pmod{\QQ_\ell^{\times2}},
\]
so $r\in\QQ_\ell^{\times2}$, a contradiction. Hence $\rho(S_{\Kbar})=15$, and
$\NS(S_{\Kbar})$, which is $\iota$-stable of rank $15$, coincides with its invariant part $N$.
\end{proof}

\begin{remark}\label{rem:sixteen}
For every good prime $\fp$ the polynomial $P_\fp$ has the root $\delta_\fp=\pm1$, so by the Tate
conjecture for K3 surfaces over finite fields the reduction has geometric Picard number at least $16$
(compare \cite[Theorem~1]{Ch14}). The proof of \cref{prop:twoprime} uses neither the Tate conjecture nor
any information on the N\'eron--Severi lattices of the reductions; with the Tate conjecture, condition
(i) says that the geometric Picard numbers of both reductions are exactly $16$, and the square classes in
(ii) are, up to the factor $-2$, the square classes of the self-intersections of the extra divisor
classes (\cref{rem:norms}).
\end{remark}

\subsection{Hodge group and monodromy}\label{ssec:monodromy}
For geometric Picard number fifteen the K3 Mumford--Tate theorem
determines the connected algebraic monodromy group. The orientation
character then determines the full Zariski closure.

\begin{proposition}[Monodromy]\label{prop:monodromy}
Let $K$ be a number field and $\sigma\in\cU(K)$ with $\rho(S_{\sigma,\Kbar})=15$. Then for every prime
$\ell$ and every finite extension $K'$ of $K$ the Zariski closure of the image of $G_{K'}$ in
$\GL(T_\ell\otimes\Ql)$ has identity component $\SO(T_\ell\otimes\Ql)$; it is $\Orth(T_\ell\otimes\Ql)$ if
$BD\notin K'^{\times2}$ and $\SO(T_\ell\otimes\Ql)$ if $BD\in K'^{\times2}$.
\end{proposition}

\begin{proof}
Fix an embedding $\Kbar\subset\CC$ and let $T_\QQ\subset H^2(S(\CC),\QQ(1))$ be the anti-invariant
part, a rational Hodge structure of weight zero and dimension $7$ with $T_\QQ\otimes\Ql=T_\ell\otimes\Ql$.
Since $\rho=15=\dim N\otimes\QQ$, the N\'eron--Severi group spans the invariant part, and $T_\QQ$ is the
transcendental part of $H^2$ with a Tate twist. It is simple as a
Hodge structure. Indeed, undo the twist and split off a putative
proper nonzero substructure by polarisation. One of the two summands
must have zero $(2,0)$ part, hence zero $(0,2)$ part. It consists
of rational $(1,1)$ classes, which are algebraic by the Lefschetz
$(1,1)$ theorem and thus orthogonal to the entire transcendental
space. Nondegeneracy rules this out.

\emph{The endomorphism field.} By Zarhin \cite[\S1]{Zar83}, $E_{\rm Hdg}=\End_{\mathrm{Hdg}}(T_\QQ)$ is a totally
real or a CM field, and $T_\QQ$ is a vector space over $E_{\rm Hdg}$, so $[E_{\rm Hdg}:\QQ]$ divides $7$. A CM field has even
degree, hence $E_{\rm Hdg}$ is totally real of degree $1$ or $7$. If the degree were $7$, then
$T_\QQ\otimes\RR=\bigoplus_{\tau}T_\tau$ over the seven real embeddings $\tau$ of $E_{\rm Hdg}$, each $T_\tau$ of
real dimension one. The field $E_{\rm Hdg}$ acts on the line $H^{2,0}$ through one embedding $\tau_0$, so both a
holomorphic two-form $\omega$ and its conjugate $\overline\omega$ lie in the one-dimensional complex
space $T_{\tau_0}\otimes\CC$; they would be proportional, contradicting
$\langle\omega,\omega\rangle=0\ne\langle\omega,\overline\omega\rangle$. Hence $E_{\rm Hdg}=\QQ$ (compare
\cite{vG08}).

\emph{The Hodge group.} By \cite[Theorem~2.2.1]{Zar83} the Hodge group of $T_\QQ$ is the special
orthogonal group $\SO(T_\QQ)$ when $E_{\rm Hdg}=\QQ$. The Tate twist leaves the Hodge group unchanged. It is the Mumford--Tate group of the weight zero Hodge
structure $H^2(S(\CC),\QQ(1))=N_\QQ\oplus T_\QQ$, acting trivially on $N_\QQ$.

\emph{The Mumford--Tate conjecture.} For K3 surfaces over number fields the identity component of the
Zariski closure of the image of Galois on $H^2_{\et}(S_{\Kbar},\Ql(1))$ is the Mumford--Tate group
extended to $\Ql$, for every $\ell$ \cite{Tan90,Tan95,And96} (see also \cite[Theorems~12 and~13, preprint numbering]{Ch14}). Hence the identity
component of the closure on $T_\ell\otimes\Ql$ is $\SO(T_\ell\otimes\Ql)$. This component is unchanged
by finite base extension. Indeed the original closure is a finite
union of cosets of the new closed subgroup. The two groups have the
same dimension, so the inclusion of their connected components is
an equality. The closure is contained in $\Orth(T_\ell\otimes\Ql)$, in which
$\SO$ has index two, and it contains an element of determinant $-1$ exactly when the orientation
character is non-trivial on $G_{K'}$, that is, by \cref{prop:orientation}, when $BD\notin K'^{\times2}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}\label{ssec:proofA}
Part (a) is \cref{prop:orientation} and part (c) is \cref{prop:monodromy}. For parts (b) and (d) let
$\sigma\in\cC$. Its coordinates are integral at $p\in\{11,13\}$ and reduce to those of
$\sigma_0=(0,3,1,3;1)$, at which
\begin{equation}\label{eq:sigma0}
\begin{gathered}
 L=-3,\qquad B=300,\qquad D=-288,\qquad BD=-86400=-6\cdot120^2,\\
 (d_1,d_2,d_3,d_4)=(12,-15,9,-15),
\end{gathered}
\end{equation}
and $(b_1-b_2)(c_1-c_2)BLD=1555200=2^8\cdot3^5\cdot5^2$. So $11$ and $13$ are good primes for $\sigma$,
and $P_p$, $\Phi_p$, the signs $\chi_{d_i}(\Frob_p)$ and $\delta_p$ are those of $\sigma_0$.

\begin{computation}\label{comp:1113}
For $\sigma_0$ the sums $s_j=-2+\sum_{x,y\in\FF_{p^j}}\eta(f_{\sigma_0}(x,y))$ of \cref{lem:trace} and the
integers $C_r$ of \eqref{eq:newton} are
\begin{equation}\label{eq:table1113}
\begin{array}{c|rrrr|rrrr|c}
 p&s_1&s_2&s_3&s_4&C_1&C_2&C_3&C_4&\delta_p=-C_4/(p\,C_3)\\ \hline
 11&-9&-205&3495&-8553&9&143&-121&1331&+1\\
 13&3&35&-3405&-74825&-3&-13&1183&15379&-1
\end{array}
\end{equation}
By \eqref{eq:deltafromc} this gives the sextics $\Phi_{11},\Phi_{13}$ of \eqref{eq:Phi1113}. They are
primitive; $\Phi_{11}$ is irreducible modulo $3$ and $\Phi_{13}$ is irreducible modulo $17$, so both are
irreducible over $\QQ$, and both have Galois group of order $48$. Their values are
\begin{equation}\label{eq:values1113}
 \Phi_{11}(1)=160,\quad \Phi_{11}(-1)=16,\qquad \Phi_{13}(1)=16,\quad \Phi_{13}(-1)=96 .
\end{equation}
The polynomials predict $s_5=516031$ for $p=11$ and $s_5=-213477$ for $p=13$; both values were confirmed
by a direct count over $\FF_{p^5}$. The node signs $(\chi_{d_i}(\Frob_p))_{i=1}^4$ are $(+,-,+,-)$ at
both primes. All numbers were computed with \file{k3_traces.py} (\cref{sec:code}) and are recorded in
\file{k3/logs/k3_traces.log}.
\end{computation}

\begin{proof}[Proof of \cref{thm:A}\,\textup{(b)}]
An irreducible primitive polynomial in $\ZZ[X]$ with leading coefficient $p>1$ has no root that is an
algebraic integer, so no root of $\Phi_{11}$ or $\Phi_{13}$ is a root of unity: condition (i) of
\cref{prop:twoprime} holds. By \eqref{eq:values1113},
\[
 \Phi_{11}(1)\Phi_{11}(-1)\cdot\Phi_{13}(1)\Phi_{13}(-1)=2560\cdot1536=2^{18}\cdot 15,
\]
which is not a square: condition (ii) holds. Hence $\rho(S_{\sigma,\Qbar})=15$ and
$\NS(S_{\sigma,\Qbar})=N$; the description of $N$ is \cref{lem:NT}\,(d).
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\,\textup{(d)}]
Suppose $BD\prod_{i\in J}d_i\in\QQ^{\times2}$ for some $J$. Then $\chi_{BD}=\prod_{i\in J}\chi_{d_i}$ as
characters of $G_\QQ$. Evaluated at Frobenius elements at $11$ and $13$, the right-hand side takes the
same value, because the node signs agree at the two primes (\cref{comp:1113}), whereas the left-hand side
takes the values $\delta_{11}=+1$ and $\delta_{13}=-1$ by \cref{prop:orientation}; this is a
contradiction. By \eqref{eq:kummercrit}, $BD\notin(\Qnu)^{\times2}$, and the density statement follows
from \cref{prop:monodromy} with $K'=\Qnu$.
\end{proof}

\begin{remark}\label{rem:generalA}
The proof shows more than is stated. If $K$ is a number field, $\sigma\in\cU(K)$, and $\fp_1,\fp_2$ are
good primes satisfying the hypotheses of \cref{prop:twoprime} at which the node signs agree while
$\delta_{\fp_1}\ne\delta_{\fp_2}$, then $\rho=15$ and $BD\notin(\Knu)^{\times2}$, so that \cref{thm:B}
applies to $\sigma$ over $K$. These conditions depend only on the reductions of $\sigma$ modulo $\fp_1$
and $\fp_2$.
\end{remark}

\section{Integral invariants of orthogonal lattices}\label{sec:invariants}

The passage from rational to integral coefficients in \cref{thm:B,thm:C} is a statement of invariant
theory over $\Zl$: the obvious invariant tensors of a unimodular lattice span a \emph{saturated}
submodule of every tensor power. We give an explicit integral basis in every rank. The only
representation theory needed is in characteristic zero.

\subsection{Pairing tensors and determinant tensors}\label{ssec:tensors}
Let $A$ be a free module of rank $n$ over a commutative ring in which $2$ is invertible, with a
unimodular symmetric bilinear form, and let $\gamma_A\in A\otimes A$ be its form tensor \eqref{eq:gamma}.
For a perfect matching $\mu$ of $\{1,\dots,2r\}$, that is, a partition into $r$ pairs, the
\emph{pairing tensor}
\begin{equation}\label{eq:gammamu}
 \gamma_\mu\in A^{\otimes 2r}
\end{equation}
is the tensor obtained by placing a copy of $\gamma_A$ in the two slots of each pair of $\mu$. For a basis
$a_1,\dots,a_n$ of $A$ the \emph{determinant tensor} is
\begin{equation}\label{eq:OmegaA}
 \Omega_A=\sum_{\pi\in\mathfrak S_n}\sgn(\pi)\,a_{\pi(1)}\otimes\dots\otimes a_{\pi(n)}\in A^{\otimes n};
\end{equation}
another basis changes it by the determinant of the base change, a unit, and $g\,\Omega_A=\det(g)\,\Omega_A$
for every automorphism $g$ of $A$. Its coefficients in the basis of pure tensors are $0$ and $\pm1$, so
it is not divisible by any non-unit. For a subset $J\subseteq\{1,\dots,b\}$ of cardinality $n$ and a
perfect matching $\mu$ of the complement we write
\begin{equation}\label{eq:OmegaJ}
 \Omega_J\otimes\gamma_\mu\in A^{\otimes b}
\end{equation}
for the tensor with $\Omega_A$ in the slots of $J$ (in increasing order) and $\gamma_\mu$ in the others.
All these tensors are compatible with base change, the $\gamma_\mu$ are fixed by $\Orth(A)$, and the
$\Omega_J\otimes\gamma_\mu$ are fixed by $\SO(A)$.

\subsection{A characteristic-zero bound}\label{ssec:FFT}
For $\epsilon=0,1$ let $\Lambda_\epsilon(b,n)$ consist of the partitions $\lambda$ of $b$ with at most
$n$ rows, padded with zeros to length $n$, such that $\lambda_i\equiv\epsilon\pmod 2$ for every $i$.
Write $f^\lambda$ for the number of standard tableaux of shape $\lambda$.

\begin{lemma}[Orthogonal character bound]\label{lem:FFT}
Let $V$ be a non-degenerate quadratic space of dimension $n\ge1$ over an algebraically closed field of
characteristic zero. The $\det^\epsilon$-space of $\Orth(V)$ on $V^{\otimes b}$ has dimension at most
$\sum_{\lambda\in\Lambda_\epsilon(b,n)}f^\lambda$. The two character spaces together give all
$\SO(V)$-invariants.
\end{lemma}

\begin{proof}
Use the Schur--Weyl decomposition
\[
 V^{\otimes b}=\bigoplus_{\lambda\vdash b,\ \ell(\lambda)\le n}[\lambda]\otimes S_\lambda V ,
 \qquad \dim[\lambda]=f^\lambda
\]
where $\ell(\lambda)$ denotes length and $S_\lambda V$ is the irreducible polynomial module of highest
weight $\lambda$ (see \cite[\S4]{EGH}). Fix an orthonormal basis. For the upper triangular Borel $B$,
the set $B\Orth(V)$ is dense in $\GL(V)$: the differential of multiplication at the identity is
surjective since every matrix is a sum of an upper triangular and a skew-symmetric matrix.
Choose a highest weight vector $\varphi$ in $(S_\lambda V)^*$, of weight
$(-\lambda_n,\ldots,-\lambda_1)$. For $u$ in the $\det^\epsilon$-space of $S_\lambda V$ the regular
function $g\mapsto\varphi(gu)$ on $B\Orth(V)$ is determined by $\varphi(u)$, by the two transformation
laws. If $\varphi(u)=0$, it vanishes everywhere by density, hence $u=0$ by irreducibility. Thus the
dimension is at most one. For non-zero $u$ the two laws must agree on diagonal sign matrices, forcing
$\lambda_i\equiv\epsilon\pmod 2$ for all $i$. Finally the quotient $\Orth(V)/\SO(V)$ has order two.
\end{proof}

\subsection{Integral tableau bases}\label{ssec:saturation}
Let $I_b$ and $I_b^{\det}$ denote the spans of \eqref{eq:gammamu} and \eqref{eq:OmegaJ}, respectively,
with an empty family giving the zero module. The empty matching on zero slots gives the scalar $1$.

\begin{proposition}[Saturation in both characters]\label{prop:saturation}
Let $A$ be a unimodular symmetric lattice of rank $n\ge1$ over $\Zl$ for $\ell$ odd. Put $I_b^0=I_b$
and $I_b^1=I_b^{\det}$. For $\epsilon=0,1$ one has
\begin{equation}\label{eq:sat}
 I_b^\epsilon=A^{\otimes b}\cap
 \big((A\otimes\Ql)^{\otimes b}\big)^{\Orth,\det^\epsilon},
 \qquad \rk I_b^\epsilon=\sum_{\lambda\in\Lambda_\epsilon(b,n)} f^\lambda ,
\end{equation}
where the superscript on the right denotes the indicated character space of the algebraic group.
These two lattices together form a direct summand of $A^{\otimes b}$. For $r\le n$ all $(2r-1)!!$
pairing tensors form a basis of $I_{2r}$, and $I_n^{\det}=\Zl\,\Omega_A$.
\end{proposition}

\begin{proof}
For each standard tableau of each allowed shape take its columns in order, read from top to bottom.
In the odd-row case place $\Omega_A$ in the first column, which has length $n$, and remove this column.
All remaining row lengths are even. Pair consecutive columns, which therefore have equal heights.
For columns $I=(i_1,\ldots,i_h)$ and $J=(j_1,\ldots,j_h)$ take the tensor
\[
 B_{I,J}=\sum_{\pi\in\mathfrak S_h}\sgn(\pi)\,
   \gamma_{\{\{i_s,j_{\pi(s)}\}:1\le s\le h\}}
\]
on those slots. Assemble these factors in their prescribed slots to obtain one tensor per tableau.
It belongs to $I_b^\epsilon$ and transforms by $\det^\epsilon$.

Choose an orthogonal basis with unit norms $d_1,\dots,d_n$. Such a basis exists by splitting off a
vector of unit norm repeatedly: if all norms vanish modulo $\ell$, polarization contradicts
non-degeneracy. Use this basis also for $\Omega_A$. Order coordinates of the tensor power by the
lexicographic order on index words of length $b$. In $B_{I,J}$ a coordinate is the determinant of
the matrix of inverse-form entries with the indicated row and column indices. Thus both columns must
carry distinct indices within each column and the same set of indices as each other. The least possible
word assigns $1,\ldots,h$ in order down each column of height $h$, including the volume column if
present. Indeed at the first difference the smaller indices in that column have already been used.
This coefficient is a unit, each column pair contributing $\prod_{i=1}^h d_i^{-1}$.

The least word gives the row of every entry, so determines the tableau since rows increase. Ordering
the tensors by these words gives a triangular minor with unit diagonal entries, even when the two
characters are taken together. The resulting span is a direct summand. Its dimension over $\Ql$
attains the upper bound of \cref{lem:FFT} after scalar extension. This proves \eqref{eq:sat} and the
same spanning assertion over any characteristic-zero field by the identical construction over its
algebraic closure and descent. For $r\le n$ label the pairs of a fixed matching by distinct basis
indices and use the corresponding coordinate. It is a unit for that matching and zero for all other
matchings, proving independence. The last assertion follows from \eqref{eq:OmegaJ}.
\end{proof}

\begin{corollary}[Invariants of Zariski-dense subgroups]\label{cor:dense}
Let $\ell$ be an odd prime, $A$ a unimodular lattice of odd rank $n$ over $\Zl$ and $\Gamma$ a subgroup of
$\Orth(A)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\Gamma$ is Zariski dense in $\Orth(A\otimes\Ql)$, then $(A^{\otimes b})^\Gamma=I_b$ for even
$b$ and $(A^{\otimes b})^\Gamma=0$ for odd $b$.
\item If $\Gamma\subseteq\SO(A)$ is Zariski dense in $\SO(A\otimes\Ql)$, then $(A^{\otimes b})^\Gamma=I_b$
for even $b$ and $(A^{\otimes b})^\Gamma=I^{\det}_b$ for odd $b$ (which is zero for $b<n$).
\end{enumerate}
The same statements hold with $\Ql$-coefficients for every prime $\ell$ and every non-degenerate
quadratic space of odd dimension over $\Ql$, without saturation.
\end{corollary}

\begin{proof}
The stabiliser of a tensor is Zariski closed, so a tensor in $A^{\otimes b}\otimes\Ql$ fixed by $\Gamma$
is fixed by the Zariski closure, in particular by all points of $\Orth$ (resp.\ $\SO$) with values in
$\Qlbar$. By \cref{prop:saturation} and its proof over $\Qlbar$ it lies in the $\Qlbar$-span, hence in the $\Ql$-span, of the
tensors $\gamma_\mu$ (resp.\ $\gamma_\mu$ or $\Omega_J\otimes\gamma_\mu$), all of which are fixed by
$\Gamma$. Therefore $(A^{\otimes b})^\Gamma$ is the intersection of $A^{\otimes b}$ with this
$\Ql$-span, and \cref{prop:saturation} identifies the intersection.
\end{proof}

\begin{remark}\label{rem:symplectic}
For classical invariant theory and integral or modular approaches see \cite{Wey46,DCP76,DH09}.
The proof above uses neither a modular first fundamental theorem for $\SO$ nor division by $n!$.
It does not compute invariants of the special fibre in characteristic two (compare \cite{DF04,DF05}).
For symplectic tensors see \cite{DDH08}.
\end{remark}

\section{Cycle classes on powers over number fields}\label{sec:cycles}

This section proves \cref{thm:B,thm:C}. At odd primes the cohomology of a power of $S$ is decomposed into blocks
according to the K\"unneth formula and the splitting $H_\ell=N_\ell\perp T_\ell$. The Galois invariants of
each block are computed with \cref{cor:dense}; and each invariant is written as the class of a cycle, with
the single exception of the determinant tensor.

\subsection{Blocks}\label{ssec:blocks}
Let $k$ be a field of characteristic different from $2$, $\sigma\in\cU(k)$, $S=S_\sigma$, and let $\ell$
be an odd prime different from the characteristic. For $n\ge1$ a \emph{type} is a map
$\tau\colon\{1,\dots,n\}\to\{0,\mathrm N,\mathrm T,4\}$; its weight is
$c(\tau)=\#\tau^{-1}(\mathrm N)+\#\tau^{-1}(\mathrm T)+2\,\#\tau^{-1}(4)$. Put
\begin{equation}\label{eq:blocks}
\begin{gathered}
 H_\tau=\bigotimes_{i=1}^nH_{\tau(i)},\qquad H_{\mathrm N}=N_\ell,\qquad H_{\mathrm T}=T_\ell,\\
 H_0=H^0_{\et}(S_{\kbar},\Zl)=\Zl\cdot1,\qquad
 H_4=H^4_{\et}(S_{\kbar},\Zl(2))=\Zl\,[\pt].
\end{gathered}
\end{equation}
The cohomology of a K3 surface is torsion free and vanishes in odd degrees, so the K\"unneth formula and
\cref{lem:NT}\,(c) give a $G_k$-stable decomposition
\begin{equation}\label{eq:kunneth}
 H^{2c}_{\et}\bigl(S^n_{\kbar},\Zl(c)\bigr)=\bigoplus_{c(\tau)=c}H_\tau .
\end{equation}

\begin{lemma}[Projectors]\label{lem:projectors}
The surface $S$ has a $k$-rational point $x_0$. For every type $\tau$ the projector of
\eqref{eq:kunneth} onto $H_\tau$ is induced by an algebraic correspondence with coefficients in
$\ZZ[\frac12]$ defined over $k$. Consequently, for every extension $k'$ of $k$ in $\kbar$, the image of
$\CH^c(S^n_{k'})\otimes\Zl$ under the cycle class map is the direct sum of its intersections with the
blocks $H_\tau$.
\end{lemma}

\begin{proof}
The ramification curve $R_1$ is isomorphic to the line $A_1\cong\PP^1_k$, so $S(k)\ne\emptyset$. On
$S\times S$ consider the cycles
\[
 \pi^0=x_0\times S,\qquad \pi^4=S\times x_0,\qquad \pi^{\mathrm T}=\tfrac12(\Delta_S-\Gamma_\iota),\qquad
 \pi^{\mathrm N}=\Delta_S-\pi^0-\pi^4-\pi^{\mathrm T}.
\]
By \eqref{eq:diag} and \cref{lem:beta} their classes are $[\pt]\otimes1$, $1\otimes[\pt]$,
$\gamma_{T_\ell}$ and $\gamma_{N_\ell}$, and as correspondences
$x\mapsto\mathrm{pr}_{2*}(\cl(\pi)\cup\mathrm{pr}_1^*x)$ they act on $H^*(S_{\kbar},\Zl)$ as the
projectors onto $H^0$, $H^4$, $T_\ell$ and $N_\ell$ respectively. The exterior product
$\pi^{\tau(1)}\times\dots\times\pi^{\tau(n)}$ on $S^n\times S^n$ induces the projector onto $H_\tau$.
Correspondences act compatibly on Chow groups and on cohomology, which gives the last assertion.
\end{proof}

\begin{lemma}[Algebraic classes in the blocks]\label{lem:algblocks}
Let $k'\subseteq\kbar$ be an extension of $k_\nu$. For every type $\tau$ of weight $c$, every family of
indices $(r_i)_{i\in\tau^{-1}(\mathrm N)}$ in $\{1,\dots,15\}$ and every perfect matching $\mu$ of
$\tau^{-1}(\mathrm T)$, the tensor
\begin{equation}\label{eq:blockgen}
 \bigotimes_{i\in\tau^{-1}(0)}1\ \otimes\bigotimes_{i\in\tau^{-1}(4)}[\pt]\ \otimes
 \bigotimes_{i\in\tau^{-1}(\mathrm N)}\cl(D_{r_i})\ \otimes\ \gamma_\mu\ \in H_\tau
\end{equation}
is the class of a cycle in $\CH^c(S^n_{k'})\otimes\ZZ[\frac12]$. As the indices and the matching vary,
these tensors generate the $\Zl$-module $H_{\tau,\mathrm N}\otimes I_{b}$, where
$H_{\tau,\mathrm N}=\bigotimes_{i\notin\tau^{-1}(\mathrm T)}H_{\tau(i)}$, $b=\#\tau^{-1}(\mathrm T)$ and
$I_b\subseteq T_\ell^{\otimes b}$ is the span of the pairing tensors.
\end{lemma}

\begin{proof}
The tensor \eqref{eq:blockgen} is the class of the exterior product, arranged in the order of the
factors, of the cycles $S$, $x_0$, $D_{r_i}$ and of one copy of $\tfrac12(\Delta_S-\Gamma_\iota)$ for each
pair of $\mu$; the curves $D_r$ are defined over $k_\nu$ by \cref{lem:galN}, and the class of
$\tfrac12(\Delta_S-\Gamma_\iota)$ is $\gamma_{T_\ell}$ by \cref{lem:beta}. The classes $\cl(D_r)$ form a
basis of $N_\ell$ by \cref{lem:NT}\,(c), which gives the generation statement.
\end{proof}

\subsection{Descent}\label{ssec:descent}
Cycles over the node field are brought down to the base field by averaging; this costs nothing at odd
primes because the degree of the node field is a power of two.

\begin{lemma}[Descent]\label{lem:descent}
Let $k'/k$ be a finite Galois extension of degree $d$ prime to $\ell$, and let
$x\in H^{2c}_{\et}(S^n_{\kbar},\Zl(c))^{G_k}$. If $m\,x=\cl(z)$ for some $m\in\Zl$ and
$z\in\CH^c(S^n_{k'})\otimes\Zl$, then $m\,x=\cl(z_0)$ for some $z_0\in\CH^c(S^n_k)\otimes\Zl$.
\end{lemma}

\begin{proof}
Let $\varpi\colon S^n_{k'}\to S^n_k$ be the projection. Then $\varpi^*\varpi_*z=\sum_{g\in\Gal(k'/k)}g^*z$,
so the class of $\varpi_*z$ in the cohomology of $S^n_{\kbar}$ is $\sum_gg\cdot\cl(z)=d\,m\,x$, because
$x$ is $G_k$-invariant. Take $z_0=d^{-1}\varpi_*z$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}\label{ssec:proofB}
Let $K$, $\sigma$ be as in the theorem, $\ell$ odd, and $G=G_{\Knu}$. By \cref{lem:galN}, $G$ acts
trivially on $N_\ell$, so for a type $\tau$ with $b=\#\tau^{-1}(\mathrm T)$,
\begin{equation}\label{eq:blockinv}
 H_\tau^{\,G}=H_{\tau,\mathrm N}\otimes\bigl(T_\ell^{\otimes b}\bigr)^{G}.
\end{equation}
The image $\Gamma$ of $G$ in $\Orth(T_\ell)$ is Zariski dense in $\Orth(T_\ell\otimes\Ql)$. This follows from
\cref{prop:monodromy} with $K'=\Knu$, since $BD\notin(\Knu)^{\times2}$ by hypothesis. As $T_\ell$ is
unimodular of rank $7$ (\cref{lem:NT}), \cref{cor:dense}\,(a) gives
\begin{equation}\label{eq:TinvB}
 \bigl(T_\ell^{\otimes b}\bigr)^{G}=\begin{cases} I_b&b\text{ even},\\ 0&b\text{ odd}.\end{cases}
\end{equation}
By \eqref{eq:kunneth}, \eqref{eq:blockinv}, \eqref{eq:TinvB} and \cref{lem:algblocks}, the module
$H^{2c}_{\et}(S^n_{\Kbar},\Zl(c))^{G}$ is generated by the classes \eqref{eq:blockgen}, which are classes
of cycles on $S^n_{\Knu}$ with coefficients in $\ZZ[\frac12]\subset\Zl$. Hence
$\cl^{\,n,c}_{\Knu,\ell}$ is surjective. Now let $x$ be $G_K$-invariant. It is $G$-invariant, hence
$x=\cl(z)$ with $z$ over $\Knu$; the degree $[\Knu:K]$ is a power of $2$, and \cref{lem:descent} with
$m=1$ shows that $x$ is the class of a cycle over $K$. Moreover
$x=[\Knu:K]^{-1}\sum_{g\in\Gal(\Knu/K)}g\,x$ is a $\Zl$-linear combination of the averages over
$\Gal(\Knu/K)$ of the classes \eqref{eq:blockgen}. This proves \eqref{eq:Bsurj} and the description of
the generators.

With $\Ql$-coefficients and an arbitrary prime $\ell$ the same proof applies: $H^2\otimes\Ql$ is the
orthogonal sum of $N_\ell\otimes\Ql$, spanned by the classes of $D_1,\dots,D_{15}$, and $T_\ell\otimes\Ql$;
the invariants are given by the last sentence of \cref{cor:dense}; the classes \eqref{eq:blockgen} are
algebraic with rational coefficients; and averaging over $\Gal(\Knu/K)$ is possible with rational
coefficients. Finally, for $\sigma\in\cC$ and $K=\QQ$ the hypotheses hold by \cref{thm:A}\,(b),(d).
\qed

\begin{remark}\label{rem:ell2}
For $\ell=2$ the lattices $N_2$ and $T_2$ are not unimodular and $H_2\ne N_2\perp T_2$ (the index is
$2^7$ by \cref{lem:NT}\,(d)), and $\tfrac12(\Delta_S-\Gamma_\iota)$ is not an integral cycle. Whether
$\cl^{\,n,c}_{K,2}$ is surjective is not decided here, even for $n=2$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:C}}\label{ssec:proofC}
Let $K$, $\sigma$ be as in the theorem, so that $BD\in(\Knu)^{\times2}$, let $\ell$ be odd and
$G=G_{\Knu}$. The orientation character is trivial on $G$ (\cref{prop:orientation}), so the image
$\Gamma$ of $G$ lies in $\SO(T_\ell)$, and it is Zariski dense in $\SO(T_\ell\otimes\Ql)$ by
\cref{prop:monodromy}. By \cref{cor:dense}\,(b), with $\Omega_\ell=\Omega_{T_\ell}$,
\begin{equation}\label{eq:TinvC}
 \bigl(T_\ell^{\otimes b}\bigr)^{G}=\begin{cases} I_b&b\text{ even},\\ I_b^{\det}=
 \text{span of the tensors }\Omega_J\otimes\gamma_\mu&b\text{ odd},\end{cases}
 \qquad\bigl(T_\ell^{\otimes7}\bigr)^{G}=\Zl\,\Omega_\ell .
\end{equation}

\emph{Part} (a). By \eqref{eq:kunneth}, \eqref{eq:blockinv} and \eqref{eq:TinvC}, the invariants of $G$
in a block $H_\tau$ are generated by the tensors \eqref{eq:blockgen} if $b=\#\tau^{-1}(\mathrm T)$ is
even, and by the tensors obtained from \eqref{eq:blockgen} by replacing $\gamma_\mu$ with
$\Omega_J\otimes\gamma_\mu$ if $b$ is odd. These are exterior products of the classes \eqref{eq:gens} and
of exactly one copy of $\Omega_\ell$ in the second case.

\emph{Part} (b). Write $\operatorname{Im}^{\,n,c}_{k'}$ for the image of $\CH^c(S^n_{k'})\otimes\Zl$ under
the cycle class map. For $(n,c)=(7,7)$ the block of type $(\mathrm T,\dots,\mathrm T)$ is
$T_\ell^{\otimes7}$, with invariants $\Zl\Omega_\ell$, and in every other block of weight $7$ on $S^7$
the number of $\mathrm T$-slots is less than $7$, so its invariants are generated by classes
\eqref{eq:blockgen} and are algebraic over $\Knu$ by \cref{lem:algblocks}. By \cref{lem:projectors},
$\operatorname{Im}^{7,7}_{\Knu}$ is the direct sum of its intersections with the blocks; hence
\[
 \coker\bigl(\cl^{\,7,7}_{\Knu,\ell}\bigr)\cong
 \Zl\Omega_\ell\big/\bigl(\operatorname{Im}^{7,7}_{\Knu}\cap\Zl\Omega_\ell\bigr)=\Zl/\ell^{\nu}\Zl
\]
by the definition \eqref{eq:nu} of $\nu$. Assume $\nu<\infty$ and let $z_0\in\CH^7(S^7_{\Knu})\otimes\Zl$
have class $\ell^\nu\Omega_\ell$. For arbitrary $(n,c)$, multiplying a generator of part (a) that
contains $\Omega_\ell$ by $\ell^\nu$ gives the class of the exterior product of $z_0$, placed on the
factors indexed by $J$, with the cycles of \cref{lem:algblocks} on the other factors. Therefore
\begin{equation}\label{eq:killKnu}
 \ell^{\nu}\cdot H^{2c}_{\et}\bigl(S^n_{\Kbar},\Zl(c)\bigr)^{G_{\Knu}}\subseteq\operatorname{Im}^{\,n,c}_{\Knu}.
\end{equation}
If $x$ is $G_K$-invariant, then $\ell^\nu x\in\operatorname{Im}^{\,n,c}_{\Knu}$ by \eqref{eq:killKnu},
and \cref{lem:descent} with $m=\ell^\nu$ gives $\ell^\nu x\in\operatorname{Im}^{\,n,c}_{K}$. This is
\eqref{eq:killed}. If $z$ has class $a\,\Omega_\ell$ with $a\ne0$, then $\nu\le v_\ell(a)$ by
\eqref{eq:nu}.

\emph{Part} (c). (iii)$\Rightarrow$(ii) is \eqref{eq:killKnu} with $\nu=0$, and (ii)$\Rightarrow$(i) is
\cref{lem:descent}. (i)$\Rightarrow$(iv) is trivial. For (iv)$\Rightarrow$(iii), let $J$ be a set of
cardinality $r$ with $BD\prod_{i\in J}d_i\in K^{\times2}$; it exists by \eqref{eq:kummercrit}. On $G_K$
this means $\delta_\sigma=\prod_{i\in J}\chi_{d_i}$. With the classes $\eta_i$ of \eqref{eq:eta} put
\begin{equation}\label{eq:xJ}
 x_J=\Omega_\ell\otimes\bigotimes_{i\in J}\eta_i\ \in\ T_\ell^{\otimes7}\otimes N_\ell^{\otimes r}\subset
 H^{2(7+r)}_{\et}\bigl(S^{7+r}_{\Kbar},\Zl(7+r)\bigr).
\end{equation}
By \cref{lem:galN}, each $g\in G_K$ acts on $\eta_i$ through $\chi_{d_i}$.
Its action on $\Omega_\ell$ is given by $\delta_\sigma$. The product
character on $x_J$ is therefore trivial. By (iv) there is
$z\in\CH^{7+r}(S^{7+r}_K)\otimes\Zl$ with $\cl(z)=x_J$. Let $\mathcal E_J$ be the exterior product of the
divisors $\wt E_{P_i^+}-\wt E_{P_i^-}$, $i\in J$, a cycle of codimension $r$ on $S^r_{\Knu}$ with class
$\bigotimes_{i\in J}\eta_i$, and let $\mathrm{pr}\colon S^7\times S^r\to S^7$ and
$\mathrm{pr}'\colon S^7\times S^r\to S^r$ be the projections. The cycle
\[
 z'=\mathrm{pr}_*\bigl(z\cdot\mathrm{pr}'^*\mathcal E_J\bigr)\in\CH^7(S^7_{\Knu})\otimes\Zl
\]
has class
\begin{equation}\label{eq:contract}
 \cl(z')=\Omega_\ell\cdot\prod_{i\in J}\langle\eta_i,\eta_i\rangle=(-4)^r\,\Omega_\ell ,
\end{equation}
by the projection formula and \eqref{eq:eta}. Since $-4$ is a unit in $\Zl$, $\Omega_\ell$ lies in
$\operatorname{Im}^{7,7}_{\Knu}$, that is, $\nu=0$.

\emph{Part} (d). Let $\ell$ be any prime and work with $\Ql$-coefficients. The decomposition
\eqref{eq:kunneth}, the invariants \eqref{eq:TinvC} and the algebraicity of \eqref{eq:blockgen} hold
rationally (last sentence of \cref{cor:dense}; \cref{lem:beta}), and the projectors of
\cref{lem:projectors} are algebraic with rational coefficients. Hence the cycle class map for $S^n_{\Knu}$
is surjective onto the invariants, for all $n$ and $c$, as soon as a generator of
$\wedge^7(T_\ell\otimes\Ql)$ is in its image, and surjectivity for $S^7_{\Knu}$ in codimension $7$ is
equivalent to this condition by the block decomposition. Descent to $K$ and the converse are proved as in
part (c), with $\Ql$ in place of $\Zl$. For odd $\ell$ the condition is $\nu_\ell(\sigma,K)<\infty$ by
\eqref{eq:nu}. \qed

\subsection{Exact annihilators over the base field}\label{ssec:ann}
Work under the assumptions of \cref{thm:C}; keep its $r$ and $\nu$. For $0\le c\le 2n$ put
$k=\min(c,2n-c)$. For odd $b\ge7$ set
\[
 L_b=I_b^{\det}\cap\cl\big(\CH^b(S^b_{\Knu})\otimes\Zl\big),\qquad
 h_b=\rk I_b^{\det}=\sum_{\lambda\in\Lambda_1(b,7)}f^\lambda ,
\]
where $A=T_\ell$ in \cref{prop:saturation}. In the divisor basis replace each conjugate pair by its sum
and difference. The resulting fifteen labelled vectors have characters $1$ (eleven labels) and
$\chi_{d_i}$ ($1\le i\le4$), allowing coincidences. Let $m_a$ count the length-$a$ words on these labels
whose product of characters is $\delta_\sigma$. Define
\[
 M_b(n,c)=\sum_{\substack{a,x,y\ge0\\a+b+x+y=n\\a+b+2y=c}}
 \frac{n!}{a!\,b!\,x!\,y!}\,m_a .
\]

\begin{proposition}[Threshold and annihilator]\label{prop:ann}
Writing $C_{n,c}=\coker(\cl^{\,n,c}_{K,\ell})$, we have
\begin{align}
 C_{n,c}&\cong\bigoplus_{\substack{7\le b\le k-r\\ b\ {\rm odd}}}
           (I_b^{\det}/L_b)^{\oplus M_b(n,c)},\label{eq:blocks-coker}\\
 \operatorname{Ann}_{\Zl} C_{n,c}
   &=\begin{cases}\Zl& k<7+r,\\ \ell^\nu\Zl& k\ge7+r.\end{cases}\label{eq:ann}
\end{align}
In particular $C_{n,c}=0$ below the threshold. For $7+r\le k\le8+r$ it is isomorphic to
$(\Zl/\ell^\nu\Zl)^{\oplus M_7(n,c)}$. These statements include $\ell^\infty=0$.
\end{proposition}

\begin{proof}
The new basis is integral since $2$ is a unit. A word with the required character yields a subset of
the four indices by reducing occurrences modulo two; conversely a minimal such subset can be padded by
trivial labels. Thus $m_a>0$ exactly for $a\ge r$. A block has $a$ divisor slots, $b$ transcendental
slots, $x$ slots of degree zero and $y$ of degree four. Necessarily $a+b\le k$. For every $b\le k-r$
one can use $a=k-b$, $y=(c-k)/2$, $x=n-k-y$, so $M_b(n,c)>0$.

Over $\Knu$ separate blocks by \cref{lem:projectors}. The even-$b$ invariants are algebraic. For odd
$b$ the transcendental invariant space is $I_b^{\det}$ with $G_K$ acting by $\delta_\sigma$.
Consequently exactly the words counted by $m_a$ contribute over $K$. Their coefficients can be
extracted individually by intersecting with the dual divisor classes over $\Knu$ and pushing forward,
using the point and the unit for the remaining duals. The dual divisors are integral linear combinations
over $\Zl$ by unimodularity. Thus every algebraic class gives coefficients in $L_b$. Conversely every
such coefficient yields a class over $\Knu$ by exterior product, and the selected tensors descend by
\cref{lem:descent}. This proves \eqref{eq:blocks-coker}. At $b=7$ the quotient is precisely
$\Zl/\ell^\nu\Zl$. Each other quotient is killed by $\ell^\nu$ by exterior products with the form
tensor, proving \eqref{eq:ann}.
\end{proof}

\subsection{Multiplicities from contractions}\label{ssec:mult}
For odd $b\ge9$ use the positive integers
\[
 e_\lambda=3b+\sum_{(i,j)\in\lambda}(j-i),\qquad
 d_b=\prod_{\lambda\in\Lambda_1(b,7)} e_\lambda,\qquad
 D_b=d_9d_{11}\cdots d_b,\qquad D_7=1.
\]
Here $(i,j)$ are row and column numbers starting at $1$.

\begin{proposition}[Integral bounds and exact multiplicities]\label{prop:mult}
For every odd $b\ge7$,
\[
 \ell^\nu I_b^{\det}\subseteq L_b,\qquad D_bL_b\subseteq\ell^\nu I_b^{\det}.
\]
If $\nu=\infty$, or if $\ell$ divides none of the $D_b$ occurring in \eqref{eq:blocks-coker}, then
\[
 C_{n,c}\cong(\Zl/\ell^\nu\Zl)^{\oplus\sum_b M_b(n,c)h_b}
\]
with the same range of $b$. For example $h_9=28$, $d_9=9$ and $d_{11}=22\cdot16$.
\end{proposition}

\begin{proof}
The first inclusion follows from \eqref{eq:OmegaJ} and exterior products. The second is clear at $b=7$.
Let $Q_{st}$ contract positions $s,t$ by the form and insert the form tensor back into those slots.
The contraction is induced by pullback along the diagonal of the two surface factors followed by
integration over that surface. Insertion is exterior product with the correspondence of \cref{lem:beta}.
Thus contraction takes $L_b$ into $L_{b-2}$ and insertion takes $I_{b-2}^{\det}$ into $I_b^{\det}$.

On $I_b^{\det}\otimes\Ql$ we claim that
\[
 \mathcal L_b:=\sum_{s<t}Q_{st}=3b\,\id+\sum_{s<t}(s\,t).
\]
Indeed over $\Qlbar$ take an orthonormal basis and put $X_{ij}=E_{ij}-E_{ji}$ for $i<j$. The diagonal
Lie action of each $X_{ij}$ kills every invariant. Sum the squares of these actions, using
$\sum_{i<j}X_{ij}^2=-6\,\id$ on one slot and $\sum_{i<j}X_{ij}\otimes X_{ij}=Q_{12}-(1\,2)$ on two.
This gives the identity.

The transposition sum acts on shape $\lambda$ by the sum of contents $\sum_{(i,j)\in\lambda}(j-i)$.
Indeed the central operator $\sum_{i,j} E_{ij}E_{ji}$ for the diagonal $\mathfrak{gl}_7$ action equals
$7b\,\id+2\sum_{s<t}(s\,t)$ by expansion. On a highest weight vector, commuting the raising operators
to the right gives $\sum_i\lambda_i^2+\sum_{i<j}(\lambda_i-\lambda_j)$, proving the formula.
Only the shapes in $\Lambda_1(b,7)$ contribute by \cref{lem:FFT}. Writing $\lambda_i=1+2\mu_i$ gives
\[
 e_\lambda=\sum_i\mu_i(9-2i+2\mu_i)
   =\sum_i(\mu_i+2\mu_i^2)+\sum_{i<j}(\mu_i-\mu_j)>0
\]
since $b>7$. The monic polynomial $\prod_\lambda (X-e_\lambda)$ annihilates $\mathcal L_b$ on
$I_b^{\det}$ by torsion freeness and has constant term $\pm d_b$. By induction
$D_{b-2}\mathcal L_b L_b\subseteq\ell^\nu I_b^{\det}$. The latter lattice is stable under $\mathcal L_b$,
so the polynomial identity gives the second inclusion. The remaining assertions follow by cancellation
when $D_b$ is a unit, or by torsion freeness when $\nu=\infty$. For $b=9$ the sole shape is $(3,1^6)$,
whose tableaux are specified by the two entries to the right of $1$. At $b=11$ the shapes are $(5,1^6)$
and $(3,3,1^5)$.
\end{proof}

\begin{remark}[Hodge classes]\label{rem:hodge}
Let $\sigma\in\cU(\CC)$ with $\rho(S_\sigma)=15$. By the proof of \cref{prop:monodromy} the Mumford--Tate
group of $H^2(S,\QQ(1))$ is $\SO(T_\QQ)$, so the Hodge classes on $S^n$ are the $\SO(T_\QQ)$-invariants
of the blocks, and the proof of \cref{thm:C}(d) shows that the Hodge conjecture holds for all powers of $S$ if
and only if a generator of $\wedge^7T_\QQ$ is the class of an algebraic cycle with rational coefficients
on $S^7$; in any case the Hodge classes on $S^n$ are spanned by classes of cycles and their exterior
products with that generator.
\end{remark}

\subsection{What the algebraicity of the volume class gives}\label{ssec:conditional}
We now make explicit the consequence of the main assertion of \cite{XV} on the volume class. It is the
only place where a result of \cite{XV} beyond \cref{sec:geometry,sec:orientation} is invoked, and it is
invoked as a hypothesis.

\begin{hypothesis}[Algebraic volume class]\label{hyp:volume}
For the fibre $S=S_\sigma$ over a number field $K$ there are a cycle $Z$ of codimension $7$ on
$S^7_{\Kdel}$ with integer coefficients and a non-zero integer $a(Z)$ such that the component of
$\cl(Z)$ in $T^{\otimes7}$ is $a(Z)\,\Omega$, where $\Omega$ is the determinant tensor of the lattice
$T\subset H^2(S(\CC),\ZZ(1))$ of anti-invariant classes.
\end{hypothesis}

According to \cite[Theorem~D]{XV}, whose proof rests on \cite[Theorems~11.2 and 12.1]{XV}, the volume
class of every fibre is algebraic with rational coefficients, and for a fibre over a number field it is
represented over the orientation field; clearing denominators, this is \cref{hyp:volume}. The following implication uses this input explicitly, as in
\cref{ssec:XV}.

\begin{corollary}[Conditional]\label{cor:conditional}
Let $K$ be a number field and $\sigma\in\cU(K)$ with $\rho(S_{\sigma,\Kbar})=15$, and assume
\cref{hyp:volume} for $S_\sigma$. Then for every finite extension $K'$ of $K$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the Tate conjecture holds for all powers of $S_{K'}$: $\cl^{\,n,c}_{K',\ell}\otimes\Ql$ is
surjective for all $n$, $c$ and $\ell$;
\item for every odd $\ell$ the cokernel of $\cl^{\,n,c}_{K',\ell}$ is killed by the $\ell$-part of
$a(Z)$, for all $n$ and $c$; in particular $\cl^{\,n,c}_{K',\ell}$ is surjective for all odd
$\ell\nmid a(Z)$.
\end{enumerate}
\end{corollary}

\begin{proof}
If $BD\notin(K'_\nu)^{\times2}$ both statements follow from \cref{thm:B}. Otherwise
$K'_\delta\subseteq K'_\nu$, so $Z$ is defined over $K'_\nu$; the comparison isomorphism identifies
$T\otimes\Zl$ with $T_\ell$ and $\Omega$ with a unit multiple of $\Omega_\ell$; and by
\cref{lem:projectors} the component $a(Z)\,\Omega$ of $\cl(Z)$ is again the class of a cycle. Hence
$\nu_\ell(\sigma,K')\le v_\ell(a(Z))$, and \cref{thm:C}\,(b),(d) give the claims.
\end{proof}

\begin{question}\label{q:nu}
Is $\nu_\ell(\sigma,K)=0$ for all odd $\ell$, all $\sigma$ with Picard number fifteen and all $K$ with
$BD\in(\Knu)^{\times2}$? The factorial in \cite[Theorem~15.5]{XV} alone gives
no obstruction at $3,5,7$ by \cref{kten:test}. By \cref{thm:C}\,(c) the question is equivalent to the integral
Tate conjecture for all powers of the fibres of this family of
geometric Picard number fifteen over number fields at odd primes,
using \cref{thm:B} for the complementary fields.
\end{question}

\section{Reductions modulo primes}\label{sec:reductions}

This section proves \cref{thm:D}. Throughout, $K$ is a number field, $\sigma\in\cU(K)$ and
$\rho(S_{\sigma,\Kbar})=15$; a prime $\fp$ of $K$ is good if its residue characteristic $p$ is odd, the
coordinates of $\sigma$ are $\fp$-integral and $(b_1-b_2)(c_1-c_2)BLD$ is a $\fp$-unit. For a good prime,
$\FF_\fp=\Fq$, $S_\fp$ is the fibre of the family of \cref{lem:K3} at $\sigma\bmod\fp$, and $g=g_\fp$ is
the geometric Frobenius acting on $H_\ell$ for $\ell\ne p$. We
use $H_\ell=N_\ell\oplus T_\ell$ integrally only for odd $\ell$,
and after tensoring with $\Ql$ for all $\ell\ne p$. We take $P_\fp$, $\Phi_\fp$,
$\delta_\fp$, $\lambda_i$ as in \eqref{eq:Pfp} and \eqref{eq:Phi}.

\subsection{Picard numbers of the reductions}\label{ssec:picred}
The Tate conjecture for K3 surfaces over finite fields translates Picard numbers into multiplicities of
eigenvalues. The following lemma is local and applies to every
$\sigma\in\cU(\Fq)$ for odd $q$, with $S_\fp$ denoting that
finite-field fibre. It requires no lift to a number field.

\begin{lemma}\label{lem:picred}
Let $\fp$ be a good prime and $h\ge1$. Then
\begin{equation}\label{eq:picred}
 \rho\bigl(S_\fp\otimes\FF_{q^h}\bigr)=11+\#\{i:\chi_{d_i}(\Frob_\fp)^h=1\}
 +\dim\ker\bigl(g^h-1\,|\,T_\ell\otimes\Ql\bigr),
\end{equation}
and $\rho(S_\fp\otimes\overline{\FF}_q)$ is $15$ plus the number of roots of $P_\fp$, counted with
multiplicity, that are roots of unity. For odd $\ell\ne p$,
\begin{equation}\label{eq:NSred}
 \NS\bigl(S_\fp\otimes\overline{\FF}_q\bigr)\otimes\Zl=N_\ell\oplus T_\ell^{\mathrm{tors}},\qquad
 T_\ell^{\mathrm{tors}}=\bigcup_{h\ge1}\ker\bigl(g^h-1\,|\,T_\ell\bigr),
\end{equation}
and the anti-invariant part of $\NS(S_\fp\otimes\overline{\FF}_q)$ tensored with $\Zl$ is
$T_\ell^{\mathrm{tors}}$.
\end{lemma}

\begin{proof}
By the Tate conjecture for K3 surfaces over finite fields of odd characteristic
\cite[Theorem~1]{MP15} (see also \cite{NO85,Mau14,Ch13}), the cycle class map identifies
$\NS(S_\fp\otimes\FF_{q^h})\otimes\Ql$ with the kernel of $g^h-1$ on $H_\ell\otimes\Ql$.
The intersection pairing on this kernel is nondegenerate by the
Hodge index theorem, since it contains an ample class. Its
orthogonal complement is stable under the isometry $g^h$ and has
no fixed vector. Hence the dimension of the kernel equals the
algebraic multiplicity of $1$. On $N_\ell\otimes\Ql$ the element $g$ acts by \eqref{eq:Ndecomp}, with eigenvalue $1$
on eleven classes and eigenvalue $\chi_{d_i}(\Frob_\fp)$ on $\eta_i$; this gives \eqref{eq:picred}, and
the geometric Picard number is obtained for $h$ divisible by the orders of all roots of unity among the
roots of $P_\fp$. For \eqref{eq:NSred}: by the Kummer sequence the cokernel of
$\NS(S_\fp\otimes\overline{\FF}_q)\otimes\Zl\to H_\ell$ is torsion free, so the image is the intersection
of $H_\ell$ with the span of the Tate classes over all $\FF_{q^h}$, which is $N_\ell\oplus
T_\ell^{\mathrm{tors}}$ because $H_\ell=N_\ell\perp T_\ell$ and all of $N_\ell$ is algebraic.
\end{proof}

\subsection{Multiplicative relations between Frobenius eigenvalues}\label{ssec:relations}
The condition that $\lambda_1,\lambda_2,\lambda_3$ be multiplicatively independent is not Zariski closed.
The next lemma shows that, nevertheless, a failure of independence always produces one of finitely many
relations; this is a direct argument in the spirit of Serre's theory of Frobenius tori.

\begin{lemma}[Finitely many relations]\label{lem:relations}
There are a finite set $\mathcal A\subset\ZZ^3\setminus\{0\}$ and an integer $M_0\ge1$, depending only on
$[K:\QQ]$, with the following property. If $\fp$ is a good prime and $\lambda_1,\lambda_2,\lambda_3$ are
multiplicatively dependent, then
\begin{equation}\label{eq:relation}
 \lambda_1^{M_0a_1}\lambda_2^{M_0a_2}\lambda_3^{M_0a_3}=1\qquad\text{for some }a\in\mathcal A .
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathbb L\subset\Qbar$ be the splitting field of $\Phi_\fp$; its degree over $\QQ$ is at most
$6!=720$. Let $w$ be a place of $\mathbb L$ above $p$, normalised by $w(q)=1$. The value group of $w$ on
$\mathbb L^\times$ is $\frac{1}{ef}\ZZ$, where $q=p^f$ with $f\le[K:\QQ]$ and $e\le720$ is the ramification
index of $w$. Since $q\lambda_i$ and $q\lambda_i^{-1}$ are algebraic integers (\cref{ssec:frobT}),
$-1\le w(\lambda_i)\le1$. Hence the vector
\[
 \nu_w=\bigl(w(\lambda_1),w(\lambda_2),w(\lambda_3)\bigr)
\]
lies in the finite set $\mathcal V=\bigl(\tfrac1{M}\ZZ\cap[-1,1]\bigr)^3$, $M=(720\,[K:\QQ])!$, which
depends only on $[K:\QQ]$.

Let $\Lambda=\{a\in\ZZ^3:\prod_i\lambda_i^{a_i}\text{ is a root of unity}\}$. We claim that
\begin{equation}\label{eq:Lambda}
 \Lambda=\bigl\{a\in\ZZ^3:\ a\cdot\nu_w=0\text{ for all places }w\mid p\text{ of }\mathbb L\bigr\}.
\end{equation}
The inclusion $\subseteq$ is clear. Conversely let $a\cdot\nu_w=0$ for all $w\mid p$ and put
$\upsilon=\prod_i\lambda_i^{a_i}\in\mathbb L^\times$. Then $\upsilon$ is a unit at all places above $p$
by assumption, a unit at all other finite places because the $\lambda_i$ are, and of absolute value $1$
at all archimedean places because the $\lambda_i$ are \cite{Del72}. By Kronecker's theorem \cite{Kro57},
$\upsilon$ is a root of unity.

For every subset $\mathcal W\subseteq\mathcal V$ that does not span $\QQ^3$ choose a non-zero
$a_{\mathcal W}\in\ZZ^3$ orthogonal to $\mathcal W$, and let $\mathcal A$ be the finite set of these
vectors. If the $\lambda_i$ are dependent, then $\Lambda\ne0$, so by \eqref{eq:Lambda} the set
$\mathcal W=\{\nu_w\}_{w\mid p}$ does not span $\QQ^3$, and $a=a_{\mathcal W}\in\Lambda$. The root of
unity $\prod_i\lambda_i^{a_i}$ lies in $\mathbb L$, so its order $m$ satisfies $\varphi(m)\le720$; let
$M_0$ be the least common multiple of all such $m$. Then \eqref{eq:relation} holds.
\end{proof}

\begin{lemma}[The exceptional locus]\label{lem:locus}
Let $V=T_\ell\otimes\Ql$. There is a Zariski closed subset $Y$ of the algebraic group $\Orth(V)$, stable
under conjugation and containing neither of the two connected components of $\Orth(V)$, such that
$g_\fp\in Y$ for every good prime $\fp\nmid\ell$ at which $\lambda_1,\lambda_2,\lambda_3$ are
multiplicatively dependent.
\end{lemma}

\begin{proof}
For $a\in\mathcal A$ consider the Laurent polynomial
\begin{equation}\label{eq:Fa}
 F_a(\lambda_1,\lambda_2,\lambda_3)=\prod_{\pi\in\mathfrak S_3}\ \prod_{s\in\{\pm1\}^3}
 \Bigl(\ \prod_{i=1}^3\lambda_{\pi(i)}^{\,s_iM_0a_i}-1\Bigr).
\end{equation}
It is invariant under permutations of the $\lambda_i$ and under each inversion
$\lambda_i\mapsto\lambda_i^{-1}$, hence a polynomial with integer coefficients in the elementary symmetric
functions of $y_i=\lambda_i+\lambda_i^{-1}$. For $g\in\Orth(V)$ write $\det(X-g)=(X-\det g)R_g(X)$ as in
\cref{lem:orthpoly}, with $R_g(X)=X^3\prod_i(X+X^{-1}-y_i)$; the elementary symmetric functions of the
$y_i$ are polynomials in the coefficients of $R_g$, which are regular functions on $\Orth(V)$. Thus
$g\mapsto F_a(g)$ is a regular, conjugation-invariant function on $\Orth(V)$, and we let $Y$ be the union
of the zero sets of the $F_a$, $a\in\mathcal A$. If the $\lambda_i$ of $g_\fp$ are dependent, the factor
of \eqref{eq:Fa} with $\pi=\id$ and $s=(1,1,1)$ vanishes for the vector $a$ of \cref{lem:relations}, so
$g_\fp\in Y$. Finally, over $\Qlbar$ the group $\SO(V)$ contains elements with eigenvalues
$1,\lambda_1^{\pm1},\lambda_2^{\pm1},\lambda_3^{\pm1}$ for arbitrary non-zero $\lambda_i$, and the other
component contains their negatives; as each $F_a$ is a non-zero Laurent polynomial and $M_0$ is even, no
$F_a$ vanishes identically on a component, and a finite union of proper closed subsets of an irreducible
variety is proper.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:D}, parts (a) and (b)}\label{ssec:proofDab}
Fix a prime $\ell$ and consider the representation $G_K\to\Orth(T_\ell)\subset\Orth(V)(\Ql)$, which is
unramified at all good primes not dividing $\ell$. By \cref{prop:monodromy} the Zariski closure of its
image is $\Orth(V)$ or $\SO(V)$. By \cref{lem:locus} no connected component of the closure is contained
in $Y$. The algebraic Chebotarev density theorem of Rajan \cite[Theorem~3]{Raj98}, which rests on Serre's
bounds \cite[Th\'eor\`eme~10]{Ser81}, states that for a closed subscheme $Y$ stable under conjugation the
set of unramified primes $\fp$ with $g_\fp\in Y$ has a density, equal to the proportion of connected
components of the Zariski closure contained in $Y$. Here this density is $0$. By \cref{lem:locus} the set
of good primes with dependent $\lambda_i$ has density $0$, which is part (a).

For part (b) let $\fp\in\cP$. No $\lambda_i$ is a root of unity, so $\delta_\fp$ is the only root of
unity among the roots of $P_\fp$ and it is a simple root. Hence
$\dim\ker(g^h-1\,|\,T_\ell\otimes\Ql)=\mathbf 1[\delta_\fp^h=1]$, and \cref{lem:picred} gives
\eqref{eq:rank}. \qed

\begin{corollary}[Exceptional primes]\label{cor:exceptional}
Under the assumptions of \cref{thm:D}, for every $\varepsilon>0$ one has
\[
 \#\{\fp\notin\cP:\ \mathrm N\fp\le X\}
 \ll_{\sigma,K,\varepsilon}\frac{X}{(\log X)^{1+1/21-\varepsilon}},
 \qquad
 \sum_{\fp\notin\cP}\frac{1}{\mathrm N\fp}<\infty .
\]
\end{corollary}

\begin{proof}
Fix $\ell=3$. The compact image $\Gamma$ is an infinite $\ell$-adic Lie group of dimension $N$
between $1$ and $\dim\Orth_7=21$. The conjugation-stable analytic subset $Y\cap\Gamma$ has empty
interior. Indeed any non-empty open set contains a coset of an open subgroup of finite index. The
Zariski closure of such a subgroup contains the identity component of the closure of $\Gamma$, by
irreducibility and the finite coset covering. Hence the closure of the coset contains an entire
component, contradicting \cref{lem:locus} if the coset lies in $Y$. By \cite[\S4.1, example following
Theorem~10]{Ser81} one may take $d=N-1$ in Serre's bound, giving exponent $1/N\ge1/21$ in addition to
the prime-counting factor. This applies outside the finitely many bad primes and those above $\ell$.
The convergence follows by partial summation with $\varepsilon<1/21$.
\end{proof}

\begin{remark}\label{rem:serre}
\Cref{lem:relations} is the special case needed here of the finiteness of Frobenius tori up to conjugacy
in Serre's theory; the usual formulation yields density one after a finite extension of $K$, as in
\cite[Theorem~1]{Ch14}. Because the exceptional locus $Y$ is a subscheme of the full orthogonal group
that meets both components properly, no extension of the base field is needed, and the primes at which
$\delta_\fp=-1$ are covered as well.
\end{remark}

\subsection{Tate classes on powers of the reductions}\label{ssec:tatefinite}
At a prime of $\cP$ the Frobenius eigenvalues admit no relations beyond the obvious ones, and the obvious
ones are accounted for by divisors, by the pairing class and by graphs of Frobenius.

\begin{proof}[Proof of \cref{thm:D}\,\textup{(c)}]
Let $\fp\in\cP$, $h\ge1$ and $\ell\ne p$. We treat two cases simultaneously: the \emph{rational case},
where $\mathcal O$ denotes a finite extension of $\Ql$ containing the roots of $P_\fp$, and the
\emph{integral case}, where $\ell\nmid2p$, $P_\fp$ is separable modulo $\ell$, and $\mathcal O$ denotes
the ring of integers of a finite unramified extension of $\Ql$ over which $P_\fp$ splits. Note that
$P_\fp\in\ZZ[1/p][X]$ and that its seven roots $\delta_\fp,\lambda_i^{\pm1}$ are pairwise distinct,
because $\fp\in\cP$; in the integral case they are distinct modulo the maximal ideal of $\mathcal O$.

\emph{Eigenlines.} For a root $\mu$ of $P_\fp$ put
\begin{equation}\label{eq:eigenproj}
 e_\mu=\prod_{\mu'\ne\mu}\frac{g-\mu'}{\mu-\mu'}\ \in\ \mathcal O[g],\qquad
 L_\mu=e_\mu\bigl(T_\ell\otimes\mathcal O\bigr),
\end{equation}
the denominators being units of $\mathcal O$ in the integral case. Then
$T_\ell\otimes\mathcal O=\bigoplus_\mu L_\mu$, each $L_\mu$ is free of rank one, and
$\langle L_\mu,L_{\mu'}\rangle=0$ unless $\mu\mu'=1$. Since the form is unimodular (non-degenerate in the
rational case), $L_{\delta_\fp}$ is a unimodular line and the form restricts to a perfect pairing
$L_{\lambda_i}\times L_{\lambda_i^{-1}}\to\mathcal O$. Consequently the component of the form tensor
$\gamma_{T_\ell}$ in $L_{\lambda_i}\otimes L_{\lambda_i^{-1}}$,
\begin{equation}\label{eq:clambda}
 c_{\lambda_i}=(e_{\lambda_i}\otimes1)\,\gamma_{T_\ell},
\end{equation}
is a generator of this free module of rank one.

\emph{Algebraicity.} (1) The class $c_{\lambda_i}$ is an $\mathcal O$-linear combination of the classes
$(g^{\,j}\otimes1)\gamma_{T_\ell}$, $0\le j\le6$. The Frobenius endomorphism $\varphi$ of $S_\fp$ acts on
$T_\ell\subset H^2(S_{\overline{\FF}_q},\Zl(1))$ as $q\,g$, so
\[
 (g^{\,j}\otimes1)\,\gamma_{T_\ell}=q^{-j}\,\cl\bigl((\varphi^{\,j}\times\id)^*\,\tfrac12(\Delta_S-\Gamma_\iota)\bigr)
\]
by \cref{lem:beta}; this is the class of a cycle on $S_\fp\times S_\fp$ defined over $\Fq$, with
coefficients in $\ZZ[\frac1{2q}]$. (2) By \cref{lem:picred} and
$\fp\in\cP$, the anti-invariant geometric divisor group has rank
one. Take an integral generator $v$. Its class spans the kernel
of $g-\delta_\fp$ over $\Ql$, and for odd $\ell$ it spans that
kernel integrally by \eqref{eq:NSred}. Thus
$L_{\delta_\fp}=\mathcal O\,\cl(v)$. (3) The classes of \cref{lem:galN} give an $\mathcal O$-basis of
$N_\ell\otimes\mathcal O$ consisting of classes of divisors which are eigenvectors of $g$ with
eigenvalues $\pm1$. (4) The cycle class map is injective on $\NS(S_\fp\otimes\overline{\FF}_q)$ and $g^2$
acts trivially on $(N_\ell\otimes\Ql)\oplus\Ql\cl(v)$, which contains
every geometric divisor class. Hence $\Gal(\overline{\FF}_q/\FF_{q^2})$ acts trivially on
$\NS(S_\fp\otimes\overline{\FF}_q)$, and since the Brauer group of a finite field vanishes, all these
divisor classes are classes of divisors defined over $\FF_{q^2}$. (5) $S_\fp$ has an $\Fq$-rational point,
on a ramification curve.

\emph{Invariant tensors.} Fix a type $\tau$ as in \cref{ssec:blocks}. By the above,
$H_\tau\otimes\mathcal O$ is the direct sum of the free rank one modules generated by the tensors that
have, in each slot, one of the chosen eigenvectors: $1$, $[\pt]$, a divisor class of (3) with eigenvalue
$\pm1$, or a generator of some $L_\mu$. The element $g^h$ multiplies such a tensor by
\[
 \Bigl(\pm\,\delta_\fp^{\,a_0}\prod_{i=1}^3\lambda_i^{\,a_i^+-a_i^-}\Bigr)^{h},
\]
where $a_0$ and $a_i^{\pm}$ are the numbers of slots carrying $L_{\delta_\fp}$ and $L_{\lambda_i^{\pm1}}$.
The module of $g^h$-invariants is the sum of those rank one modules on which this scalar is $1$. If it is
$1$, then $\prod_i\lambda_i^{\,2h(a_i^+-a_i^-)}=1$, hence $a_i^+=a_i^-$ for $i=1,2,3$ by multiplicative
independence. For such a tensor choose bijections between the slots carrying $L_{\lambda_i}$ and those
carrying $L_{\lambda_i^{-1}}$; the exterior product of the classes $c_{\lambda_i}$ on the pairs of slots
so obtained, of copies of $\cl(v)$, of the divisor classes, of $1$ and of $[\pt]$ is a generator of the
rank one module in question. By (1)--(5) it is the class of a cycle $z$ on
$S^n_\fp\otimes\FF_{q^{2h}}$ with coefficients in $\mathcal O$. Its class $x$ is fixed by $g^h$, so
$x=\cl(\tfrac12\varpi_*z)$ for the projection $\varpi$ to $S^n_\fp\otimes\FF_{q^h}$, exactly as in
\cref{lem:descent} (in the integral case $\ell$ is odd).

\emph{Conclusion.} Summing over the types, the map
$\CH^c(S^n_\fp\otimes\FF_{q^h})\otimes\mathcal O\to H^{2c}_{\et}(S^n_\fp\otimes\overline{\FF}_q,\Zl(c))^{g^h=1}
\otimes_{\Zl}\mathcal O$ is surjective in the integral case, and since $\mathcal O$ is faithfully flat
over $\Zl$, so is the map with $\Zl$-coefficients. In the rational case the same argument with the
decomposition of $H^{2c}\otimes\mathcal O$ over the field $\mathcal O$ gives surjectivity with
$\Ql$-coefficients, for every $\ell\ne p$, including $\ell=2$.
\end{proof}

\begin{lemma}[A criterion for independence]\label{lem:indep}
Let $\fp$ be a good prime of degree one, $q=p$, and write
$\Phi_\fp=pX^6+a_1X^5+a_2X^4+a_3X^3+a_2X^2+a_1X+p$.
Assume $a_1,a_2,a_3\in\ZZ$, as in the applications below.
If $\Phi_\fp$ is irreducible over $\QQ$ and
$p\nmid a_1$, then $\lambda_1,\lambda_2,\lambda_3$ are multiplicatively independent, that is,
$\fp\in\cP$.
\end{lemma}

\begin{proof}
Let $w$ be a place above $p$ of the splitting field, with $w(p)=1$. The sum of the roots is $-a_1/p$, of
valuation $-1$, and the roots have valuations in $[-1,1]$; so some root $\vartheta_w$ has valuation $-1$,
its inverse has valuation $1$, and by the Newton polygon of $\Phi_\fp$, whose vertices are
$(0,1),(1,0),(5,0),(6,1)$, the other four roots are units. Suppose $\prod_i\lambda_i^{a_i}$ is a root of
unity and fix $i$. By irreducibility there is an automorphism $\theta$ of the splitting field with
$\theta(\lambda_i)=\vartheta_w$; for $j\ne i$ the root $\theta(\lambda_j)$ is different from
$\vartheta_w^{\pm1}$, because the six roots are distinct, so it is a unit at $w$. Applying $w\circ\theta$
to the relation gives $-a_i=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:D}\,\textup{(d)}]
By \cref{comp:1113} the sextics $\Phi_{11}$ and $\Phi_{13}$ are irreducible with $a_1=20$ and $a_1=-16$,
so $11,13\in\cP$ by \cref{lem:indep}. The node signs are $(+,-,+,-)$ at both primes, so \eqref{eq:rank}
with $h=1$ gives the Picard numbers $11+2+1=14$ over $\FF_{11}$ and $11+2+0=13$ over $\FF_{13}$. For
$\ell\ne p$ the polynomial $P_p$ is separable modulo $\ell$ if and only if $\ell$ does not divide the
discriminant of $(X-\delta_p)\Phi_p\in\ZZ[X]$, whose leading coefficient $p$ is a unit at $\ell$. These
discriminants are
\begin{equation}\label{eq:discs}
 -2^{31}\cdot5^{3}\cdot733^{2}\quad(p=11),\qquad -2^{31}\cdot3^{5}\cdot11^{2}\cdot373^{2}\quad(p=13),
\end{equation}
which gives the excluded sets $\{2,5,11,733\}$ and $\{2,3,11,13,373\}$. No failure of the integral
statement is asserted at the excluded primes.
\end{proof}

\section{Cyclic Frobenius and integral generation on all powers}\label{sec:cyclic}

Here we prove \cref{thm:cyclic}. Separating eigenlines integrally would
lose information when eigenvalues coalesce. We instead evaluate polynomial
tensors at one cyclic matrix in the residue field. A cyclic matrix need
not be diagonalizable.

\subsection{A constant dimension calculation}

Let $k$ be algebraically closed of characteristic different from two, let
$U$ be a quadratic space of dimension $d=2r+1\ge3$ over $k$, and let
$G=\SO(U)$, $\mathfrak a=\Lie G$. Fix a maximal torus $D_0$ of $G$.
A covariant with $b$ tensor slots is a $G$-equivariant polynomial map
$\mathfrak a\to U^{\otimes b}$. Write
\[
 \det(t-X)=t^d+\kappa_2(X)t^{d-2}+\cdots+\kappa_{2r}(X)t,\qquad X\in\mathfrak a.
\]

\begin{lemma}\label{lem:covdim}
If $X_0\in\mathfrak a$ is cyclic, the space of values at $X_0$ of
these covariants has dimension
\[
 \mathcal M_b=\dim(U^{\otimes b})^{D_0}
 =[z_1^0\cdots z_r^0]\left(1+\sum_{i=1}^r(z_i+z_i^{-1})\right)^b .
\]
\end{lemma}

\begin{proof}
We give the details needed in small characteristic, when taking
invariants of a quotient need not be exact.

\emph{Fibres.} Each fibre of $(\kappa_2,\ldots,\kappa_{2r})$ is a reduced
irreducible complete intersection with a dense cyclic orbit.
Order the eigenvalues with multiplicities as
$a_1,\ldots,a_r,0,-a_r,\ldots,-a_1$. In an anti-diagonal basis every
element of the fibre is conjugate to an upper triangular matrix with
this diagonal. Start with an isotropic eigenvector for $a_1$ and pass
to its perpendicular modulo its span. For eigenvalue zero, a nontrivial
Jordan chain endpoint is isotropic by skew-adjointness. If there
is no such chain, a zero pair still to be selected gives a kernel of
dimension at least three, which contains an isotropic vector.
The recursion gives the required flag. An isometry of negative
determinant may be corrected by the central $-1$.

Thus the fibre is the image of an irreducible family over the
isotropic flag variety, with $r^2$ parameters on the flag variety
and $r^2$ strictly upper triangular skew entries. Indeed the latter
are paired by reflection across the anti-diagonal, with the entries
on that diagonal zero, and the triangular stabilizer has dimension
$r^2+r$. This gives the upper bound $\dim\mathfrak a-r$, also a
lower bound since there are $r$ equations. Taking every first
superdiagonal entry nonzero gives a cyclic matrix, as successive
powers on the last basis vector show. At a cyclic point the
centralizer in $\End U$ consists of polynomials in $X$ of degree
less than $d$. Its skew part has basis $X,X^3,\ldots,X^{2r-1}$.
The orbit therefore has dimension at least $\dim G-r$ and is dense.
The differentials of $\kappa_{2i}$ are independent there. Differentiating
the determinant by its adjugate gives, up to sign, the functionals
$\tr(X^{2i-1}\,\cdot)$ plus lower odd powers, and the trace pairing
on $\mathfrak a$ is nondegenerate since $2$ is invertible.
This proves smoothness at cyclic points.
A complete intersection has no embedded components, giving reducedness.

\emph{Covariants on the fibres.}
Put $W=U^{\otimes b}$ and $C=(k[\mathfrak a]\otimes W)^G$.
For any scalars $a_{2i}$, restriction induces an isomorphism
\begin{equation}\label{eq:covfibre}
 C/\sum_{i=1}^r(\kappa_{2i}-a_{2i}) C
 \ \simeq\ (k[\mathfrak a_a]\otimes W)^G ,
 \qquad \mathfrak a_a=\{\kappa_{2i}=a_{2i}\ \text{for all }i\}.
\end{equation}
Here are the filtration hypotheses behind this step.
Use an orthonormal basis and let $H=\SL(U)$ act on
\[
 Z=\{(A,B): A^t=-A,\ B^t=B,\ \det B=1\}
\]
by $(A,B)\mapsto(hAh^t,h^{-t}Bh^{-1})$. Then $AB$ transforms by
conjugation. The second factor is $H/G$, by change of basis
for a symmetric form, correcting a determinant sign by an isometry.
The orbit map is smooth since the stabilizer $G$ is smooth.
Restriction to $B=I$ identifies $H$-covariants on $Z$ with
$G$-covariants on $\mathfrak a$ by the associated bundle description.
Indeed a covariant on this slice extends uniquely by translating,
and regularity can be checked after the smooth surjection from
$H\times\mathfrak a$. This also works after imposing any initial
segment of the equations $\kappa_{2i}(AB)=a_{2i}$.

The coordinate rings of the two factors of $Z$ have good
$H$-filtrations by \cite[Lemmas~7(a), 8(a),(b), Corollary~3]{LopQ},
using the inverse-transpose automorphism on the second factor.
Here a good filtration means a filtration by induced highest-weight
modules. The natural $H$-module is induced, so $k[Z]\otimes W$ also has
a good filtration by \cite[Theorem~8(c)]{LopQ}. The equations
$\kappa_{2i}(AB)-a_{2i}$ form a regular sequence. On the same
smooth cover they pull back to the equations on $\mathfrak a$,
where the full fibre has codimension $r$. Each initial segment
has the expected codimension as well, since its remaining coefficients
vary in affine space and all complete fibres have the same dimension.
The polynomial ring is Cohen--Macaulay, so the successive equations
are non-zero-divisors. Regularity descends by faithful flatness.
At each step multiplication by the next equation is an injection
between two copies of the preceding module. The quotient again has
a good filtration and taking invariants preserves the exact sequence
by \cite[Theorem~8(a),(b)]{LopQ}. This proves \eqref{eq:covfibre}
and also regularity on $C$ for the homogeneous sequence $\kappa_{2i}$.

\emph{Dimension.}
The $\kappa_{2i}$ are algebraically independent by diagonal matrices
in an anti-diagonal basis. The graded module $C$ is free of finite
rank over $k[\kappa_2,\ldots,\kappa_{2r}]$. Indeed the quotient by the positive
generators is finite dimensional by \eqref{eq:covfibre} at zero:
evaluation at a point of the dense orbit injects it into $W$.
Lift a homogeneous basis. Induction on degree gives generation,
and regularity of the homogeneous sequence gives independence by
the Hilbert series identity for successive quotients. Consequently
the dimensions in \eqref{eq:covfibre} are constant. On a fibre with
distinct roots the single orbit is $G/D_0$, so evaluation gives
$W^{D_0}$. On the given fibre evaluation at $X_0$ is injective
by density, and all covariants there lift. This proves the formula.
\end{proof}

\subsection{Generators and the small-characteristic issue}\label{ss:cycgen}

Use the form to regard tensors as multilinear functions of vector
variables $u_1,\ldots,u_b$. Write
\begin{equation}\label{eq:graphpair}
 [i,j]_a=\langle u_i,X^a u_j\rangle,\qquad a\ge0 .
\end{equation}
A volume is a generator of the alternating line, evaluated as a
determinant in a basis. Contractions use the form and its inverse.

\begin{lemma}\label{lem:covgen}
For even $b$, products of the pairings \eqref{eq:graphpair} on
disjoint pairs span the covariants as a module over invariant
polynomials in $X$. For odd $b$, suppose that the characteristic
is zero or at least $r$, still excluding two.
Then at a cyclic $X_0$ the following suffice in addition to the pairings:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a vector spanning $\ker X_0$,
\item one volume in $d$ slots, allowing powers of $X_0$ on its
legs and contractions of pairs of its legs against \eqref{eq:graphpair}.
\end{enumerate}
More precisely each odd-degree term uses just one of these two
operations. In characteristic $3$ this includes $d=7$.
\end{lemma}

\begin{proof}
Apply the mixed quiver invariant theorem \cite[Theorem~1,
Corollary~1 and \S3]{LopQ} over $k$. The vertices have dimensions
$d$ and $1$, both fixed by the vertex involution. There is one
skew loop at $d$ and $b$ ordinary arrows from $1$ to $d$.
Condition (3) there concerns vertices with general or special
linear group, so is vacuous for this choice. Use groups
$\SO(d)$ and $\SO(1)=1$, or in even degree $\Orth(d)$ and
$\Orth(1)$, since the two extra signs act trivially on the
multilinear part. Take multidegree one in each vector.
A closed path visiting the small vertex has rank at most one.
Its only possibly nonconstant characteristic coefficient is a
trace, which splits at visits to the small vertex into pairings
\eqref{eq:graphpair}. Loops avoiding the small vertex contribute
scalar invariant polynomials. This proves the even assertion.

For the special groups the additional generators are block
partial linearizations of the Pfaffian. We detail their form here.
The weight bound in \cite[Theorem~1(2c)]{LopQ} allows at most
one column at each vertex, so any nonempty tableau has one of
each, since the total number of cells is even. The column of
height one is linked to the large column. Splitting every path
at the small vertex strips off scalar pairings. The link leaves
a single vector $X^i u_j$. A path between two cells of the
large column either leaves a power of $X$ or, when it visits the
small vertex, an outer product of two such vectors. By formula
(2) and the definition following it in \cite[\S3]{LopQ}, the
large column alternates these $d$ entries, with a factorial
divided out for each group of identical labels. Paths containing
a vector cannot repeat by multilinearity. Thus if $s$ entries
are vectors, the only possible factorials come from the
$(d-s)/2$ paths without vectors. Here $s$ is odd.
For $s\ge3$ these factorials are units since $(d-s)/2<r$.
We obtain contractions of a volume, with scalar pairings.
For $s=1$ the remaining linear function, after stripping the
pairings, is fixed at $X_0$ by its stabilizer. In particular it is
annihilated by $X_0$, as one sees by differentiating the
orthogonal Cayley curve
$(1+tX_0)(1-tX_0)^{-1}$ at $t=0$.
The divided polynomial in this case is still equivariant: it is
the integral Pfaffian polynomial of \cite[\S3]{LopQ}, or one
can first check the identity in characteristic zero and reduce
its integral polynomial identity for the Cayley curve.
Since $X_0$ is cyclic and skew in odd dimension, its kernel is a
line. This argument avoids dividing by $3!$ in rank seven.
Finally a multilinear monomial in the generators has an odd
number of odd factors when $b$ is odd. Pair them off except
for one. Every such pair is covered by the even assertion.
\end{proof}

\subsection{A sharp index for the elementary tensors}

Let $L$ be a unimodular quadratic lattice of rank $d=2r+1\ge3$
over $\Zl$ for odd $\ell$. Suppose an isometry $g$ has eigenvalues
$\delta=\det g$ and $r$ multiplicatively independent reciprocal
pairs (one member of each pair is chosen for independence).
Assume $g+\delta$ is invertible on $L$ and $\bar g$ is cyclic.
For a primitive vector $v$ on the $\delta$-line write
\[
 f(t)=\det(t-g)/(t-\delta),\quad
 e=v_\ell(f(\delta)),\quad
 X=(g-\delta)(g+\delta)^{-1}.
\]
Write $\mathcal D_b$ for the integral tensors in $L^{\otimes b}$ fixed by
$g^{2h}$ for any $h\ge1$. These lattices are independent of $h$.
Let $B_b$ be the span of products on disjoint slots of $v$ and the
pair tensors of $g^j$ for $j\ge0$, using the inverse form. Let
$\Omega_L$ be a volume tensor.

\begin{proposition}\label{prop:cycindex}
In this setting
\begin{equation}\label{eq:cycindex}
 B_{2a}=\mathcal D_{2a},\qquad
 \ell^e \mathcal D_b\subset B_b,\qquad
 B_d\cap\Zl\Omega_L=\ell^e\Zl\Omega_L .
\end{equation}
Moreover $v_\ell(\langle v,v\rangle)=e$. If $\ell\ge r$, all $\mathcal D_b$
are generated by these products and terms using one $\Omega_L$,
with arbitrary powers of $g$ applied to its legs and contractions
against pair tensors.
\end{proposition}

\begin{proof}
Over a splitting field in characteristic zero the fixed pure
tensors have equal multiplicities in each reciprocal pair, by
multiplicative independence. Each has $g$-eigenvalue $\delta^b$.
Thus $\mathcal D_b$ is saturated of rank $\mathcal M_b$ and independent of $h$.
The matrix $X$ is skew-adjoint and belongs to $\Zl[g]$ by
Cayley--Hamilton. Its reduction is cyclic because the inverse
Cayley transform recovers $\bar g$ polynomially. The nonzero
reduction of $v$ spans $\ker\bar X$.

For even $b$, the reductions of $B_b$ span at least $\mathcal M_b$
dimensions over $\Flbar$ by \cref{lem:covdim,lem:covgen}. Since
$B_b\subset \mathcal D_b$ and $\mathcal D_b$ is saturated, Nakayama's lemma gives
equality. With $\ell\ge r$ the same argument proves the odd
assertion after adjoining the volume terms, which also belong to
$\mathcal D_b$ since $g^{2h}$ has determinant one.

Now $f(g)$ is nonzero modulo $\ell$ by cyclicity, and over $\Ql$
it is the rank-one operator
\[
 x\longmapsto\frac{f(\delta)}{\langle v,v\rangle}
                  \langle v,x\rangle v .
\]
Primitivity and unimodularity give the asserted valuation.
For odd $b$ append $v$ to any element of $\mathcal D_b$. The result lies
in $B_{b+1}$ by even generation. Contracting back with $v$ gives
$\langle v,v\rangle$ times the original element and stays in
$B_b$, because $g^jv=\delta^jv$. This proves the upper bound
without a factorial or a restriction on $r$.

For sharpness suppose $e>0$, put $s=\langle v,v\rangle$, and
choose $\psi\in L^\vee$ with $\psi(v)=1$. Contract the first slot
with $\psi$ and project the others to $L/\Zl v$. A surviving
product from $B_d$ has exactly one singleton, in the first slot.
Apply the covector $\langle v,\cdot\rangle-s\psi$ to one of the
remaining slots. Its value on the paired tensor is divisible by
$s$ after projection, because contraction against $v$ alone
outputs a multiple of $v$. On $\Omega_L$ the first operation
produces a primitive volume of the quotient, and the covector
on that quotient is primitive since it reduces to
$\langle v,\cdot\rangle$. Its contraction is therefore primitive.
This proves the last equality of \eqref{eq:cycindex}.
\end{proof}

\begin{remark}\label{extra:aux2}
When $\ell<r$, even generation and the index still hold. In odd
degrees one can always use the divided Pfaffian covariants in
the proof of \cref{lem:covgen}, each with at most $d$ free vector
entries after stripping pairings. Indeed their integral formulas
lift to the lattice after an unramified extension giving an
orthonormal basis. Equivariance and the equality $Xg=gX$ show
that their evaluations are fixed by $g^2$. Taking the span in
degrees at most $d$ therefore gives a finite generation test,
without claiming reduction to one volume in these characteristics.
\end{remark}

\subsection{Back to cycles}
We apply the lattice calculation with the normalised Frobenius on
the rank-seven summand and keep track of the field of definition.

\begin{proof}[Proof of \cref{thm:cyclic}\,\textup{(a)}]
Here $L=T_\ell$, $r=3$, $f=\Phi/q$ and $\ell\ge r$.
As in the proof of \cref{thm:D}\,\textup{(c)}, a primitive $v$ is
the class of a divisor over $\FF_{q^2}$ and all pair tensors of
$g^j$ are algebraic over $\Fq$, without any separability assumption
modulo $\ell$. Operations on legs and contractions are algebraic:
use Frobenius correspondences, the anti-invariant projector,
the diagonal, products and pushforward. In particular
\cref{prop:cycindex} gives $u_h\le e$, with equality for the index
computed using only the elementary tensors $B_7$.

Over $\FF_{q^{2h}}$ the $N_\ell$ slots and the two exterior
cohomological degrees of $S$ have algebraic bases. Decomposing by
slots, the remaining factor is $\mathcal D_b$. Its elementary generators
and the terms using one volume prove that multiplication by
$\ell^{u_h}$ suffices on every power. Restricting an invariant
over $\FF_{q^h}$ to the quadratic extension and averaging back
therefore gives $E_h\le u_h$.

If $\delta^h=1$, the volume is already invariant over
$\FF_{q^h}$, and restriction detects the reverse bound.
If $\delta^h=-1$ and $m>0$, the $-1$ eigensummand of $g^h$
on $N_\ell$ is nonzero and unimodular, since its projector is
integral and self-adjoint. Choose a primitive class $z$ and a
dual class pairing to $1$ there. Then $\Omega\otimes z$ is
invariant and contracting with the dual over $\FF_{q^{2h}}$
recovers $\Omega$. This proves the reverse bound on the eighth
power. If $\delta^h=-1$ and $m=0$, the odd $\mathcal D_b$ contribute
nothing since $g^h$ acts as $-1$ there and trivially on the
remaining slots. Even generation and averaging suffice.
\end{proof}

\begin{proof}[Proof of \cref{thm:cyclic}\,\textup{(b)}]
The multiplicity of $\delta$ in $\bar P$ is three.
Hensel factorization separates a rank-three summand $L_3$ from
a rank-four complement $L_4$ over $\Zl$. The factors are stable
under inversion, so the splitting is orthogonal, the forms are
unimodular and the projectors are polynomials in $g$. Write
$\Omega_i$ for volumes of the summands. The form
$A(x,y)=\langle x,Xy\rangle$ on $L_4$ is alternating and perfect
since $g\pm1$ are invertible there. Both the tensor of this
form and its inverse are algebraic pair tensors, using the
projector and polynomials in $g$. The alternating four-form
\[
 A_{12}A_{34}-A_{13}A_{24}+A_{14}A_{23}
\]
is a primitive volume, as evaluation on a symplectic basis
shows. Its pairing with the tensor of two copies of the inverse
of $A$ is $\pm8$, a unit even at $3$. Thus a volume and a dual
tensor evaluating to $1$ on $L_4$ are algebraic.
The signed sum over $(3,4)$-shuffles of
$\Omega_3\otimes\Omega_4$ is a volume of $L$.
Conversely projecting its first three slots to $L_3$ and the
rest to $L_4$, then contracting with the dual tensor, recovers
$\Omega_3$. No division by $4!$ occurs. The index over
$\FF_{q^{2h}}$ is therefore the index for $\Omega_3$.
Its $g$-eigenvalue is $\delta$, so the preceding argument gives
the stated detection degrees whenever a test is needed.
\end{proof}

\subsection{Testing cyclicity from the trace cubic}

Let $\Phi=qX^6+aX^5+bX^4+cX^3+bX^2+aX+q$ and put
\[
 R(Y)=qY^3+aY^2+(b-3q)Y+c-2a .
\]
Then $R(2)=\Phi(1)$ and $R(-2)=-\Phi(-1)$.

\begin{lemma}\label{lem:cyccrit}
Assume $\ell\nmid2q$, $\ell\nmid\Phi(-\delta)$ and $e\le1$.
For each multiple root $y\ne2\delta$ of $\bar R$, suppose that
$v_\ell(R(\widetilde y))=1$ for one (hence every) lift $\widetilde y\in\Zl$.
Then $\bar g$ is cyclic. For such roots the valuation test is
automatic when $v_\ell(\disc R)=1$.
\end{lemma}

\begin{proof}
A multiple root of a cubic over a finite field is rational.
Taylor expansion at a multiple root shows independence of the
lift modulo $\ell^2$. If the constant term after translation
were divisible by $\ell^2$, the linear coefficient being
divisible by $\ell$ would force $\ell^2\mid\disc R$ by the
cubic discriminant formula.

It suffices to bound every residual eigenspace by one dimension.
For $\delta$ the saturated perpendicular to the primitive
$\delta$-line has characteristic polynomial $\Phi/q$.
On this perpendicular $g-\delta$ has determinant of valuation
$e\le1$, so its residual kernel has dimension at most one.
On the whole lattice it has dimension at most two. It is odd
since the Cayley transform is skew in odd dimension, so is one.
The other sign does not occur.

Over a finite unramified extension separating the remaining
residual roots, group the eigenvalues into Hensel summands.
For $\alpha\ne\pm1$ a repeated residual eigenvalue, write
$y=\alpha+\alpha^{-1}$. The two summands reducing to
$\alpha$ and $\alpha^{-1}$ are disjoint. The operator
$g+g^{-1}-\widetilde y$ on the first of these has determinant
of valuation $v_\ell(R(\widetilde y))$. Indeed, each reciprocal
pair above $y$ contributes exactly once, and all other factors
of $R(\widetilde y)/q$ are units. Thus its residual kernel has
dimension one and contains the $\alpha$-eigenspace, as required.
\end{proof}

\begin{table}[ht]
\centering\small
\caption{The eight independent reductions of $\sigma_0$. Only odd
prime factors different from $p$ are shown. The last column is
the set of possible exceptions to integral surjectivity.}\label{tab:cyc}
\begin{tabular}{rllc}
\toprule
$p$&$\disc R$&$\Phi(\delta)$&possible $\ell$\\
\midrule
7  &$5\cdot269$          &$1$&$\varnothing$\\
11 &$733$                &$5$&$5$\\
13 &$3\cdot11\cdot373$   &$3$&$3$\\
37 &$281\cdot10949$      &$5$&$5$\\
47 &$1987$               &$1$&$\varnothing$\\
59 &$7\cdot584603$       &$3\cdot11$&$3,11$\\
71 &$3^4\cdot11\cdot13\cdot79$ &$11$&$11$\\
79 &$11\cdot1049$        &$1$&$\varnothing$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of \cref{thm:cyclic}\,\textup{(c)}]
The trace data in \cref{tab:S0,tab:S0traces} and
\eqref{eq:newton} give \cref{tab:cyc} by substitution.
In all eight rows $\Phi(-\delta)$ is a power of two.
Independence follows by \cref{lem:indep}. The only repeated
prime in the discriminant column is $3$ at $p=71$.
There $R$ reduces to $-Y^3$ and $R(0)=24$, of valuation one.
Thus \cref{lem:cyccrit} applies everywhere in these rows.
At $(p,\ell)=(11,5),(13,3)$ respectively the cubics reduce to
$(Y-2)(Y^2+2Y-1)$ and $Y^2(Y-1)$, so $2\delta$ is simple.
The two reductions are fixed throughout $\cC$. This proves (c).
The other three rows with possible exceptions likewise
have simple root $2\delta$ at every listed exception.
\end{proof}

\begin{remark}[What remains at the two small primes]\label{extra:aux3}
At $(11,5)$ or $(13,3)$, the elementary products miss the primitive
volume with exact index $\ell$. In the rank-three summand the
primitive volume is likewise missed, by the same argument or
by the shuffle construction. This proves a limitation of these
products. A cycle outside their span could still give the
primitive volume. The integral Tate question there is equivalent
to the indicated middle-dimensional test. In particular this
does not give a counterexample to integral surjectivity or a
reverse specialization to characteristic zero.
\end{remark}

\subsection{Products with an auxiliary variety}
The argument also allows additional even cohomology when its
Galois module is a summand of a permutation lattice.

\begin{corollary}\label{cor:cycmix}
Let $Y/\Fq$ be smooth projective with torsion-free $\Zl$-cohomology
concentrated in even degrees. Assume each $H^{2i}(Y,\Zl(i))$ is a
Frobenius-equivariant direct summand of a finite permutation
lattice, and its invariant classes over every finite extension
are algebraic over that extension with $\Zl$-coefficients.
Under the assumptions of \cref{thm:cyclic}, $\ell^e$ kills
the integral cycle cokernel of $S^n\times Y^a$ in every
codimension over every finite extension, for all $n,a\ge0$.
In particular the conclusion is surjectivity when $e=0$.
\end{corollary}

\begin{proof}
Over $\FF_{q^h}$ replace each even factor of $Y$ in the
K\"unneth decomposition by a permutation lattice containing it
as a split summand. Include an invariant tensor and write it by
orbits of tuples of basis elements. For an orbit of length $s$
the coefficient of a representative is a class on $S^n$ fixed
over $\FF_{q^{hs}}$. After multiplication by $\ell^e$ it has
a cycle there by \cref{thm:cyclic}. Each projected basis element
of the representative is also algebraic there by hypothesis.
Form the exterior product and push it down to $\FF_{q^h}$.
This gives the projected orbit sum exactly, even when $\ell\mid s$.
Summing over orbits proves the result.
\end{proof}

For example take $Y$ to be the restriction of scalars of
$\PP^1$ from any finite extension of $\Fq$. Over the algebraic
closure the coordinate point classes give a permutation basis
of monomials. A monomial is represented over its stabilizer
field by putting the same rational point on its selected factors,
and pushforward realizes each orbit sum. Thus the three rows of
\cref{tab:cyc} with no exceptions allow auxiliary extensions
of arbitrary degree. Compare the permutation method in \cite{Pind}.

\section{Brauer groups and an Artin--Tate identity}\label{sec:brauer}

This section proves \cref{thm:E}. Throughout, $q$ is a power of an odd prime, $\sigma\in\cU(\Fq)$,
$S=S_\sigma$, and $g$ is the geometric Frobenius on
$H_\ell=N_\ell\oplus T_\ell$ for a fixed $\ell\nmid2q$. The identity expresses
one value of the Frobenius polynomial as the order of a Brauer group; it restricts the possible Frobenius
polynomials and explains the abundance of small primes outside the set $\cP$ of \cref{thm:D}.

\subsection{The quadratic twist}\label{ssec:twist}
The identity involves the surface on which Frobenius has determinant $-1$ on the anti-invariant part; if
necessary this is achieved by a twist.

\begin{lemma}[Twist]\label{lem:twist}
Let $\varepsilon\in\Fq^\times$ be a non-square and let $S^{\mathrm{tw}}$ be the K3 surface obtained by
the construction of \cref{lem:K3} from the double cover $\varepsilon w^2=f_\sigma$. Then
$S^{\mathrm{tw}}\otimes\FF_{q^2}\cong S\otimes\FF_{q^2}$ compatibly with the covering involutions, and
under the resulting identification of the lattices $H_\ell$ the geometric Frobenius of $S^{\mathrm{tw}}$
is $g\,\iota^*$: it equals $g$ on $N_\ell$ and $-g$ on $T_\ell$. Consequently the node signs and $m$ are
the same for $S$ and $S^{\mathrm{tw}}$, and
\begin{equation}\label{eq:twistpoly}
 \delta^{\mathrm{tw}}=-\delta,\qquad \Phi^{\mathrm{tw}}(X)=\Phi(-X).
\end{equation}
\end{lemma}

\begin{proof}
The isomorphism is $w\mapsto\sqrt\varepsilon\,w$. The Frobenius automorphism of $\FF_{q^2}/\Fq$ maps
$\sqrt\varepsilon$ to $-\sqrt\varepsilon$, so the two $\Fq$-structures differ by the cocycle with value
$\iota$, which gives the first assertion; $\iota^*$ is $+1$ on $N_\ell$ and $-1$ on $T_\ell$. Then
$\det(X+g\,|\,T_\ell)=-P(-X)$, whose root $-\delta$ is the determinant of $-g$, and
$\Phi^{\mathrm{tw}}(X)=q\,(-P(-X))/(X+\delta)=\Phi(-X)$.
\end{proof}

\subsection{The Artin--Tate formula for K3 surfaces}\label{ssec:artintate}
For a K3 surface $X$ over $\Fq$ let $\epsilon_1,\dots,\epsilon_{22}$ be the eigenvalues of the geometric
Frobenius on $H^2_{\et}(X_{\overline{\FF}_q},\Ql(1))$. The Tate conjecture holds for $X$
\cite{MP15}, so $\NS(X)=\Pic(X)$ has rank $\rho(X)=\#\{j:\epsilon_j=1\}$, and the Brauer group $\Br(X)$ is
finite. The Artin--Tate formula \cite[Conjecture~C]{Tat66}, which is a theorem of Milne
\cite{Mil75} when the Tate conjecture holds and $q$ is odd, reads in this case
\begin{equation}\label{eq:artintate}
 \lvert\Br(X)\rvert\cdot\lvert\disc\NS(X)\rvert=q\prod_{\epsilon_j\ne1}(1-\epsilon_j),
\end{equation}
because for a K3 surface the exponent $\chi(\cO_X)-1+\dim\Pic^0_X$ of $q$ in the formula is $1$, the group
$\NS(X)$ is torsion free, and the sign $(-1)^{\rho(X)-1}$ is the sign of the discriminant by the Hodge
index theorem. Moreover the order of $\Br(X)$ is a perfect square \cite{LLR05,LLR18}.

\subsection{Proof of Theorem~\ref{thm:E}}\label{ssec:proofE}
By \cref{prop:orientation}, $\delta=\det(g\,|\,T_\ell)=\eta(BD)$. Let $X=S^\flat$ be $S$ if $\delta=-1$
and $S^{\mathrm{tw}}$ if $\delta=+1$, with Frobenius $g^\flat$ and sextic $\Phi^\flat$. By
\cref{lem:twist}, $g^\flat$ has determinant $-1$ on $T_\ell$ and $\Phi^\flat(1)=\Phi(-\delta)$ in both
cases. The eigenvalues of $g^\flat$ on $H_\ell$ are: $1$ with multiplicity $15-m$ and $-1$ with
multiplicity $m$ on $N_\ell$ (\cref{lem:galN}); the eigenvalue $-1$ and the six roots of $\Phi^\flat$ on
$T_\ell$.

\emph{Case $\Phi(-\delta)\ne0$.} Then $1$ is not an eigenvalue of $g^\flat$ on $T_\ell$ and
$\rho(X)=15-m$. We claim that
\begin{equation}\label{eq:NSflat}
 \NS(X)=N^{g^\flat},\qquad\lvert\disc N^{g^\flat}\rvert=2^7 ,
\end{equation}
where $N$ is the lattice \eqref{eq:Nint} for $X\otimes\overline{\FF}_q$. Indeed, $\NS(X)$ is the group of
Frobenius-invariant classes in $\NS(X\otimes\overline{\FF}_q)$ because the Brauer group of $\Fq$ is
trivial. If $x$ is such a class, then $x-\iota^*x$ is anti-invariant and fixed by Frobenius, so its class
in $T_\ell$ is fixed by $g^\flat$ and vanishes; hence $x=\iota^*x\in N$. For the discriminant, write an
element of $N$ as $x=\pi^*y+\sum_kn_k[R_k]$ with $y\in\Pic(Y_{\overline{\FF}_q})$; the ramification curves
are defined over $\Fq$, so $x$ is invariant if and only if $y$ is. The invariant part of
$\Pic(Y_{\overline{\FF}_q})$ has the basis $h_1$, $h_2$, the classes $e_P$ of the rational nodes, the
classes $e_{P_i^+},e_{P_i^-}$ for the $4-m$ pairs with sign $+$ and the classes $e_{P_i^+}+e_{P_i^-}$, of
square $-2$, for the $m$ pairs with sign $-$; its Gram determinant has absolute value $2^m$ and its rank
is $15-m$. Pulling back doubles the form, so the pullback has discriminant of absolute value
$2^{15-m}\cdot2^m=2^{15}$. As in the proof of \cref{lem:NT}\,(d), adjoining the classes $[R_k]$ gives an
overlattice of index $2^4$, because the classes $[\wt A_1],\dots,[\wt A_4]$ are invariant and independent
modulo $2$. Hence $\lvert\disc N^{g^\flat}\rvert=2^{15-8}=2^7$. (These values are confirmed for all sixteen
sign patterns by \file{lattice_checks.py}.)

Now \eqref{eq:artintate} for $X$ reads
\begin{equation}\label{eq:ATproof}
 \lvert\Br(X)\rvert\cdot2^7=q\cdot\underbrace{2^m}_{N_\ell}\cdot\underbrace{2}_{\text{eigenvalue }-1\text{ on }T_\ell}
 \cdot\underbrace{\Phi^\flat(1)/q}_{\text{roots of }\Phi^\flat}=2^{m+1}\,\Phi(-\delta),
\end{equation}
using $\prod(1-\epsilon)=\Phi^\flat(1)/q$ over the roots $\epsilon$ of $\Phi^\flat$. Therefore
$\Phi(-\delta)=2^{6-m}\lvert\Br(X)\rvert$, and $\lvert\Br(X)\rvert=j^2$ is a square.

\emph{Case $\Phi(-\delta)=0$.} Then \eqref{eq:AT} holds with $j=0$, the eigenvalue $1$ occurs on
$T_\ell$, and $\rho(X)>15-m$ by the Tate conjecture. Conversely $\rho(X)=15-m$ in the first case.

Finally $\Phi(-\delta)\le64\,q$ by \eqref{eq:Phisigma}, so $j^2\le2^mq$. \qed

\begin{remark}[Self-intersection of the extra class]\label{rem:norms}
Suppose that $\delta$ is simple and is the only root of unity among the roots of $P_\sigma$. Then the anti-invariant
part of $\NS(S\otimes\overline{\FF}_q)$ is generated by one class $v$ (as in \cref{lem:picred}), and
\begin{equation}\label{eq:norm}
 \langle v,v\rangle\equiv-2\,\Phi_\sigma(1)\,\Phi_\sigma(-1)\pmod{\QQ^{\times2}} .
\end{equation}
Indeed, for every odd $\ell\nmid q$ the space $T_\ell\otimes\Ql$ is the orthogonal sum of $\Ql\cl(v)$ and
a six-dimensional space whose Gram determinant is $\Phi_\sigma(1)\Phi_\sigma(-1)$ modulo squares by
\cref{lem:eigenline,lem:disc}, while the determinant of $T_\ell$ is $-2$ modulo squares
(\cref{rem:latticeT}); a rational number which is a square in $\Ql$ for almost all $\ell$ is a square. For
$\sigma_0$ this gives $\langle v,v\rangle\equiv-5$ at $p=11$ and $\equiv-3$ at $p=13$, which is the
incompatibility used in the proof of \cref{thm:A}\,(b). The Artin--Tate formula for the form of $S$ on
which the class $v$ is rational is consistent with \eqref{eq:norm} and \eqref{eq:AT}.
\end{remark}

\subsection{Why small primes are often exceptional}\label{ssec:exceptional}
\Cref{thm:D}\,(a) is an asymptotic statement, and the convergence is slow. By \cref{thm:E} the value
$\Phi_\fp(-\delta_\fp)$, an integer between $0$ and $64q$, is confined to the
$1+\lfloor\sqrt{2^mq}\rfloor$ numbers $2^{6-m}j^2$; among them, $j=0$ means that $-\delta_\fp$ is a root
of $\Phi_\fp$, so that $\fp\notin\cP$. For small $q$ and small $m$ the admissible non-zero values are large
compared with typical values of $\Phi_\fp(-\delta_\fp)$, and $j=0$ is frequent.

\begin{computation}\label{comp:scans}
For all $1140$ fibres over $\FF_7$, and for $150$ and $60$ fibres over $\FF_{11}$ and $\FF_{13}$ chosen
with a fixed pseudo-random seed, the sextic $\Phi_\sigma$ was computed from four traces
(\file{k3_scan.py}). In all $1350$ cases $\Phi_\sigma(-\delta)/2^{6-m}$ is the square of an integer $j$,
with $j\le2$ over $\FF_7$ and $j\le4$ over $\FF_{11}$ and $\FF_{13}$. The number of fibres with $j=0$ is
$468$, $68$ and $25$ respectively, and the number of fibres whose sextic has a cyclotomic factor (so that
the geometric Picard number exceeds $16$) is $724$, $92$ and $38$.
\end{computation}

Thus about three fifths of the fibres examined over these three fields have geometric Picard number at
least $18$.
The same phenomenon is visible for a fixed fibre over $\QQ$ in \cref{tab:S0}: eleven of the nineteen good
primes $p\le79$ of $\sigma_0$ lie outside $\cP$. This does not contradict \cref{thm:D}; it shows that the
density-one set of that theorem has a complement which is far from negligible in any feasible range.

\begin{question}\label{q:exceptional}
For a fibre over $\QQ$ with Picard number fifteen, what is the order of growth of the number of good
primes $p\le x$ outside $\cP$? The count of admissible values in \cref{thm:E} suggests a comparison with
$\sqrt x/\log x$, as in the Lang--Trotter heuristics, a scale much smaller than the upper
bound of \cref{cor:exceptional}.
\end{question}

\section{The fibre \texorpdfstring{$\sigma_0=(0,3,1,3;1)$}{sigma0}: explicit data}\label{sec:S0}

This section collects what the theorems say for the rational fibre $\sigma_0=(0,3,1,3;1)$, the centre of
the congruence family $\cC$, together with the Frobenius data at all good primes up to $79$. It serves as
a worked example and as a test of every general statement above.

\subsection{Fields and Picard numbers}\label{ssec:S0fields}
The following proposition lists the fields attached to $\sigma_0$ and the fields over which
\cref{thm:B}, respectively \cref{thm:C}, applies.

\begin{proposition}\label{prop:S0}
Let $S_0=S_{\sigma_0}$. With the values \eqref{eq:sigma0}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the good primes are the primes $p\ge7$; the node field is $\Qnu=\QQ(\sqrt3,\sqrt{-15})$ and the
orientation field is $\QQ(\sqrt{BD})=\QQ(\sqrt{-6})$;
\item $\rho(S_{0,\Qbar})=15$, and the Picard number of $S_0$ over $\QQ$ is $12$;
\item for a number field $K$, one has $BD\in(\Knu)^{\times2}$ if and only if one of $-6$, $-2$, $10$,
$30$ is a square in $K$; hence \cref{thm:B} applies to $S_0$ over every number field in which none of
these four numbers is a square, in particular over $\QQ$, and \cref{thm:C} applies over the others;
\item for $p\in\cP$ and odd $h$,
\begin{equation}\label{eq:S0rank}
 \rho\bigl(S_{0,p}\otimes\FF_{p^h}\bigr)=12+\mathbf 1\bigl[\bigl(\tfrac{3}{p}\bigr)=1\bigr]
 +2\cdot\mathbf 1\bigl[\bigl(\tfrac{-15}{p}\bigr)=1\bigr]+\mathbf 1\bigl[\bigl(\tfrac{-6}{p}\bigr)=1\bigr],
\end{equation}
which takes the values $12,13,14,15,16$ on sets of primes of densities
$\tfrac18,\tfrac14,\tfrac14,\tfrac14,\tfrac18$; for even $h$ the Picard number is $16$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The primes dividing $(b_1-b_2)(c_1-c_2)BLD=2^8\cdot3^5\cdot5^2$ are $2,3,5$. The square classes of
$(d_1,\dots,d_4)=(12,-15,9,-15)$ are $3,-15,1,-15$, and $BD=-6\cdot120^2$; use \cref{prop:orientation}.
(b) The first statement is \cref{thm:A}\,(b). Over $\QQ$ the Picard number is the rank of the Galois
invariants of $N$, namely $11$ plus the number of $d_i$ that are rational squares, which is one.
(c) By \eqref{eq:kummercrit} the condition is that $-6\,\theta$ be a square in $K$ for some
$\theta\in\{1,3,-15,-45\}$, and $-18$, $90$, $270$ have the square classes of $-2$, $10$, $30$.
(d) This is \eqref{eq:rank} with $\chi_{d_3}=1$ and $\chi_{d_2}=\chi_{d_4}=\chi_{-15}$; the three
characters $\chi_3,\chi_{-15},\chi_{-6}$ are independent, each value triple occurs with density
$\tfrac18$ among all primes, and $\cP$ has density one by \cref{thm:D}\,(a).
\end{proof}

The value of \eqref{eq:S0rank} depends only on $p$ modulo $120$; the residue classes are
\[
\begin{array}{c|l}
 \text{Picard number}&p\bmod120\\ \hline
 12&41,\ 43,\ 67,\ 89\\
 13&7,\ 13,\ 29,\ 37,\ 71,\ 101,\ 103,\ 119\\
 14&11,\ 17,\ 19,\ 59,\ 73,\ 91,\ 97,\ 113\\
 15&23,\ 31,\ 47,\ 53,\ 61,\ 77,\ 79,\ 109\\
 16&1,\ 49,\ 83,\ 107
\end{array}
\]
For primes outside $\cP$ the right side of \eqref{eq:S0rank} gives
a lower bound, since the indicated eigenspaces still occur. Compare the column $\rho(\Fp)$ of
\cref{tab:S0}.

\begin{remark}[The orientation field from the data alone]\label{rem:S0orientation}
The orientation character of $S_0$ is a quadratic character of $G_\QQ$ unramified outside $\{2,3,5\}$,
hence one of the sixteen characters $\chi_d$ with $d$ dividing $30$ up to sign. The signs $\delta_p$
obtained from four traces at $p=7,11,13,17,19,23$ (\cref{tab:S0}) agree with $\chi_d(p)$ for $d=-6$ only.
This determines $\QQ(\sqrt{-6})$ without \cref{prop:orientation}.
\end{remark}

\subsection{Frobenius data}\label{ssec:S0data}
\Cref{tab:S0traces} lists the character sums $s_j$ of \cref{lem:trace}; for $p\le31$ four sums were
computed and for $37\le p\le79$ three. \Cref{tab:S0} lists the resulting polynomials. The sign
$\delta_p=\bigl(\tfrac{-6}{p}\bigr)$ is known by \cref{prop:orientation}; for $p\le31$ it was also computed
from $s_1,\dots,s_4$ by \eqref{eq:deltafromc}, with the same result, and the polynomial determined by
$s_1,s_2,s_3$ and $\delta_p$ predicts the measured $s_4$ in all eight cases.

\begin{table}[ht]
\centering\small
\caption{The fibre $\sigma_0$ at the good primes $p\le79$. Here
$\Phi_p=pX^6+a_1X^5+a_2X^4+a_3X^3+a_2X^2+a_1X+p$; the signs are $\chi_{d_i}(\Frob_p)$, $i=1,\dots,4$, and $m$
is the number of signs $-$; $j_p$ is the integer of \cref{thm:E}, $\Phi_p(-\delta_p)=2^{6-m}j_p^2$; the
torsion part is the product of the cyclotomic factors of $\Phi_p$; $\rho(\Fp)$ and
$\rho(\overline{\FF}_p)$ are the Picard numbers of the reduction given by \cref{lem:picred}; the last
column says whether $p\in\cP$ (certified by \cref{lem:indep} when the answer is yes).}\label{tab:S0}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rcccl rrc l ccc}
\toprule
$p$&$\delta_p$&signs&$m$&$(a_1,a_2,a_3)$&$\Phi_p(1)$&$\Phi_p(-1)$&$j_p$&torsion part&$\rho(\Fp)$&$\rho(\overline{\FF}_p)$&$\cP$\\
\midrule
7&$+1$&$--+-$&3&$(8,9,8)$&56&8&1&--&13&16&yes\\
11&$+1$&$+-+-$&2&$(20,33,32)$&160&16&1&--&14&16&yes\\
13&$-1$&$+-+-$&2&$(-16,15,-8)$&16&96&1&--&13&16&yes\\
17&$-1$&$-+++$&1&$(-28,31,-40)$&0&192&0&$(X-1)^2$&16&18&no\\
19&$-1$&$-+++$&1&$(-10,-19,20)$&0&0&0&$(X-1)^2(X+1)^2$&16&20&no\\
23&$-1$&$++++$&0&$(-22,25,-52)$&0&192&0&$(X-1)^2$&17&18&no\\
29&$+1$&$--+-$&3&$(64,115,128)$&544&32&2&$(X^2+1)$&13&18&no\\
31&$+1$&$-+++$&1&$(2,1,60)$&128&0&0&$(X+1)^2$&15&18&no\\
37&$-1$&$+-+-$&2&$(-28,7,-16)$&16&160&1&--&13&16&yes\\
41&$-1$&$--+-$&3&$(-10,-5,-20)$&32&112&2&$(X^2+1)$&12&18&no\\
43&$-1$&$--+-$&3&$(-82,69,-60)$&0&448&0&$(X-1)^2$&14&18&no\\
47&$-1$&$++++$&0&$(6,49,52)$&256&128&2&--&15&16&yes\\
53&$+1$&$-+++$&1&$(52,19,40)$&288&0&0&$(X+1)^2$&15&18&no\\
59&$+1$&$+-+-$&2&$(84,89,64)$&528&64&2&--&14&16&yes\\
61&$-1$&$++++$&0&$(10,3,108)$&256&0&2&$(X+1)^2$&15&18&no\\
67&$-1$&$--+-$&3&$(-74,45,-76)$&0&448&0&$(X-1)^2$&14&18&no\\
71&$-1$&$+-+-$&2&$(-42,33,-60)$&64&352&2&--&13&16&yes\\
73&$+1$&$+-+-$&2&$(218,215,140)$&1152&0&0&$(X+1)^4$&14&20&no\\
79&$+1$&$-+++$&1&$(42,17,-20)$&256&128&2&--&15&16&yes\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering\small
\caption{The sums $s_j=-2+\sum_{x,y\in\FF_{p^j}}\eta(f_{\sigma_0}(x,y))$ for the fibre $\sigma_0$.}\label{tab:S0traces}
\begin{tabular}{rrrrr}
\toprule
$p$&$s_1$&$s_2$&$s_3$&$s_4$\\
\midrule
7&-1&-13&167&-1497\\
11&-9&-205&3495&-8553\\
13&3&35&-3405&-74825\\
17&11&19&7451&286471\\
19&-9&1183&-16689&777847\\
23&-1&-137&43055&1266151\\
29&-35&-1733&79621&1427255\\
31&29&903&-143011&1267079\\
37&-9&1635&15255&--\\
41&-31&2191&39089&--\\
43&39&2639&74799&--\\
47&-53&-2361&-407189&--\\
53&1&3499&-171719&--\\
59&-25&35&267575&--\\
61&-71&3455&-1428095&--\\
67&7&3935&458623&--\\
71&-29&2119&328339&--\\
73&-145&21463&-1944865&--\\
79&37&5319&962629&--\\
\bottomrule
\end{tabular}
\end{table}

The tables illustrate the theorems as follows.
\begin{itemize}
\item \emph{\Cref{thm:A}.} At $p=11$ and $p=13$ the sextics are irreducible, the node signs coincide and
the signs $\delta_p$ differ; this is the input of \cref{ssec:proofA}.
\item \emph{\Cref{thm:D}.} The primes $7,11,13,37,47,59,71,79$ satisfy the criterion of \cref{lem:indep} and
lie in $\cP$; at these primes the geometric Picard number is $16$ and $\rho(\Fp)$ agrees with
\eqref{eq:S0rank}. At the other eleven primes $\Phi_p$ has a cyclotomic factor and the geometric Picard
number is $18$ or $20$.
\item \emph{\Cref{thm:E}.} In all nineteen rows $\Phi_p(-\delta_p)/2^{6-m}$ is a perfect square $j_p^2$,
with $j_p\in\{0,1,2\}$; for instance $\Phi_{47}(1)=256=2^6\cdot2^2$ with $m=0$, so the Brauer group of
$S_{0}\otimes\FF_{47}$ has order $4$, and $\Phi_{29}(-1)=32=2^3\cdot2^2$ with $m=3$, so the Brauer group of
the quadratic twist of $S_0\otimes\FF_{29}$ has order $4$.
\end{itemize}

\section{The volume ideal and products of quadratic twists}\label{kten:section}

Let $S=S_\sigma$ have geometric Picard number fifteen over a number
field $K$. Fix an odd prime $\ell$. We allow the two fields in
\eqref{eq:fields} to be unrelated. Put $E=\Kdel$ and define
\[
 \mathfrak v_\ell(S/E)=
 \{a\in\Zl:a\Omega_\ell\in\cl(\CH^7(S^7_E)\otimes\Zl)\}
 =\ell^{w_\ell}\Zl,\qquad 0\le w_\ell\le\infty .
\]
For $E\subseteq F$ of finite degree, restriction and transfer give
\begin{equation}\label{kten:base}
 [F:E]\,\mathfrak v_\ell(S/F)\subseteq
 \mathfrak v_\ell(S/E)\subseteq\mathfrak v_\ell(S/F).
\end{equation}
Indeed $\Omega_\ell$ is fixed over $E$. In particular one can adjoin
arbitrary square roots without changing the ideal. If $E\subseteq\Knu$
then $w_\ell=\nu_\ell(\sigma,K)$ in \eqref{eq:nu}.
For the central fibre over $\QQ$ the definition uses
$E=\QQ(\sqrt{-6})$, even though all powers over $\QQ$ already
satisfy integral surjectivity by \cref{prop:S0,thm:B}.

\subsection{The universal test over number fields}\label{proof:universal}
\begin{proof}[Proof of \cref{universal}]
For any finite extension $F/K$, the two fields associated with $S_F$
are $FE$ and $FK_\nu$. If the former is not contained in the latter,
\cref{thm:B} gives surjectivity. Otherwise the restriction to
$FK_\nu$ of each algebraic multiple over $E$ is still algebraic.
By \cref{thm:C}(b) all elements of $\mathfrak v_\ell(S/E)$ kill every
cokernel over $F$. This also covers the zero ideal.

Take $F=E$. The formula \eqref{eq:blocks-coker} with $n=c=7$
has $r=0$ and only one summand, with multiplicity one. Its exponent
is computed over $EK_\nu$ and is unchanged on passing to $E$ by
\eqref{kten:base}. Hence
\[
 D^7_\ell(S_E^7/E)\simeq\Zl/\mathfrak v_\ell(S/E).
\]
This gives the reverse inclusion. When $E\subseteq K_\nu$ the
assertion over $K$ follows from \eqref{eq:ann} and \eqref{kten:base}.

Suppose $E\not\subseteq K_\nu$. For any smooth projective $X/K$,
with groups in negative codimension interpreted as zero, the projective
bundle and blow-up formulas give
\[
 D^c_\ell((Z\times X)/K)\simeq
 \bigoplus_{j=0}^{2} D^{c-j}_\ell(X/K)
             \oplus D^{c-1}_\ell(X_E/E).
\]
Indeed the three base terms are pullbacks multiplied by powers
of the hyperplane class. The exceptional term is the pushforward
from the exceptional divisor of a pullback from $X_E$. The
cohomological decomposition is integral and Galois-equivariant.
The exceptional summand over $\Kbar$ is induced from $G_E$, since
the two exceptional curves are indexed by embeddings of $E$.
An invariant tuple is determined by the entry at one embedding,
which is $G_E$-fixed. The cycle map then becomes the direct sum
of the indicated cycle maps, as pullback, multiplication by the
hyperplane and proper pushforward commute with cycle classes.
There is no factor of two in the exceptional component.

Apply this formula to $X=S^7$ and $c=8$. The first three terms
vanish by \cref{thm:B}, giving the claimed isomorphism. If the
ideal is the unit ideal, apply the same decomposition repeatedly
over $K$ and over $E$. Over $E$ the centre is a pair of rational
points, so the two exceptional terms are both defined over $E$.
Every resulting term is a cokernel of a power of $S$ over $K$ or
$E$, or of a point, hence vanishes. The converse follows by taking
the indicated single mixed product.
\end{proof}

\subsection{Normalisation and an intersection test}\label{kten:norm}

Choose the volume tensor $\Omega$ from an oriented integral Betti
basis of $T$, using the alternating \emph{sum}. Use the same basis
for comparison at every $\ell$. For a codimension-seven cycle $Z$
with integer coefficients on $S^7_E$, let $a(Z)$ denote its coefficient
as in \cref{hyp:volume}, allowing zero and a power of two in the
denominator. Indeed the projector to $T^{\otimes7}$ is
$2^{-7}P$, where
\[
 P=(1-\iota^*)^{\otimes7},\qquad
 A=\sum_{\pi\in\mathfrak S_7}\sgn(\pi)\,\pi^* .
\]
It kills all other cohomological degrees in each factor. The projected
class lies on the volume line by \cref{prop:monodromy,prop:saturation},
also after any finite extension of $E$. This determines its rational
Betti coefficient by comparison. Write $a_{\rm XV}(Z)$ for the
coefficient obtained by applying $P$ and then the exterior
\emph{quotient} to the middle component, in the basis
$e_1\wedge\cdots\wedge e_7$, as in \cite[\S13.1]{XV}.

\begin{proposition}[A test by intersection numbers]\label{kten:test}
With $J(Z)=\deg(Z\cdot APZ)$, the identities are
\begin{equation}\label{kten:factor}
 a_{\rm XV}(Z)=2^7\,7!\,a(Z),\qquad
 J(Z)=-a_{\rm XV}(Z)^2,\qquad
 w_\ell=\min_Z\left(\tfrac12v_\ell(J(Z))-v_\ell(7!)\right).
\end{equation}
It suffices to take irreducible closed subvarieties over $E$, with
$v_\ell(0)=\infty$. Thus a single such subvariety with
$J(Z)\not\equiv0\bmod\ell^{2v_\ell(7!)+1}$ certifies the unit ideal.
\end{proposition}
\begin{proof}
The quotient sends each signed summand of $\Omega$ to the same
exterior generator. Also $A\Omega=7!\Omega$ and the squared norm
of $\Omega$ is $7!\det T=-2^7\,7!$ by \cref{rem:latticeT}.
Pairing the class of $APZ$ with the projection of $Z$ gives the
second identity. The projected cycles generate exactly the ideal
of coefficients since the projector is algebraic over $E$ at odd
$\ell$, and every class on the volume line is fixed by it.
Irreducible cycles generate the group of cycles. Taking valuations
gives the assertion, also when the ideal is zero.
\end{proof}

In particular divisibility of $a_{\rm XV}(Z)$ by $7!$ alone gives
no positive lower bound for $w_3,w_5$ or $w_7$. The three moduli in
the test are $3^5,5^3,7^3$. The test needs a cycle and its actual
intersection number.

One can separate the field of definition from the geometric coefficient.
For every geometrically irreducible codimension-seven subvariety
$V\subset S^7_{\Kbar}$ let $o_E(V)$ be the cardinality of its orbit
under $G_E$. Then
\begin{equation}\label{kten:orbit}
 w_\ell=\min_V\bigl(v_\ell(o_E(V))+v_\ell(a(V))\bigr).
\end{equation}
Indeed each finite orbit sum descends as a cycle over $E$, and these
sums generate the cycles over $E$ after base change since the ground
field is perfect. All conjugates have the same projected coefficient
because $G_E$ fixes the volume. In particular the ideal is the unit ideal
if and only if some geometric cycle component has
unit coefficient and orbit size prime to $\ell$.

\subsection{Simultaneous projection tests for a component}\label{kten:projection}

The following refinement of \cite[Theorem~15.5]{XV} uses all
coordinate subsets at once. It applies at every fibre under our
Picard number assumption. For an irreducible $V$ as in
\eqref{kten:orbit}, choose $r$ of the seven slots, $1\le r\le7$.
Let $Y$ be the image of $V$ on these slots, $d=\dim Y$, and
$f:\widetilde Y\to S^r$ the map from a smooth projective
resolution. Use cohomology over $\Kbar$. For $1\le k\le\min(r,d)$ set
\[
 H=H^{2d-2k}_{\et}(\widetilde Y,\Zl(d-k)),\qquad
 H'=H^{2d-2k}_{\et}(S^r,\Zl(d-k)),\qquad
 b=\binom rk\binom7k .
\]

\begin{proposition}[Simultaneous integral bound]\label{kten:proj}
There are $\Zl$-linear maps
\[
 \Zl^b\xrightarrow{\ j\ }H\xrightarrow{\ p\ }\Zl^b,
 \qquad pj=a(V)\,1_b .
\]
If $r<7$ and $d<2k$, then $p$ kills $f^*H'$, so the composite
also factors through $H/f^*H'$. In particular, if $a(V)$ is
a unit then the indicated module contains a free direct summand
of rank $b$. For $a(V)\ne0$, on any complex realisation one has
\[
 h^{k+1,k-1}(\widetilde Y)\ge\binom rk\binom5{k-1}
 \qquad (k\le6).
\]
\end{proposition}
\begin{proof}
Resolve the graph of the rational lift $V\dashrightarrow\widetilde Y$,
obtaining maps $g:W\to\widetilde Y$ and $h:W\to S^7$, where $W$ is
smooth projective and $h_*[W]=[V]$. Relabel so that the first $r$
slots were chosen. Choose a $\Zl$-basis $e_1,\ldots,e_7$ of $T_\ell$
giving the fixed volume. For $I\subseteq\{1,\ldots,r\}$ and
$A\subseteq\{1,\ldots,7\}$ of size $k$, write $x_{I,A}$ for the
product of the $e_i$ with $i\in A$ placed in increasing order
on $I$. Give $p$ coordinates obtained by pairing against
$f^*x_{I,A}$. For the column $(J,B)$ of $j$ take
$g_*h^*x_{J^c,B^c}$, with complements in all seven places, up
to a unit specified below.

For $I=J$ the projection formula gives the determinant pairing
on $V$. In the two exterior bases its matrix is diagonal up to
signs, with entries $a(V)$ times the determinant of the form.
Indeed the concatenated list of basis indices is a permutation
precisely when $A=B$. Normalise the columns by these signs and
the inverse determinant. For $I\ne J$ at least one factor is
occupied twice. Each double occupancy gives a multiple of the
point, leaving an odd number strictly below seven of single
transcendental slots. This component of $[V]$ vanishes by
\cref{prop:monodromy,prop:saturation}, since $V$ is defined
over a finite extension. This proves the assertion for $H$.

For the claim concerning $f^*H'$ choose the basis orthogonal,
scaling one vector by a unit to match the given volume.
Pairing against an ambient class amounts to integration on $S^r$
against $[Y]$. The latter has fewer than seven slots, so its
transcendental positions are paired. A pair joining two of the
$k$ distinct basis vectors gives zero by orthogonality. Every one
of the $k$ tested positions must therefore pair with a different
transcendental input from the ambient class, either directly in
its own slot or via a pair of $[Y]$. This requires degree at least
$2k$, whereas $2d-2k<2k$. The factorisation follows.

Over $\QQ$ use the signed inclusions of $\bigwedge^k T_{\rm B}$
at every $I$ in place of the ordered products, where $T_{\rm B}$
denotes the untwisted rational Betti structure. These maps are
morphisms of Hodge structures. Pairing with the complementary
signed inclusions gives the same diagonal calculation times
$k!(7-k)!$, so the direct sum maps injectively into
$H^{2k}(\widetilde Y,\QQ)$ when $a(V)\ne0$. The Hodge numbers
of $T_{\rm B}$ are $(1,5,1)$, giving the displayed bound. The
integral argument avoids these two factorials by using ordered
products.
\end{proof}

For $r=7$ the ranks in degrees $k=1,2,3$ are $49,441,1225$.
For $r=6$ the Hodge bound at $k=6$ forces $d=7$ for a successful
component. Indeed the bound at $k=\min(d,6)$ first rules out
$1\le d\le6$, and a constant projection is impossible since
$\dim V=7$. Thus for $k=4,5,6$ the respective quotients by
ambient cohomology in degrees $6,4,2$ must have ranks at least
$525,126,7$. A unit coefficient gives the corresponding splittings
over $\Zl$, including at $\ell=3,5,7$.

\subsection{A criterion for an algebraic Clifford correspondence}\label{kten:cliff}

The following construction gives an upper bound using a different
kind of input. Its integral hypothesis on a correspondence is essential.
Let $F/E$ be finite and $C/F$ a smooth projective geometrically
connected pointed curve. Let $M$ be a nonzero summand of
$H^1_{\et}(C_{\Kbar},\Zl)$ cut out by an algebraic idempotent on
cohomology over $F$ with $\Zl$ coefficients. Assume an algebraic map
\[
 D:T_\ell\longrightarrow\End_{\Zl}(M),\qquad
 D(x)^2=s\langle x,x\rangle\,1_M,\qquad 0\ne s\in\Zl.
\]
Here $D$ is $\Zl$-linear, and algebraic means represented by a cycle in
$\CH^2(S_F\times C\times C)\otimes\Zl$ after the indicated
projections, using Poincar\'e duality on the two curve slots and
the pairing on $T_\ell$. We extend the resulting endomorphism by zero on the chosen complement. Take an orthogonal $\Zl$-basis
$e_i$ of $T_\ell$ and write
\[
 B=(\langle e_i,e_j\rangle),\quad
 U=D(e_1)\cdots D(e_7),\quad
 \mathcal R=\{R\in\End_{G_F}(M):[R,D(x)]=0\ \forall x\}.
\]

\begin{proposition}[Ordered trace bound]\label{kten:trace}
For each $R\in\mathcal R$ one has
\[
 [F:E]\,\Tr(RU)\in\mathfrak v_\ell(S/E).
\]
If $k$ is maximal with $U\in\ell^k\End_{\Zl}(M)$, then
\[
 w_\ell\le v_\ell([F:E])+7v_\ell(s)+v_\ell(\rk M)-k .
\]
In particular if $s$ and $[F:E]$ are units and $\mathcal R$ contains
an idempotent of rank prime to $\ell$, the ideal is the unit ideal.
\end{proposition}
\begin{proof}
Orthogonalisation is possible since $\ell$ is odd and the form is
unimodular. The seven operators anticommute pairwise by polarisation.
Hence $U$ centralises them and $U^2=-s^7\det(B)\,1_M$. Over $\Ql$,
$U$ is the alternating product divided by $7!$ and therefore
$G_F$-invariant since the determinant character is trivial on $G_F$.
Its ordered expression is integral, so $U,\ell^{-k}U\in\mathcal R$.

Every $G_F$-equivariant endomorphism of $M$ is algebraic here.
Extend it by zero on the complement and apply the isogeny theorem
of Faltings \cite{kten:Faltings} to the Jacobian, using duality
for $H^1$. The integral form follows by saturation. An endomorphism
of the Jacobian acting trivially on its $\ell$-torsion factors through
$[\ell]$ over $F$, so reduction modulo $\ell$ of the endomorphism
lattice injects into endomorphisms of the torsion. The rational
isomorphism thus gives the integral one. Such endomorphisms yield
divisor correspondences via the Abel--Jacobi map and the Poincar\'e
bundle. The point on $C$ supplies the projector onto $H^1$.

Take seven copies of the projected correspondence. Compose their
curve slots in order, insert $R$ and close the two remaining slots
by the diagonal. These are intersections and proper pushforwards
over $F$, giving a codimension-seven cycle on $S_F^7$. Its multilinear
pairing on $T_\ell$ equals, up to the common sign for degree one,
\[
 (x_1,\ldots,x_7)\longmapsto\Tr(RD(x_1)\cdots D(x_7)).
\]
Indeed composition contracts each output with the next input and
closing the last two slots gives the cohomological trace. For a
repeated basis index the product reduces to a scalar times a word
of odd length at most five on distinct indices. Conjugating over
$\Ql$ by an unused $D(e_j)$ negates this word and fixes $R$, so
its trace is zero. On permutations of the basis the values are
the signed copies of $\Tr(RU)$. The volume in this basis pairs
with the ordered basis to $\det B$, a unit. This proves the first
claim by \eqref{kten:base}. Taking $R=\ell^{-k}U$ proves the bound.
For $s$ a unit, $U$ is invertible over $\Zl$. Given the stated
idempotent $p$ use $R=pU^{-1}$.
\end{proof}

The argument uses no division by $7!$ in constructing cycles.
For instance a rank-eight summand and a unit scale suffice over an
extension of degree prime to $\ell$. We do not establish the required
integral correspondence for $S_0$. A rational correspondence alone
does not control the valuation of the scale after clearing denominators.

\subsection{Simultaneous twists and the first possible obstruction}\label{kten:twists}

For a finite nonempty list indexed by $i\in\mathcal I$ with $u_i\in K^\times/K^{\times2}$ let
$S^{[u_i]}$ be the resolved twist $w^2=u_i f_\sigma(x,y)$.
In the square-class group set
\[
 \lambda_i=[BD]u_i,\qquad
 \mathcal D=\langle[d_1],\ldots,[d_4]\rangle,\qquad
 r(d)=\min\{|J|:J\subseteq\{1,2,3,4\},\
                      d=\textstyle\prod_{j\in J}[d_j]\}
\]
with empty minimum $\infty$. For an ordered product
$X=\prod_{a=1}^n S^{[u_{i_a}]}$, allowing repetitions, label
each slot by the unit, the point, one of the fifteen basis labels
of \cref{lem:galN}, or $T$. Give them codimensions $0,2,1,1$,
respectively. A label $\eta_j$ has weight $[d_j]$, the label $T$
in slot $a$ has weight $\lambda_{i_a}$ and all other labels have
weight $1$. Write $\mathcal W_b(X,c)$ for the words of total
codimension $c$, with exactly $b$ letters $T$ and weight product $1$.

For odd $b\ge7$ use the lattice $I_b^{\det}$ of \cref{prop:saturation}
on $T_\ell$ and put
\[
 L_b(E)=I_b^{\det}\cap\cl(\CH^b(S_E^b)\otimes\Zl),\qquad
 Q_b=I_b^{\det}/L_b(E).
\]
This agrees with the quotient in \cref{prop:ann} when
$E\subseteq\Knu$. Denote by $C_\ell(X,c)$ the cokernel of the
$\Zl$-cycle class map in codimension $c$ to the $G_K$-invariants.

\begin{theorem}[Products of quadratic twists]\label{kten:main}
For every such product and codimension,
\begin{equation}\label{kten:decomp}
 C_\ell(X,c)\ \simeq\
 \bigoplus_{\substack{7\le b\le n\\ b\ {\rm odd}}}
            Q_b^{\oplus|\mathcal W_b(X,c)|}.
\end{equation}
Each $Q_b$ contains $Q_7=\Zl/\mathfrak v_\ell(S/E)$ as a direct
summand and has annihilator exactly $\mathfrak v_\ell(S/E)$.
The least number of factors for which the right side has a
labelled summand, allowing any product and codimension, is
\begin{equation}\label{kten:threshold}
 n_0=\min_{\substack{J\subseteq\mathcal I\\ |J|\ {\rm odd}}}
 \left(\max(7,|J|)+r\left(\prod_{i\in J}\lambda_i\right)\right),
\end{equation}
where $J$ ranges over subsets of the index set of the list.
A finite minimum is attained in codimension $n_0$. In particular
all products have surjective maps in every codimension if and only
if $n_0=\infty$ or $\mathfrak v_\ell(S/E)=\Zl$.
\end{theorem}
\begin{proof}
Over $F=E\Knu(\sqrt{u_i}:i)$ the twists all identify with $S$.
The descent cocycle acts by the covering involution, hence trivially
on $N_\ell$ and by the twisting character on $T_\ell$. The
$G_F$-invariants in the transcendental factors are the connected
orthogonal invariants by \cref{prop:monodromy}. For even $b$ these
are generated by pairings. For odd $b$ they vanish below seven,
and for $b\ge7$ they are generated by one volume and pairings
by \cref{prop:saturation}. In the latter case the untwisted
action of $G_K$ is the orientation character. Since $b$ is odd,
multiplying $[BD]$ into the twist at each $T$ slot gives exactly
this character times the product of twists. Thus precisely the
odd words counted in \eqref{kten:decomp} survive. For even $b$ the
untwisted pairings have trivial character, and $[BD]^b=1$ gives
the same weight rule. Every invariant in those blocks is already
algebraic over $F$ and descends by normalised transfer.

For an odd word, apply the projectors of \cref{lem:projectors}
over $F$, pair the other slots against their algebraic duals
and push forward. The divisor basis is unimodular at odd $\ell$,
and the unit and point are dual. A cycle therefore has coefficient
in $L_b(F)$. All elements of $I_b^{\det}$ are fixed over $E$, so
the proof of \eqref{kten:base} gives $L_b(F)=L_b(E)$. Conversely,
insert the prescribed algebraic labels into a representative
of any element of this lattice. The class is invariant over $K$,
so transfer divided by $[F:K]$ gives that single word over $K$.
This proves \eqref{kten:decomp} integrally.

Multiplying a volume by the ideal makes it algebraic. Exterior
products with the form tensor and permutations therefore show
that the ideal kills every $Q_b$. To see sharpness, send a tensor
in degree $b$ to its product with the form tensor in degree $b+2$.
Retract by pairing its last old slot with the first new slot and
retaining the second new slot in place of the old one. The composite
is the identity by duality. Both operations preserve algebraic
classes by the projected diagonal and pushforward. They induce
a split injection $Q_b\to Q_{b+2}$. This choice of contraction
avoids the scalar seven that would result from closing the new
pair against itself. Iteration gives the direct summand and the
annihilator, including when the ideal is zero.

Finally reduce the multiplicities of the indices at $T$ slots
modulo two. Their odd support $J$ requires at least
$\max(7,|J|)$ such slots, and the other labels must account for the
weight product using at least $r(\prod_{i\in J}\lambda_i)$ slots.
Conversely, take one slot per index in $J$, repeat one of them
in pairs as needed to reach seven, and append the minimal number
of node differences on arbitrary factors from the list. All slots
have codimension one. This achieves the bound.
\end{proof}

\begin{corollary}[Arbitrarily late detection over $\QQ$]\label{kten:late}
For each odd $m\ge7$ choose distinct primes $q_2,\ldots,q_{m-1}>5$
and take the twists of the central fibre given by
\[
 u_1=1,\qquad u_i=q_i\ (2\le i<m),\qquad
 u_m=-6\prod_{i=2}^{m-1}q_i .
\]
For every odd $\ell$, all products with arbitrary repetitions
from a proper subcollection satisfy integral surjectivity in all
codimensions over $\QQ$. The product of the $m$ distinct twists,
each taken once, has cokernel $Q_m$ in codimension $m$ and zero
in all other codimensions. For $m=7$ the middle cokernel is exactly
$\Zl/\mathfrak v_\ell(S_0/\QQ(\sqrt{-6}))$.
\end{corollary}
\begin{proof}
By \cref{prop:S0}, $\mathcal D=\langle[3],[-15]\rangle$,
$[BD]=[-6]$. The full product of the $\lambda_i$ is trivial.
For a subset product to belong to $\mathcal D$, the valuations
at the $q_i$ force indices $2,\ldots,m$ all to be present or
all absent. The valuation at two then forces the same choice
for index one, since $m-2$ is odd. Thus the only nonempty relation
modulo $\mathcal D$ uses every index. Apply \cref{kten:main}.
\end{proof}

For example, taking $m=7$ and $q_i=7,11,13,17,19$ gives a test
over $\QQ$ using seven surfaces. It detects the same ideal as
the seventh power over the orientation field. This assertion
does not require any monodromy hypothesis on an auxiliary
variety. The existence of a nonzero cokernel in this example
remains equivalent to failure of the unit ideal condition.

\subsection{A uniform consequence of a rational Hodge input}\label{kten:uniform}

The remaining statement in this section uses an external assertion.
The quadratic-locus theorem in \cite[Theorem~1.2]{kten:KS} asserts, in particular,
the rational Hodge conjecture for every power of a complex projective
K3 surface whose transcendental quadratic space embeds isometrically
over $\QQ$ in $\mathbb U_\QQ^{\oplus2}\perp\langle-1\rangle^4$,
where $\mathbb U$ is the hyperbolic plane. We isolate the dependence
on this assertion. We only need the
volume on one complex realisation of the generic fibre. Compare the
relative construction of \cite[Corollary~13.3]{XV}.

\begin{corollary}[Uniform annihilator with external input]\label{kten:unif}
Assume the rational Hodge assertion just stated. There is a positive
integer $M$ independent of the number field, parameter and odd prime
such that for every fibre of geometric Picard number fifteen
\[
                    M\Zl\ \subseteq\ \mathfrak v_\ell(S/E).
\]
Consequently $M$ kills every cokernel in \eqref{kten:decomp} for
every such fibre. In particular the ideal is the unit ideal outside
a single finite set of primes for the entire family.
\end{corollary}
\begin{proof}
For every complex fibre the actual transcendental space is a
subspace of the anti-invariant part since $N$ is algebraic.
By \cref{rem:latticeT} and the classification of indefinite odd
unimodular lattices, the latter with half the form is isometric
to $\langle1,1,-1,-1,-1,-1,-1\rangle$. Restoring the form over
$\QQ$ gives $\mathbb U_\QQ^{\oplus2}\perp\langle-2\rangle^3$.
In the four negative coordinates of the asserted target take
$(1,1,0,0),(1,-1,0,0),(0,0,1,1)$. This proves the required
isometric embedding, including at Picard jumps.

Take the finite \'etale cover $B'\to\cU_\QQ$ given by
$z^2=BD$. It is geometrically connected since the generic
valuation of $BD$ at $b_1=2$ is one. On $B'$ the family is smooth
projective and its anti-invariant determinant local system is
trivial by \cref{prop:orientation}. Write $L=\QQ(B')$.
Embed $\overline L$ in $\CC$. The primitive volume of the
anti-invariant lattice of the generic fibre has type $(7,7)$
before twisting, so by the input there is an integral cycle
on its complex seventh power with class $m\Omega$ for some
positive integer $m$. We can take the cycle over $\overline L$.
Indeed spread the finitely many components in Hilbert schemes over
$\overline L$ and specialise each in its connected component to
a closed point. The cycle class on the fixed complex variety is
constant in a connected flat family, and these components stay
connected over $\CC$.

Let $L'/L$ be a finite field of definition. Push the cycle down
to $L$. Since the determinant is trivial over $L$, comparison
and the trace formula give class $M\Omega_\ell$ for
$M=m[L':L]$ at every odd prime, up to a choice of volume generator.
Take the closure of the cycle in the relative seventh power over
$B'$. Its class restricts to a section of the corresponding
higher direct image by smooth proper base change. A section is
determined by its geometric generic stalk. Hence it is the same
multiple of a primitive volume throughout $B'$. At each closed
point refined Gysin pullback gives an integral cycle with precisely
the restricted class, by compatibility of cycle classes with
pullback between smooth varieties. A number-field parameter lifts
to a point over its orientation field. Pulling back there gives
the required inclusion. Now apply \cref{kten:main}.
\end{proof}

This construction gives no numerical value for $M$ and no control
on its prime divisors. In particular it does not decide the unit
ideal question for any specified exceptional prime.

\section{Mixed powers with a complementary threefold}\label{mixed9}
A sign absent from the invariants of either factor can occur on a product.
We first give the precise cohomological hypotheses needed for this effect.
An explicit blow-up supplies all of them. The same test applies to a
threefold with nonzero middle cohomology under the additional symplectic
hypotheses below. Compare the treatment of complementary factors in
\cite{Pind}.

\subsection{The auxiliary factor}\label{mix:hyp}
Fix an odd prime $\ell$. Write
\[
 \mathcal E=(2,-1,7,-14),\qquad K=\QQ(\sqrt2,\sqrt{-1},\sqrt7),
\]
identifying the entries with their rational square classes.
Let $Y/\QQ$ be a smooth projective geometrically connected threefold
with torsion-free geometric $\Zl$-cohomology. We impose the following
conditions.
\begin{enumerate}[label=\textup{(Y\arabic*)}]
\item The even groups in Tate degree have bases of classes algebraic
over $K$, including a degree-one class at the top. The bases in
degrees two and four are dual. Each of these two groups decomposes into trivial lines and
five lines of each character in $\mathcal E$.
\item The odd cohomology vanishes, or is concentrated in degree three,
where it is the orthogonal direct sum of two Galois-stable unimodular
alternating lattices of ranks ten and two with the common multiplier
of the degree-three pairing. Their connected derived monodromy groups
are $\Sp_{10}$ and $\SL_2$, respectively. The inverse pairings are
classes of algebraic correspondences over $K$ after the degree twist.
\end{enumerate}

\begin{example}[An explicit complementary factor]\label{mix:blowup}
Take the blow-up $Y$ of $\PP^3_\QQ$ at the twenty closed points
with affine coordinates
\[
              (x,j,0),\qquad x^2=e,\qquad
              e\in\mathcal E,\quad 1\le j\le5.
\]
Here we use the four displayed integer representatives. The points are
pairwise disjoint and separable of degree two. After base change to $K$
the blow-up formula adds one divisor and one curve for each of the
forty geometric centres. Indeed the exceptional plane has normal
bundle $\mathcal O(-1)$, so its divisor pairs to one with the negative
of a line on that plane. Classes from distinct planes pair to zero,
and the pullbacks of a hyperplane and of a line avoiding the centres
pair to one and are orthogonal to the exceptional classes.
The projective bundle formula on the exceptional planes and excision
give exactly these two new groups per centre, without odd cohomology.
For each conjugate pair of divisor classes use the sum and difference.
The dual basis consists of half the corresponding sum and half the
difference of their duals. This is integral since $\ell$ is odd. Hence
the invariant rank in degree two is $21$ and each of the four designated
characters occurs five times. A rational point away from the centres
supplies the top class. Both hypotheses hold.
\end{example}

\begin{remark}[Reciprocal threefolds]\label{rem:threefolds}
The characters are chosen for the ordered pairs
$(1,2),(1,-9),(1,7/9),(1/7,-1/2)$ in the reciprocal double
octic construction of \cite{X}. Their products have square classes
$2,-1,7,-14$. For a boundary presentation in which each pole pair
has six edge coordinates at each pole with zero sum, a character
vector has opposite coordinates at the two poles and a free vector
of sum zero at the first pole. This accounts for the multiplicity
five. The application to such a cover requires (Y1), including
algebraic duals, and (Y2), including the monodromy assertion. We leave verification
of these hypotheses for the reciprocal cover open here.
The blow-up above provides a realisation independent of these inputs.
\end{remark}

\subsection{Square classes and the obstruction ideal}
Take the K3 surface $S=S_\sigma$ of \cref{thm:A} with
\[
 \sigma=(b_1,b_2,c_1,c_2;t)\equiv(0,3,1,3;1)
                        \pmod {11}\quad\text{and}\quad\pmod {13}.
\]
Here the parameters are rational and integral at both places.
In this section $K$ denotes the splitting field specified above for
the auxiliary factor, while the ground field of the product is $\QQ$. Put
\begin{align*}
 u&=(b_1,b_2,c_1,c_2),\quad d_i=(t^2-4)(u_i^2-4),\\
 B_S&=\prod_i (u_i^2-4),\quad
 D_S=\prod_{i,j=1}^2 (b_i^2+t^2+c_j^2-b_itc_j-4),\quad \delta=[B_SD_S].
\end{align*}
The square class $\delta$ gives the determinant character on the anti-invariant lattice $T=H^2(S,\Zl(1))^{-}$ of rank seven. All cohomology here is geometric. Let $L=K(\sqrt{d_1},\ldots,\sqrt{d_4})$, $\mathcal D=([d_i])_{1\le i\le4}$, and $\Omega$ be the alternating tensor of an integral basis of $T$. At odd $\ell$ put
\[
 I_L=\{a\in\Zl:a\Omega\in
       \mathrm{cl}(\CH^7(S_L^7)\otimes\Zl)\}.
\]
We only use this ideal if $\sqrt{B_SD_S}\in L$. It can be zero. Write $C_{m,n,c}$ for the cokernel of the integral cycle map over $\QQ$ into the Galois invariants in degree $2c$, twist $c$, of $Y^m\times S^n$.

\begin{maintheorem}[The obstruction on mixed powers]\label{mixedthm9}

Assume \textup{(Y1)} and \textup{(Y2)}.
\begin{enumerate}
\item If $\delta\notin\langle\mathcal E,\mathcal D\rangle$ then $C_{m,n,c}=0$ for all $m,n,c$.
\item Otherwise $I_L C_{m,n,c}=0$ for every $m,n,c$. For every expression of $\delta$ as a product of $a$ entries of $\mathcal E$ and $b$ entries of $\mathcal D$, the group $C_{a,7+b,7+a+b}$ contains a direct summand isomorphic to $\Zl/I_L$. In particular $I_L$ is the exact common annihilator. The injection and its retraction require only (Y1).
\item For $\sigma_0=(0,3,1,3;1)$ every $C_{m,n,c}$ vanishes if $m<2$ or $n<8$. The entire family of integral cycle maps is surjective exactly when the one in codimension ten on $Y^2\times S_{\sigma_0}^8$ is surjective, or equivalently when $I_L=\Zl$.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[mixproof]{\textit{Proof of Theorem~\ref*{mixedthm9}.}}\par

\subsection{Proof of the mixed-power theorem}\label{mixproof}
\begin{proof}
\emph{The finite characters.}
By (Y1), the nontrivial even characters of $Y$ are precisely the four
entries of $\mathcal E$. They all admit integral algebraic duals over $K$.
On the K3 invariant lattice $N\otimes\Zl$ the fifteen nodal and ruling classes form a basis by \cref{sec:geometry}. Four pairs of exceptional curves account for the node characters. Each difference has self-intersection $-4$. The four sums and the seven remaining basis elements are fixed already over $\QQ$. The change to sums and differences has determinant $\pm 2^4$, a unit. The orthogonal splitting $N\perp T$ is integral at odd primes. The top classes on both varieties are algebraic over $L$ with odd-adic coefficients, by (Y1) and the double cover.

\emph{Separating the connected factors.}
When the odd cohomology of $Y$ vanishes only the connected group
on $T$ is needed. In the other case, after adjoining the character fields,
the three projected derived Lie algebras are
\[
             \mathfrak{sp}_{10},\qquad\mathfrak{sl}_2,\qquad
             \mathfrak{so}_7.
\]
The first two occur by (Y2) and the third by \cref{thm:A}. Restriction to any finite extension preserves the identity components. The derived Lie algebra of the joint image projects onto each of these simple Lie algebras. They are pairwise nonisomorphic, so the subdirect product is the full product: a proper subdirect product would identify nonzero simple quotients of two different factors by the Lie algebra version of Goursat's lemma. Thus the connected invariants in a tensor component separate. The single similitude on the two middle blocks is cancelled by the cohomological Tate twist whenever the two numbers of slots are even. Odd numbers have no symplectic invariants.

\emph{Integral generation and descent.}
For each of the two symplectic lattices, the integral invariant
tensors are generated by placements of the inverse pairing. Here is
the integral step. On $2r$ slots take the map from the free
$\Zl$-module on perfect matchings to the tensor lattice that inserts
the inverse pairing. After reduction over an algebraic closure of
$\Fl$, the symplectic first fundamental theorem, in its Brauer
centraliser form \cite[Theorem~1.4]{DDH08}, gives surjectivity onto
the algebraic-group invariants by self-duality. The rank of the
reduced matrix is at least the characteristic-zero invariant
dimension. Indeed the saturated lattice of rational invariants
injects after reduction into these special-fibre invariants,
since the symplectic group scheme is flat and the invariance
equations hold over the fraction field. Conversely the reduced
matrix cannot have larger rank than its generic rank. Thus a
maximal minor is a unit and the pairing products span the full
integral invariant lattice. In odd degree the central element $-1$
rules out invariants.

In a fixed integral K\"unneth summand take first the connected fixed space over $\Ql$, then intersect with the lattice. The invariant lattices of the separate factors are saturated by definition. Choosing bases extending bases of these saturated submodules over the DVR shows that intersection for the product is exactly the tensor product of the intersections. By this argument and \cref{sec:invariants}, the generators are the even classes, the pairings of the two symplectic blocks, the pairing on $T$, and possibly one $\Omega$ with pairs on the remaining $T$ slots. The pairings have algebraic representatives over $L$. The volume carries the sign $\delta$, while the other nontrivial signs come precisely from the boundary and node classes. This uses the integral generation theorem, without dividing an alternating tensor by $7!$.

The descent to $\QQ$ uses averaging over $L(\sqrt{B_SD_S})/\QQ$. This extension has degree a power of two, a unit in $\Zl$. If the orientation is independent of the finite characters, the extra involution kills all terms with one volume. All remaining invariant sums descend by the normalised transfer of their cycles. If the orientation belongs to the character span, multiplication by $a\in I_L$ makes every volume term algebraic over $L$ by the definition of $I_L$. Normalised transfer proves the asserted upper bound.

\emph{A split detection of the ideal.}
For an expression as in (2), choose primitive divisor vectors $v_1,\ldots,v_{a+b}$ with the indicated signs, one on each auxiliary factor. They have complementary algebraic duals over $L$ with intersection one by (Y1) and the node differences above. Let $v$ be their exterior product. Then $v\boxtimes\Omega$ is invariant over $\QQ$. Multiplication by any element of $I_L$ gives a cycle class over $\QQ$ by transfer. Conversely, restrict to $L$, multiply by the complementary duals and push forward along the auxiliary factors. This preserves algebraicity and sends $v\boxtimes\Omega$ to $\Omega$. By \cref{thm:C}(b) over the field $L$, the cokernel on $S_L^7$ in codimension seven is $\Zl/I_L$, generated by the volume. The contraction thus gives a retraction of the displayed cyclic submodule of the mixed cokernel. The proof of this paragraph only uses even slots of $Y$.
In particular the image of $v\boxtimes\Omega$ generates a
copy of $\Zl/I_L$ even when the hypotheses on odd cohomology
are omitted.

\emph{The central signs.}
At $\sigma_0$ the node classes are $3,-15,1,-15$ and $\delta=-6$. The spans $\langle2,-1,7\rangle$ and $\langle3,-15\rangle$ have trivial intersection, as seen at $3$ and $5$ and then by the sign and the valuations at $2,7$. The unique decomposition into the two spans is $(-2)\cdot3$. The first factor requires at least two auxiliary characters and can be realised by either $(2,-1)$ or $(7,-14)$. The second needs one node character. Any volume term therefore needs at least two $Y$ factors and eight $S$ factors. Conversely the two divisor vectors of those signs and the node difference of class $3$ furnish the retraction in (2) with $(a,b)=(2,1)$. This proves (3).
\end{proof}

\begin{corollary}[Exact multiplicity at the first mixed power]\label{eight9}
For the central parameter $\sigma_0$ and each odd prime for which (Y1) and (Y2) hold,
\[
                C_{2,8,10}\simeq(\Zl/I_L)^{800}.
\]
The indicated module is a direct summand under (Y1) alone.
Here $I_L=\mathfrak v_\ell(S_0/\QQ(\sqrt{-6}))$ by
\eqref{kten:base}, since the square roots defining $L$ generate
a multiquadratic extension containing the orientation field.
\end{corollary}
\begin{proof}
Each term involving the volume uses seven anti-invariant K3 slots, one node slot and two auxiliary slots. There are only eight K3 factors, so no additional $T$ pair is possible. All eight K3 degrees are two. In codimension ten the two auxiliary slots must both be divisors, as a degree-four slot would exceed the target degree. There are four ordered pairs of auxiliary signs with product $-2$, namely the two orders of $(2,-1)$ and $(7,-14)$. Each eigenspace has rank five. The node sign $3$ occurs once in $N$ and can occupy any of eight positions. As the invariant line in $T^{\otimes7}$ has primitive generator $\Omega$, the number of independent integral coefficients is
\[
                   4\cdot5^2\cdot1\cdot8=800 .
\]
Take dual bases on the two auxiliary slots and the complementary class on the chosen node slot. The contractions in the proof of \cref{mixedthm9} give the identity matrix on these 800 copies after reduction modulo $I_L$. For different node positions this follows from orthogonality of $N$ and $T$ at the contracted position. For different auxiliary vectors it follows from the dual bases. All other invariant terms under (Y2) are algebraic by descent, proving surjectivity onto the cokernel. No factorial or division by the number of orderings enters the count.
\end{proof}

\begin{corollary}[A dense family with no volume requirement]\label{dense9}
Impose additionally $\sigma\equiv(0,3,1,3;13)\bmod 17^2$. For every such $\sigma$ the first case of \cref{mixedthm9} applies.
\end{corollary}
\begin{proof}
At the new residue the four factors of $D_S$ are $166,174,136,66$. Only $136=8\cdot17$ has positive $17$-valuation, equal to one. The $d_i$, $B_S$ and the four auxiliary classes are units there. Hence $\delta$ has odd valuation and cannot be their product modulo squares. The conditions at $11,13,17^2$ give a translate of a full integer lattice by the Chinese remainder theorem.
\end{proof}

The central K3 alone has integral surjectivity over $\QQ$ at every
odd prime. Its product with the threefold in \cref{mix:blowup}
detects the volume ideal over the quadratic orientation field. The
integer 800 counts the copies of a quotient that may itself vanish.

\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883885}{10.5281/zenodo.25883885}. The DOI becomes
active upon publication of the deposit.
\par\smallskip

The K3 input tables are accompanied by scripts for point counting,
lattice verification and local polynomial tests. The examples of
\cref{mixed9} use the explicit character calculation in the text.
The enumeration in \file{code/cycles/mixed_signs.py} checks all
ordered divisor labels of the blow-up and all node labels,
including their multiplicities.
\subsection{Programs}\label{ssec:programs}
The point counts use one counting program and the scripts in the folder \file{k3/code}. The associated log
files are in \file{k3/logs}.

\begin{itemize}
\item \file{k3count.cpp} computes the character sum $\sum_{x,y\in\FF_{p^j}}\eta(f_\sigma(x,y))$ for
$p^j\le2\cdot10^6$. The field $\FF_{p^j}$ is represented as $\Fp[X]/(\mathfrak m)$ with a modulus found by
Rabin's irreducibility test; squares are marked by polynomial multiplication, without discrete logarithms.
For fixed $x$ the inner sum over $y$ is rewritten with $z=2y-xt$, using
$4\,Q(x,t,y)=z^2-(x^2-4)(t^2-4)$, and $x$ runs over representatives of the orbits of the Frobenius map.
\item \file{k3_traces.py} treats one fibre with four traces: it computes $s_1,\dots,s_4$, the integers
$C_r$ of \eqref{eq:newton}, the sign \eqref{eq:deltafromc}, the sextic $\Phi_p$, its factorisation,
irreducibility modulo an auxiliary prime, the order of the Galois group, the values $\Phi_p(\pm1)$, the
discriminant of $(X-\delta_p)\Phi_p$, the node signs and the Picard numbers; it checks exactly, by a
Sturm sequence, that all roots lie on the unit circle; and it lists the quadratic characters compatible
with the computed signs (\cref{rem:S0orientation}). Logs: \file{k3_traces.log}, \file{k3_data.json}
for $p\le23$ and \file{k3_traces_29_31.log}, \file{k3_data_29_31.json} for $p\in\{29,31\}$.
\item \file{k3_explore.py} determines $\Phi_p$ from three traces and a given sign and evaluates the
quantities of \cref{thm:E}; logs
\file{k3_explore_S0_p37_61.json}, \file{k3_explore_S0_p67_79.json}.
\item \file{k3_scan.py} treats all good fibres over $\FF_7$ and seeded random samples over $\FF_{11}$
and $\FF_{13}$ with four traces each; logs \file{k3_scan_p7.json}, \file{k3_scan_p11.json},
\file{k3_scan_p13.json}.
\item \file{orientation_character.py} sets up and solves the linear system \eqref{eq:lineq}
(\cref{comp:orientation}); log \file{orientation_character.log}.
\item \file{lattice_checks.py} verifies with exact integer arithmetic the statements on the lattice $N$
used in \cref{lem:NT}\,(d) and in \cref{ssec:proofE}: the intersection numbers \eqref{eq:strict}, the
index $2^4$, the discriminant $2^7$, the discriminant group, and the discriminant $2^7$ of the
Frobenius-invariant sublattice for each of the sixteen sign patterns; log
\file{lattice_checks.log}.
\item \file{k3_tables.py} assembles \cref{tab:S0,tab:S0traces} and the statistics of \cref{comp:scans}
from the logs; output \file{tables_S0.tex} and \file{tables_summary.json}.
\end{itemize}

\subsection{Independent checks}\label{ssec:checks}
We use four consistency checks, including independent character sums.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item A direct implementation in Python, with its own arithmetic of finite fields and a plain double
loop over $(x,y)$, reproduces the sums for all $q\le1400$: for $j\le3$ at $p=7,11$ and $j\le2$ at the
other primes $p\le31$.
\item The polynomial obtained from $s_1,\dots,s_4$ predicts all further traces. The predicted values of
$s_5$ at $p=7,11,13$ and of $s_6$ at $p=7$ agree with direct counts over the fields with $p^5$ and $7^6$
elements; in the scans the polynomial obtained from $s_1,s_2,s_3$ and the sign predicts the measured $s_4$
in all $1350$ cases.
\item All roots of all computed polynomials lie on the unit circle, as they must by the Weil conjectures;
and the identity of \cref{thm:E}, which is sensitive to every coefficient, holds in all $1369$ computed
cases.
\item The first three sums at $p=11,13$ can also be recomputed directly with
\file{code/cyclic/check.py}.
\end{enumerate}

\subsection{What is computed and what is proved}\label{ssec:status}
The computational inputs are the linear system of \cref{prop:orientation};
the data at $p=11,13$ in \cref{comp:1113}, used for \cref{thm:A}\,(b),(d) and \cref{thm:D}\,(d); and the
lattice identities needed in the proofs (the index $2^4$ and the discriminants $2^7$), which are proved
in the text and confirmed by \file{lattice_checks.py}. The
eight rows of \cref{tab:S0traces} used in \cref{tab:cyc} are additional
inputs to \cref{thm:cyclic}\,\textup{(c)} and its accompanying examples.
The script \file{code/cyclic/check.py} reconstructs these polynomials
from the saved traces and checks the local criteria. It recomputes
the first three sums at $7,11,13$ independently.
The scans of \cref{comp:scans} are illustrations.
Of the $384$ ordered parameters certified independent in the complete
scan at $7$, the same criteria give $e=0$ at every odd $\ell\ne7$
in $224$ cases. In the other $160$ cases there is just one
possible exception with $e=1$. These counts are of parameters, not
isomorphism classes.

\section*{Preparation and reproducibility}
OpenAI ChatGPT and Codex assisted with mathematical development,
drafting, computational tests and review. The accompanying archive
separates finite computations from proof dependencies. These arguments
have not been formally verified.

\end{document}